\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{dyInk}{HTML}{162C4F}
\definecolor{dyBlue}{HTML}{1766E8}
\definecolor{dyPink}{HTML}{D91C78}
\definecolor{dyGold}{HTML}{FFBC20}
\definecolor{dyOrange}{HTML}{DB6000}
\definecolor{dyGreen}{HTML}{008878}
\definecolor{dyMint}{HTML}{31E0BC}
\definecolor{dyViolet}{HTML}{7040DB}
\definecolor{dyRed}{HTML}{EC454D}
\definecolor{dyGray}{HTML}{536983}
\definecolor{dyLine}{HTML}{B4C5DB}
\definecolor{dyPale}{HTML}{EDF3FB}
\tikzset{
  dy/base/.style={font=\sffamily\small,text=dyInk,line cap=round,line join=round},
  dy/title/.style={font=\sffamily\bfseries\small,text=dyInk},
  dy/small/.style={font=\sffamily\footnotesize,text=dyGray,inner sep=1pt},
  dy/tile/.style={rounded corners=2.2pt,inner sep=0pt,outer sep=0pt,
     minimum width=6.5mm,minimum height=6.5mm,font=\ttfamily\bfseries\large},
  dy/round/.style={dy/tile,fill=dyBlue!12,draw=dyBlue!64,text=dyBlue!75!black},
  dy/square/.style={dy/tile,fill=dyPink,text=white},
  dy/pair/.style={dy/tile,fill=dyGold,text=dyInk},
  dy/compact/.style={minimum width=4.6mm,minimum height=5.6mm,
     font=\ttfamily\bfseries\normalsize},
  dy/slot/.style={dy/tile,minimum width=6.1mm,minimum height=6mm,
     font=\sffamily\bfseries\normalsize},
  dy/arrow/.style={-{Stealth[length=2mm,width=1.5mm]},line width=1pt}
}

\newcommand{\DyckPositions}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base,x=10.6mm,y=10mm]
  \fill[dyBlue!5,rounded corners=4pt] (5.55,-1.08) rectangle (9.48,1.08);
  \draw[dyGray,densely dashed] (5.5,-1.12)--(5.5,1.12);
  \node[dy/small,anchor=east] at (-.57,0) {Position};
  \foreach \j in {0,...,9}
    \node[dy/small] at (\j,0) {\j};
  \foreach \sgn/\name/\pos/\local in {1/A/2/3,-1/B/4/2}{
    \begin{scope}[yscale=\sgn]
      \foreach \leftpos/\rightpos/\height in {0/9/2.45,1/8/2.03,5/6/1.36}
        \draw[dyBlue!64,line width=.8pt] (\leftpos,.86)
          .. controls (\leftpos,\height) and (\rightpos,\height) .. (\rightpos,.86);
      \draw[dyPink,line width=1.7pt] (\pos,.86)
          .. controls (\pos,1.76) and (7,1.76) .. (7,.86);
      \draw[dyOrange,line width=1.15pt] (\local,.86)
          .. controls (\local,1.35) and ({\local+1},1.35) .. ({\local+1},.86);
      \foreach \j in {0,1,5} \node[dy/round] at (\j,.56) {(};
      \foreach \j in {6,8,9} \node[dy/round] at (\j,.56) {)};
      \node[dy/pair] at (\local,.56) {(};
      \node[dy/pair] at ({\local+1},.56) {)};
      \node[dy/square] at (\pos,.56) {[};
      \node[dy/square] at (7,.56) {]};
      \node[dy/title,anchor=east] at (-.52,.56) {Word \name};
      \node[dy/title,text=dyPink!85!black,anchor=west] at (9.62,.56)
        {\(\boldsymbol{\pos\longleftrightarrow 7}\)};
    \end{scope}
  }
\end{tikzpicture}
\caption{In both words the third closing from the right is the square
bracket at position \(7\). When the gold \texttt{()} moves left across the
square opening, that opening moves from position \(2\) to position \(4\).
The shaded suffix stays fixed. Positions start at zero.}
\label{fig:dy-positions}
\end{figure}%
}

\newcommand{\DyckBridge}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base]
  \foreach \xshift/\heading in {0/Matching by orientation,10.7/After two substitutions}{
    \begin{scope}[xshift=\xshift cm,x=5.6mm,y=10mm]
      \node[dy/title] at (3.5,2.04) {\heading};
      \draw[dyGray,densely dashed] (3.5,-.58)--(3.5,1.68);
      \foreach \i in {0,...,7} \node[dy/small] at (\i,-.53) {\i};
      \foreach \i in {0,1} \node[dy/round,dy/compact] at (\i,0) {(};
      \foreach \i in {4,5} \node[dy/round,dy/compact] at (\i,0) {)};
      \node[dy/square,dy/compact] at (2,0) {[};
      \node[dy/square,dy/compact] at (7,0) {]};
    \end{scope}
  }
  \begin{scope}[x=5.6mm,y=10mm]
    \node[dy/square,dy/compact] at (3,0) {[};
    \node[dy/square,dy/compact] at (6,0) {]};
    \foreach \i/\j/\h in {0/7/2,1/6/1.57,2/5/1.14,3/4/.75}
      \draw[dyRed,densely dashed,line width=1pt] (\i,.29)
        .. controls (\i,\h) and (\j,\h) .. (\j,.29);
  \end{scope}
  \begin{scope}[xshift=5.65cm,x=9.6mm,y=10mm]
    \node[dy/title] at (1.57,2.04) {A common subsequence};
    \foreach \i in {0,1}
      \draw[dyGreen,line width=1.65pt] (\i,1.02)--({\i+2},.09);
    \node[dy/small,anchor=east] at (-.53,1.28) {\(u_v\)};
    \node[dy/small,anchor=east] at (-.53,-.16) {\(w_v\)};
    \foreach \i in {0,1}{
      \node[dy/slot,fill=dyBlue,text=white,minimum width=7.8mm] at (\i,1.28) {\(R_{\i}\)};
      \node[dy/slot,fill=dyPink!10,text=dyPink!78!black,minimum width=7.8mm] at ({\i+2},1.28) {\(S_{\i}\)};
      \node[dy/slot,fill=dyPink!10,text=dyPink!78!black,minimum width=7.8mm] at (\i,-.16) {\(S_{\i}\)};
      \node[dy/slot,fill=dyBlue,text=white,minimum width=7.8mm] at ({\i+2},-.16) {\(R_{\i}\)};
    }
  \end{scope}
  \begin{scope}[xshift=10.7cm,x=5.6mm,y=10mm]
    \node[dy/square,dy/compact,draw=dyGold,line width=1.65pt] at (3,0) {]};
    \node[dy/square,dy/compact,draw=dyGold,line width=1.65pt] at (6,0) {[};
    \foreach \i/\j/\h in {0/5/2,1/4/1.45}
      \draw[dyGreen,line width=1.35pt] (\i,.29)
        .. controls (\i,\h) and (\j,\h) .. (\j,.29);
    \foreach \i/\j in {2/3,6/7}
      \draw[dyPink,line width=1.2pt] (\i,.32)
        .. controls (\i,.88) and (\j,.88) .. (\j,.32);
  \end{scope}
\end{tikzpicture}
\caption{On the left, all four pairs disagree in type. Reading the closings
from right to left gives the lower row in the middle panel. Here \(R\) and
\(S\) stand for round and square brackets, and subscripts record the parity
labels. Keeping the two \(R\) matches lets us repair the word by reversing
the orientations at positions \(3\) and \(6\), outlined in gold.}
\label{fig:dy-bridge}
\end{figure}%
}

\newcommand{\DyckShift}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base,x=8.1mm,y=10mm]
  \node[dy/title,anchor=east] at (-.62,1.3) {Original};
  \node[dy/title,anchor=east] at (-.62,0) {Shift by \(2\)};
  \draw[dyLine] (7.55,-.42)--(7.55,2.55);
  \foreach \offset/\pattern/\description in
    {0/{R,R,S,S}/{One adjacent \(R,S\) pair},
     8.1/{R,S,R,S}/{Two adjacent \(R,S\) pairs}}{
    \begin{scope}[shift={(\offset,0)}]
      \node[dy/title] at (3.5,2.48) {\description};
      \foreach \g/\y in {0/1.3,2/0}{
        \foreach \j in {0,...,7}{
          \node[dy/slot,fill=dyPale,text=dyGray] at (\j,\y) {\(\cdot\)};
        }
        \foreach \letter [count=\j from 0] in \pattern{
          \def\roundletter{R}
          \ifx\letter\roundletter\def\shadecolor{dyBlue}\else\def\shadecolor{dyPink}\fi
          \node[dy/slot,fill=\shadecolor,text=white] at ({\j+\g+1},\y) {\letter};
        }
        \ifdim\offset pt=0pt \def\starts{2}\else\def\starts{1,3}\fi
        \foreach \j in \starts{
          \draw[dy/arrow,dyGreen,line width=1.2pt]
            ({\j+\g},{\y+.34}) .. controls + (0,.51) and + (0,.51) ..
            ({\j+\g+1},{\y+.34});
        }
      }
    \end{scope}
  }
\end{tikzpicture}
\caption{Both lists have two round letters (\(R\)) and two square letters
(\(S\)). A green arrow picks out an \(R\) immediately followed by an \(S\).
A common shift preserves the gap between the two positions. The count
therefore stays at one on the left and two on the right. Dots mark unused
positions in the part of the register shown.}
\label{fig:dy-shift}
\end{figure}%
}

\newcommand{\DyckWalk}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base,x=10.7mm,y=6.5mm]
  \fill[dyMint!16] (3,-1.63) rectangle (11,4.53);
  \foreach \q in {0,...,4}{
    \draw[dyLine!62,line width=.35pt] (0,\q)--(12,\q);
    \node[dy/small,anchor=east] at (-.16,\q) {\q};
  }
  \foreach \t in {0,...,12}{
    \draw[dyLine!55,line width=.3pt] (\t,0)--(\t,4.25);
    \node[dy/small] at (\t,-.46) {\t};
  }
  \node[dy/small,anchor=east] at (-.16,4.54) {Height};
  \node[dy/small,anchor=east] at (-.21,-.46) {Cut \(t\)};
  \node[dy/small,anchor=east] at (-.16,-1.14) {Letter};
  \foreach \t/\q in {3/1,11/3}{
    \draw[dyGreen,densely dashed,line width=.85pt] (\t,-1.59)--(\t,-.74) (\t,-.16)--(\t,4.62);
    \node[dy/title,text=dyGreen!80!black] at (\t,5.07) {\(c(\q)=\t\)};
  }
  \draw[dyGreen,line width=1pt,{Stealth[length=1.8mm]}-{Stealth[length=1.8mm]}]
     (3.84,5.07)--(10.16,5.07)
     node[midway,fill=white,dy/title,text=dyGreen!80!black] {Two surviving openings};
  \draw[dyGray,line width=1.05pt] (0,0)--(1,1)--(2,2)--(3,1)--(4,2)
     --(5,3)--(6,4)--(7,3)--(8,2)--(9,3)--(10,4)--(11,3)--(12,4);
  \foreach \q [count=\t from 0] in {0,1,2,1,2,3,4,3,2,3,4,3,4}
    \fill[dyGray] (\t,\q) circle[radius=1.65pt];
  \foreach \t/\q/\col in {0/0/dyBlue,3/1/dyPink,8/2/dyBlue,11/3/dyPink}{
    \draw[\col,line width=2.5pt] (\t,\q)--++(1,1);
    \filldraw[fill=\col,draw=white,line width=.6pt] (\t,\q) circle[radius=3.25pt];
  }
  \foreach \t/\letter in {1/(,2/),4/(,5/(,6/),7/),9/{[},10/{]}}
    \node[dy/tile,dy/compact,fill=dyPale,text=dyGray] at ({\t+.5},-1.14) {\letter};
  \foreach \t in {0,8}
    \node[dy/tile,dy/compact,fill=dyBlue,text=white] at ({\t+.5},-1.14) {(};
  \foreach \t in {3,11}
    \node[dy/square,dy/compact] at ({\t+.5},-1.14) {[};
\end{tikzpicture}
\caption{Reading ranks from an exact height walk. Each colored step is the
last upward step from its level. The shaded interval \([c(1),c(3))=[3,11)\)
contains eight brackets. Only the square opening at position \(3\) and the
round opening at position \(8\) survive inside it.}
\label{fig:dy-walk}
\end{figure}%
}

\newcommand{\DyckReservoirs}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base,x=7.85mm,y=10mm,
  visible/.style={dy/slot,fill=dyBlue!11,text=dyInk},
  hidden/.style={dy/slot,draw=dyGray!60,dashed,text=dyGray,fill=white},
  payload/.style={dy/slot,fill=dyViolet,text=white}]
  \foreach \x/\heading in {1.5/Left reservoir,7.5/Visible middle,13.5/Right reservoir}
    \node[dy/title] at (\x,2.57) {\heading};
  \foreach \x in {3.5,11.5}
    \draw[dyLine,dashed] (\x,-.45)--(\x,2.81);
  \node[dy/title,anchor=east] at (-.65,1.83) {\(t=0\)};
  \node[dy/title,anchor=east] at (-.65,0) {\(t=1\)};
  \foreach \y in {1.83,0}{
    \foreach \x in {0,2,4,10,11,12} \node[visible] at (\x,\y) {0};
    \foreach \x in {3,13,15} \node[hidden] at (\x,\y) {\(\square\)};
  }
  \node[hidden] at (1,1.83) {\(\square\)};
  \node[visible] at (5,1.83) {0};
  \node[visible] at (14,1.83) {0};
  \node[visible] at (9,0) {0};
  \node[dy/slot,fill=dyMint,text=dyInk] at (1,0) {0};
  \node[dy/slot,fill=dyGold,text=dyInk] at (14,0) {\(\square\)};
  \foreach \letter [count=\i from 0] in {1,2,1,2}{
    \node[payload] at ({6+\i},1.83) {\letter};
    \node[payload] at ({5+\i},0) {\letter};
  }
  \draw[dy/arrow,dyGreen] (1,1.45)--(1,.40)
    node[midway,right=1.5pt,dy/small,text=dyGreen!82!black] {Expose};
  \draw[dy/arrow,dyOrange] (14,1.45)--(14,.40)
    node[midway,left=1.5pt,dy/small,text=dyOrange!92!black] {Hide};
  \draw[dy/arrow,dyViolet,line width=1.3pt] (9.35,.92)--(5.65,.92)
    node[midway,above=1pt,dy/small,text=dyViolet] {Shift left by one};
  \draw[dyLine!80,line width=.5pt] (-.4,-.59)--(15.4,-.59);
  \node[dy/title,anchor=east] at (1.44,-1.19) {Erasure};
  \foreach \x in {2,3,4,5,10,11,12,13}
    \node[visible] at (\x,-1.19) {0};
  \foreach \letter [count=\i from 6] in {1,2,1,2}
    \node[payload] at (\i,-1.19) {\letter};
\end{tikzpicture}
\caption{A shift of one position removes a leading zero from the middle
and adds a trailing zero. Exposing one zero on the left and hiding one on
the right restores the same erasure. The boxes \(\square\) are blanks.
The small example illustrates only the shift.}
\label{fig:dy-reservoirs}
\end{figure}%
}

\newcommand{\DyckSubstitution}{%
\begin{figure}[!htbp]
\centering\small
\begin{tikzpicture}[dy/base,x=10mm,y=10mm,
   branch/.style={draw=dyLine,line width=1pt},
   parent/.style={rounded corners=3pt,minimum height=6.4mm,minimum width=28mm,
                 font=\sffamily\bfseries\small,inner sep=1.5pt},
   leaf/.style={dy/slot,minimum width=7.5mm},
   absent/.style={leaf,draw=dyGray!60,dashed,text=dyGray,fill=white}]
  \draw[branch] (0,3.55)--(0,2.32);
  \foreach \x/\col in {-5/dyBlue,5/dyViolet}
    \draw[\col,line width=1pt,rounded corners=4pt]
      (0,3.55)--(0,3.09)--(\x,3.09)--(\x,2.38);
  \node[circle,minimum size=7.5mm,fill=dyInk,text=white,font=\large] at (0,3.55) {\(a\)};
  \foreach \x/\col in {-5/dyBlue,0/dyGray,5/dyViolet}{
    \begin{scope}[xshift=\x cm]
      \fill[\col!6,rounded corners=4pt] (-2.17,-.49) rectangle (2.17,1.85);
      \foreach \j in {-1,0,1}
        \draw[\col!74,line width=.9pt] (0,2.04)--(\j,.97);
    \end{scope}
  }
  \node[parent,fill=dyBlue,text=white] at (-5,2.35) {\(b\)\quad active};
  \node[parent,fill=dyGold,text=dyInk] at (0,2.35) {\(0\)\quad inactive};
  \node[parent,fill=dyViolet,text=white] at (5,2.35) {\(c\)\quad active};
  \foreach \x/\letter in {-6/p,-4/q}
    \node[leaf,fill=dyBlue,text=white] at (\x,.77) {\(\letter\)};
  \foreach \x/\letter in {-1/r,0/s}
    \node[leaf,fill=dyGray!17,text=dyGray] at (\x,.77) {\(\letter\)};
  \foreach \x/\letter in {5/u,6/v}
    \node[leaf,fill=dyViolet,text=white] at (\x,.77) {\(\letter\)};
  \foreach \x in {-5,1,4} \node[absent] at (\x,.77) {\(\square\)};
  \node[dy/title,text=dyBlue!85!black] at (-5,-.07) {\(C_b=pq\)};
  \node[dy/title,text=dyGray] at (0,-.07) {All three hidden};
  \node[dy/title,text=dyViolet] at (5,-.07) {\(C_c=uv\)};
  \node[font=\normalsize] at (0,-1.14)
    {\(C^{\circ 2}(a)=C_b C_c =
      \textcolor{dyBlue}{\boldsymbol{pq}}\textcolor{dyViolet}{\boldsymbol{uv}}\)};
\end{tikzpicture}
\caption{Two levels of substitution, shown schematically. The first
erasure is \(bc\). Even the inactive position with filled type \(0\)
receives a replacement. Its entire block disappears because a leaf is
visible only if every flag on its path is active.}
\label{fig:dy-substitution}
\end{figure}%
}
\usepackage{float}
\usepackage{lineno}
\usepackage{comment}
\usepackage[numbers]{natbib}
\definecolor{linkblue}{RGB}{26,62,111}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Testing Dyck Languages with Quantum Queries}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\LCS}{LCS}
\DeclareMathOperator{\Dyck}{Dyck}
\DeclareMathOperator{\Ham}{d_{\mathrm H}}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\EE}{\mathbb E}
\begin{document}

\linenumbers

\title{\textbf{Quantum Testing of Dyck Languages}}
\author{
  Niranka Banerjee\thanks{Department of Information Engineering, Mie University, Japan. Email: \texttt{banerjee@eng.mie-u.ac.jp}.}
  \and
  Akinori Kawachi\thanks{Department of Information Engineering, Mie University, Japan. Email: \texttt{kawachi@info.mie-u.ac.jp}.}
}

\maketitle
\begin{abstract}
The Dyck language $\Dyck_m$ consists of all properly nested words over $m$ types of brackets.
Testing of $\Dyck_m$ asks how many queries does it take to tell a
word of length $n$ belonging to $\Dyck_m$ from one that requires more
than $\varepsilon n$ character substitutions to become a Dyck word?
 For every fixed number $m\ge2$ of bracket types and
every sufficiently small fixed $\varepsilon>0$, we prove that the
bounded-error quantum query complexity is
\[
 \exp\!\left(\Theta(\sqrt{\log n\,\log\log n})\right).
\]
The randomized query complexity is $n^{2/5+o(1)}$~\cite{JPR26, FMS17, Strauss26}. Thus, we show that Dyck language testing admits
a \emph{superpolynomial quantum speedup}, although deciding membership without
a distance promise takes linearly many queries both classically and quantumly.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Dyck language \(\Dyck_m\) consists of all properly nested words over
\(m\) types of brackets. Checking membership in this language is a familiar
application of a stack: we read the word from left to right, storing the
openings that have not yet been matched. Suppose, however, that we do not
need to detect every error in the word, but only want to distinguish a
well-formed word from one that would require changing a substantial
fraction of its characters. How much of the word do we need to read?

More formally, for \(0<\varepsilon<1\), an \(\varepsilon\)-tester is given
query access to a word \(x\) of known length \(n\) over the bracket alphabet
of \(\Dyck_m\). It must accept if \(x\in\Dyck_m\) and reject if
\(\Ham(x,\Dyck_m)>\varepsilon n\), with probability at least \(2/3\)
in each case. Here
\(\Ham(x,\Dyck_m)\) is the minimum number of character substitutions
needed to turn \(x\) into a word in \(\Dyck_m\). A substitution may change
the type of a bracket, its orientation, or both. There is no requirement
on inputs outside this promise. We consider even values of \(n\), since
words of odd length can be rejected without querying them.

An interesting feature of Dyck testing, observed by Alon, Krivelevich,
Newman, and Szegedy~\cite{AKNS01}, is the difference between having one
bracket type and having two. For a single type, it is enough to check that
the total numbers of openings and closings agree and that in no prefix
are there more closings than openings. They showed that this language is
testable with a constant number of queries for fixed \(\varepsilon\).
With two types, even knowing that these conditions hold is not enough:
the tester must also determine whether the brackets that match have the
same type.

To see where the difficulty lies, consider a word with \(k\) openings
followed by \(k\) closings. The matching is known in advance, so we can
simply sample mirror pairs. If the word needs more than
\(2\varepsilon k\) substitutions to become valid, then more than
\(2\varepsilon k\) pairs must disagree in type; otherwise changing the
offending closings would suffice. Thus \(O(1/\varepsilon)\) sampled pairs
detect a far word with constant probability. Now insert copies of \texttt{()} at arbitrary positions among the openings. The types
that must agree with the suffix of closings have not changed, but their positions are no longer known (Figure~\ref{fig:dy-positions}). The difficulty in testing such a word is
not so much comparing two brackets as finding out which brackets should
be compared.

\DyckPositions

Classically, this difficulty turns out to be substantial. Fischer,
Magniez, and Starikovskaya~\cite{FMS17} gave an
\(O(n^{2/5+\delta})\)-query randomized tester for every fixed \(\delta>0\),
and recent independent lower bounds of Strauss~\cite{Strauss26} and
Jackman, Palit, and Raskhodnikova~\cite{JPR26} show that
\(\Omega(n^{2/5})\) queries are necessary. Thus, for fixed \(m\ge2\) and
sufficiently small fixed \(\varepsilon>0\), the classical randomized query
complexity is \(n^{2/5+o(1)}\). Deciding membership in \(\Dyck_m\) without a distance promise
takes \(\Theta(n)\) quantum queries with bounded error, even for
\(m=1\)~\cite{AGS19}. For one bracket type, Ambainis et al.~\cite{ABIKKPSV20}
showed that \(O(\sqrt n(\log n)^{k/2})\) quantum queries suffice
to decide whether a word is well formed and has nesting depth at
most \(k\). For \(1\le k\le\log n\), they also proved a lower
bound of \(\Omega(c^k\sqrt n)\) for some constant \(c>1\).
Since a classical algorithm can read the entire word in \(n\)
queries, the quantum speedup for recognition is at most quadratic
in this range.

We return to \(\Dyck_m\) with \(m\ge2\) and unrestricted nesting
depth. Can the distance promise alone give a superpolynomial
quantum speedup over the best randomized tester?

Write \(R_{\varepsilon,m}(n)\) and \(Q_{\varepsilon,m}(n)\) for the minimum
worst-case numbers of queries of a randomized and a quantum
\(\varepsilon\)-tester, respectively. We work in the standard quantum
property-testing model~\cite{BFNR08,MW16}, where a query can be made at an
address in superposition and computation and workspace between queries
are unrestricted.
Our main result determines \(Q_{\varepsilon,m}(n)\) up to constant factors
in the exponent.

\begin{theorem}[Quantum complexity of Dyck testing]\label{thm:main}
There are absolute constants \(c,\varepsilon_0>0\) such that, for every
fixed \(m\ge 2\) and fixed \(0<\varepsilon\le\varepsilon_0\), there are
constants \(C,n_0>0\) for which every even \(n\ge n_0\) satisfies
\[
  \exp\!\left(c\sqrt{\log n\,\log\log n}\right)
  \;\le\; Q_{\varepsilon,m}(n) \;\le\;
  \exp\!\left(C\sqrt{\log n\,\log\log n}\right).
\]
The upper bound holds for every fixed \(m\ge 1\) and every fixed
\(0<\varepsilon<1\), with \(C\) and \(n_0\) allowed to depend on
\(m,\varepsilon\).
\end{theorem}

For fixed \(m\ge 2\) and sufficiently small fixed \(\varepsilon>0\),
our quantum tester uses \(n^{o(1)}\) queries, whereas every randomized
classical tester needs \(\Omega(n^{2/5})\) queries, even when choosing
queries adaptively~\cite{Strauss26,JPR26}.
Thus Dyck testing admits a \emph{superpolynomial quantum speedup}.

The lower bound in Theorem~\ref{thm:main} shows that the quantum
query complexity still grows faster than every fixed power of
\(\log n\). It lies on the \(L_n[1/2]\) scale familiar from estimates
of running time in computational number theory and
cryptography~\cite[Examples~2.58 and 2.61]{MVOV96}. 

To our knowledge, Theorem~\ref{thm:main} gives the first nontrivial
quantum bounds for testing \(\Dyck_m\) with \(m\ge2\) and no bound on
the nesting depth, and the two bounds match up to the constant in the
exponent. Our lower bound already holds for inputs using just two
types, even when substitutions may introduce any of the \(m\) types.

More quantitatively, the proof of the upper bound gives
\[
 Q_{\varepsilon,m}(n)
 \le
 \exp\!\left(
 O\!\left(
 \sqrt{\frac{\log n}{\log\log(n+2)}}
 \log\frac{\log(n+2)}{\varepsilon}
 \right)
 \right).
\]
The query count is independent of the alphabet size in the
character-query model used here. For the lower bound, the constants
in the binary encoding of Section~\ref{sec:encoding} allow us to take
\(\varepsilon_0=11/11700\).

\subsection{Related work}

Alon et al.~\cite{AKNS01} initiated the study of property testing for
formal languages by showing that every fixed regular language is
testable with a constant number of queries for fixed \(\varepsilon\).
Bathie, Fijalkow, and Mascle~\cite{BFM25} later characterized
the optimal dependence on \(\varepsilon\) for nonadaptive testers
with one-sided error. Such testers choose all query positions
in advance and always accept words in the language.

Dyck languages play a central role in the study of context-free
languages. By the Chomsky--Sch\"utzenberger theorem~\cite{CS63}, every
context-free language is the homomorphic image of the intersection of
a Dyck language with a regular language. This representation gives no
immediate reduction for property testing, since it need not preserve
Hamming distance or query access.

For Dyck languages of bounded depth, the result of Alon et al. applies
directly, since a finite automaton can store the entire stack. Even
without a depth bound, Alon et al.~\cite{AKNS01} gave a constant-query
tester for one bracket type, provided errors are allowed in both
directions. They also showed that this allowance is necessary: a
classical tester that must always accept well-formed
words needs \(\Omega(n)\) queries even for one type and fixed
\(0<\varepsilon<1/4\).

For two bracket types, Alon et al. proved an \(\Omega(\log n)\) lower
bound even with two-sided error. Parnas, Ron, and Rubinfeld~\cite{PRR03}
subsequently showed that the query complexity lies between
\(n^{1/11}\) and \(n^{2/3}\), up to logarithmic factors.

To see how string comparison enters the lower bounds, return to our
opening example. Replace each inserted pair \texttt{()} by a blank.
Record the opening types from left to right, retaining the blanks, and
the closing types from right to left. The word is well formed exactly
when the two strings agree after we erase the blanks. A query, however,
specifies a position in the string \emph{before} the blanks are erased.

Fischer, Magniez, and Starikovskaya~\cite{FMS17} allowed blanks in
both strings. They called this problem \emph{Truestring Equivalence}
and reduced it to Dyck testing, raising the lower bound to
\(\Omega(n^{1/5})\). Their recursive tester for Dyck languages used
\(O(n^{2/5+\delta})\) queries for every fixed \(\delta>0\).

The upper bound turned out to have the right exponent. In 2026,
Strauss~\cite{Strauss26} and Jackman, Palit, and
Raskhodnikova~\cite{JPR26} independently proved an \(\Omega(n^{2/5})\)
lower bound. When all queries are chosen in advance, both proved
an \(\Omega(\sqrt n)\) lower bound, and Strauss gave an
\(O(n^{1/2+\delta})\) upper bound for every fixed \(\delta>0\).
These bounds hold for fixed \(m\ge2\) and sufficiently small fixed
\(\varepsilon>0\).

Strauss obtained the lower bounds for Truestring Equivalence itself,
under the name \emph{Residual-String Equality}. Jackman et al. used
the related \emph{Hidden String} language to show that testing can
require polynomially many queries even for certain deterministic
linear grammars. For one bracket type they obtained the sharp bound
\(\Theta(\varepsilon^{-2})\) for sufficiently large even \(n\) and
extended their tester to more general excursion languages, in which
the height may change by several units in a single step.

\subsubsection*{Superpolynomial quantum query speedups}

In a seminal work, Beals et al.~\cite{BBCMW01} ruled out superpolynomial quantum query
speedups for total Boolean functions. Early separations, which includes
recursive Fourier sampling~\cite{BV97} and Simon's
problem~\cite{Simon97}, exploit promises about the input.
In the search version of Simon's problem, the task is to find a
nonzero period known to exist. Buhrman et al.~\cite{BFNR08}
obtained an exponential speedup for a related property testing
problem. Their tester distinguishes Boolean functions with a
nonzero XOR period from those far from every such function.

Table~\ref{tab:dyck-speedups} contain a list of problems known to have super polynomial quantum speed ups. In every row except the last (Dyck Testing),
the quantum upper bound is at most polylogarithmic in the input
length, measured in oracle entries. For Dyck testing with fixed
\(m\ge2\) and sufficiently small fixed \(\varepsilon>0\),
Theorem~\ref{thm:main} shows that \(n^{o(1)}\) queries suffice,
yet the quantum query complexity grows faster than every fixed
power of \(\log n\).

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Problem & Main technique & Randomized & Quantum \\
\midrule
\multicolumn{4}{@{}l}{\emph{Other oracle problems}} \\
Recursive Fourier sampling~\cite{BV97} & Learn hidden strings recursively
  & \(d^{\Omega(\log d)}\) & \(d^{O(1)}\) \\
Simon's problem~\cite{Simon97} & Solve linear equations
  & \(\Omega(2^{d/2})\) & \(O(d)\) \\
Oracle order finding~\cite{Cleve04} & Fourier sampling on a cycle
  & \(\Omega(2^{d/3}/\sqrt d)\) & \(O(1)\) \\
Welded trees of height \(d\)~\cite{CCDFGS03,JZ25} & Quantum walk between roots
  & \(2^{\Omega(d)}\) & \(O(d)\) \\
Forrelation~\cite{AA15} & Detect Fourier correlation
  & \(\Omega(2^{d/2}/d)\) & \(O(1)\) \\
Generalized Forrelation~\cite{BansalSinha21,SSW23} & Repeated Fourier transforms
  & \(\Omega(N^{1-\delta})\) & \(O_\delta(1)\) \\
\midrule
\multicolumn{4}{@{}l}{\emph{Property testing}} \\
Periodicity testing~\cite{BFNR08,FMSS09} & Test periods by Fourier sampling
  & \(\Omega(2^{d/2})\) & \(O(d)\) \\
Function isomorphism~\cite{ABCGM13,HLM17} & Test variable permutations jointly
  & \(\Omega(2^{d/2}/d^{1/4})\) & \(O(d\log d)\) \\
Graph property testing~\cite{BCGKKPW20} & Pair roots by quantum walks
  & \(2^{\Omega(k)}\) & \(k^{O(1)}\) \\
Tolerant junta testing~\cite{BaoEtAl26,TY26} & Fourier sampling for influence
  & \(k^{\Omega(\log k)}\) & \(k^{O(1)}\) \\
Fourier dimension testing~\cite{GOSSW11,Chen26Fourier} & Rank of Fourier samples
  & \(\Omega(2^{k/2})\) & \(O(k)\) \\
Two even palindromes~\cite{AKNS01,HLM17,Senge26} & Test possible mirror pairings
  & \(\Omega(\sqrt n)\) & \(O(\log n)\) \\
\midrule
\textbf{Dyck testing} (this work) & Compare ordered lists recursively
  & \(n^{2/5+o(1)}\) & \(e^{\Theta(\sqrt{\log n\,\log\log n})}\) \\
\bottomrule
\end{tabular*}
\caption{Selected superpolynomial quantum query speedups. We give
randomized lower bounds and quantum upper bounds for bounded error.
The last row combines the classical bounds~\cite{FMS17,JPR26,Strauss26}
with Theorem~\ref{thm:main}.}
\label{tab:dyck-speedups}
\smallskip
\begin{minipage}{\linewidth}\footnotesize
In the rows with parameter \(d\), the input has at least \(2^d\)
entries. Here \(d\) is the bit length of a function argument, the
length of the root string in recursive Fourier sampling, or the
height of the welded trees. Recursive Fourier sampling has logarithmic
depth. An order query returns \(\pi^a(x)\) for a permutation \(\pi\)
of \(d\)-bit strings and a \(2d\)-bit exponent \(a\). Generalized
Forrelation has \(N\) input bits and fixed \(0<\delta<1\).

\smallskip
The graph test uses adjacency lists and complete binary trees of
depth \(k\). For junta and Fourier dimension testing, \(k\) is at
most the number of variables, so the truth table has at least
\(2^k\) entries. A \(k\)-junta depends on at most \(k\) variables.
The tolerant test uses distance thresholds \(1/2-1/k\) and
\(1/2-1/(2k^2)\). A function has Fourier dimension at most \(k\)
if its value is determined by \(k\) parities. The other tests use
sufficiently small fixed \(\varepsilon\). Words have even length
\(n\), with fixed \(m\ge2\) for Dyck testing.
\end{minipage}
\end{table}

The closest comparison to our problem in the list is with testing whether a word is the
concatenation of two even-length palindromes~\cite{AKNS01,PRR03}.
Alon et al.~\cite{AKNS01} presented their \(\Omega(\sqrt n)\)
lower bound for this problem as a warm-up for their lower bound
for testing \(\Dyck_2\).

The logarithmic quantum upper bound for the palindrome problem
follows from Harrow, Lin, and Montanaro~\cite[Theorem~2]{HLM17}.
Given \(M\ge2\) permutations of \(n\) positions, their tester
accepts if some permutation maps one string exactly to the other
and rejects if every permutation leaves at least \(\varepsilon n\)
disagreements. It uses \(O(\varepsilon^{-1}\log M)\) quantum
queries with bounded error.

For each admissible split into two even-length pieces, reverse
each piece in place and compare the result with the original word.
Each mismatched mirror pair contributes two disagreements and
takes one substitution to repair. Thus a word \(\varepsilon\)-far
from the language disagrees with its image in more than
\(2\varepsilon n\) positions for every split. Since there are only
\(O(n)\) splits, the theorem gives an \(O(\log n)\)-query tester
for fixed \(\varepsilon\). Senge~\cite[Section~10.33.25 of v1]{Senge26}
obtained the same bound using coset states to find a hidden
reflection of the cyclic word. This improves on the
\(O(n^{1/3}\log n)\)-query tester of Khadiev and Serov~\cite{KS24}.

For palindromes, knowing the split tells us exactly which positions
to compare. In our opening example, even knowing where the suffix
begins leaves the matching undetermined. In
Figure~\ref{fig:dy-positions}, moving an inserted \texttt{()} across
the third original opening shifts the partner of the third closing
from the right by two positions.

More generally, start with \(t+2\) openings followed by \(t+2\)
closings. For each of the middle \(t\) openings, independently
insert a copy of \texttt{()} immediately before or after it.
Each of these \(t\) openings is now first or last in its block
of three. The \(2^t\) choices therefore give distinct matchings
with the same suffix. Since \(n=4t+4\), listing all these matchings
requires \(M\ge2^t\) permutations, and the \(O(\log M)\) guarantee
gives no sublinear bound for this direct approach.

Our tester exploits a simple observation. Although the insertions
can change the positions of the original openings, they preserve
their relative order. A test of whether two short lists agree
gives only a yes or no answer. We need the lists themselves for
the next comparison, so we represent each by a quantum state that
serves as one letter in a longer list. This lets us compare lists
recursively without first locating each bracket's partner.

\subsection{Proof overview}\label{sec:overview}

We number the original openings from left to right, skipping the
inserted pairs. We call an opening's number in this list its
\emph{rank}. A query specifies a position in the word, whereas the
matching is determined by rank. Our tester exploits the order that the insertions preserve.

\subsubsection{The upper bound}\label{sec:overview-upper}

Suppose we knew the matching obtained by ignoring types. We could count
the unmatched brackets and sample matched pairs, just as in the opening
example. Can we get by without finding the partner of any particular
bracket?

Following the classical testers~\cite{PRR03,FMS17}, split the word in half
and match within each half, ignoring types. If $a$ openings remain on the
left and $b$ closings on the right, then $k=\min\{a,b\}$ pairs form across
the cut. Read the last $k$ such openings from left to right and the first
$k$ such closings from right to left. Partners now occupy the same rank in
the two lists. In a Dyck word their types agree.

It is tempting to count disagreements. But changing the orientation of
one bracket can change many partners. A common subsequence tells us which brackets we can leave alone if we pair them differently.
In Figure~\ref{fig:dy-bridge}, all four pairs across the cut
disagree in type, yet two substitutions suffice. Since a pair must
enclose an even number of positions, we attach the position parity to each
opening type and its complement to each closing type~\cite{FMS17}.

\smallskip
Now split the halves recursively. At each internal node $v$, call the two
lists of labels the \emph{bridge words} $u_v,w_v$, write $k_v$ for their
length and put $d_v=k_v-\LCS(u_v,w_v)$, where $\LCS$ denotes the length of
a longest common subsequence. Surprisingly, we can choose a longest
common subsequence independently at every cut. The resulting pairs
never cross, and parity lets us fill the gaps. If $E$ positions remain
unmatched in the orientation matching of the whole word,
Lemma~\ref{lem:upper-repair} gives
\[
 \Ham(x,\Dyck_m)\le E+2\sum_v d_v .
\]

\DyckBridge

We can estimate $E$ by sampling the height walk, which rises by one at
each opening and falls by one at each closing. If $E<\varepsilon n/3$
and the word is far, then $\sum_v d_v>\varepsilon n/3$. Each pair crosses
just one split and each position belongs to at most
$D=\lceil\log_2 n\rceil$ internal intervals $I_v$. Thus
$\sum_v k_v\le n/2$ and $\sum_v|I_v|\le nD$.

We can afford to discard cuts where $d_v$ is small compared with $k_v$,
or $k_v$ is small compared with $|I_v|$. Choosing a uniform depth and a
uniform position finds a remaining cut with probability
$\Omega(\varepsilon/D)$ (Section~\ref{sec:bridge-sampling}). At such a
\emph{useful} cut, $d_v=\Omega(\varepsilon k_v)$ and
$k_v=\Omega(\varepsilon |I_v|/D)$.

\medskip
Sampling a cut costs no queries. Reading even the first entry of a bridge
word can be expensive. Imagine a stack of alternating round and square
openings. Miss the first opening and every subsequent comparison by rank
is wrong. Yet a shift by one aligns the entire common interior.
\emph{Can we forget where a list starts and still remember the order
of its letters?}

Averaging a superposition of position--letter pairs over all translations
would erase too much. Only the letter counts would remain. Shift two
copies together, though, and the distance between the two positions
survives. We can still tell, for instance, how often a round opening
is followed immediately by a square one
(Figure~\ref{fig:dy-shift}).

\DyckShift

We use several copies in this way to compare whole windows of letters
(Section~\ref{sec:states}). If one shift aligns most of the windows and
the paired windows have long common subsequences, we can take disjoint
windows and concatenate their matches. This gives a long common
subsequence of the lists, up to a small loss at the ends. We can
therefore compare windows recursively, allowing a fresh choice of origin
inside each window.

\smallskip
At scale $M_i=M_0b^i$, the \emph{field} $F=F_i(w)$ is a uniform
superposition over starts in a cyclic register of size $D_i=16M_i$. At
level zero we store the letter at that start in a second register. At
higher levels the second register holds the recursively constructed state
of the window of length $M_{i-1}$ there. Invalid starts have their own
tag, and the windows themselves never wrap around.

\medskip
\begin{samepage}
Let $P$ project onto the subspace invariant under shifting all the
starts together. With $r$ copies of $F$ and $r$ of its conjugate,
our comparison state is
\[
 \Phi_i(w)=
 \frac{P(F^{\otimes r}\otimes\overline F^{\otimes r})}
      {\norm{P(F^{\otimes r}\otimes\overline F^{\otimes r})}} .
\]
\end{samepage}
Before normalization the inner product for $F,F'$ is
$D_i^{-1}\sum_g|\langle F,U_g F'\rangle|^{2r}$, where $U_g$ shifts the
start by $g$. Every term is nonnegative. Taking $F'=F$ and $g=0$ gives a
lower bound of $1/D_i$ on the squared norm of the projection. If every
shift loses a little overlap, the power $2r$ can offset the factor $D_i$
from normalization.

To pay for the uncovered ends of the disjoint windows we lower the
relative deficit threshold by $\Theta(\varepsilon/H)$ at each of at most
$H$ steps. For $r=\Theta((H/\varepsilon)\log n)$ and $b$ large enough,
the states at a useful cut have overlap at most $1/4$
(Theorem~\ref{thm:upper-separation}). Conversely, if only $d$ letters
lie outside a common interior, the squared distance is $O(r^2d/M_i)$
(Lemma~\ref{lem:upper-endpoints}). We pay for those letters only once.
When the interiors line up, the windows inside them agree exactly.

\medskip
If we relied on the $1/D_i$ guarantee to prepare the state, we would
have to allow $O(\sqrt{D_i})$ rounds of amplitude amplification. In the
Fourier basis we just need two groups of $r$ frequencies with equal sums
modulo $D_i$. \emph{Why choose the copies in advance?}

Prepare two larger groups and consider all pairs of $r$-subsets. With
$O(r^2)$ copies per group at constant accuracy, the number $K$ of successful
pairs concentrates despite the overlap between subsets. Choosing uniformly
among them introduces an amplitude factor $1/\sqrt K$. We cancel it by
a rotation proportional to $\sqrt K$, scaled using a coherent estimate
of $\mathbb E K$ and clipped on the upper tail. This is a form of
quantum rejection sampling~\cite{ORR13}.

Even a phase depending on the estimate could keep us from erasing it.
Phase-preserving amplification~\cite{GSLW19} lets us prepare the state
cleanly to error $\delta$ with $O(r^2\log^2(1/\delta))$ calls to the
underlying preparations, their conjugates and their inverses
(Theorem~\ref{thm:upper-prep}, Appendix~\ref{app:coherent-preparation}).

\medskip
We can now return to the opening we missed. How do we go from a rank to a position?

Reverse the right half and interchange opening and closing orientations,
keeping the original labels. Both bridge words are now suffixes of stacks
of unmatched openings. The surviving openings are the last upward steps
from successive levels of the height walk. An approximate walk gives us
the desired window up to errors at the ends, just the errors our
comparison tolerates.

Two consecutive survivors can have an arbitrarily long Dyck word between
them. A window of $\ell$ survivors can thus span almost the whole input
interval of length $L$. But few windows can do so.

Let $c(j)$ be the last cut where the estimated walk is at most $j$ above its estimated minimum.
Figure~\ref{fig:dy-walk} shows how the cuts $c(1)$ and $c(3)$
isolate two surviving openings when the walk is known exactly.
Even a poor estimate makes $c(j)$  nondecreasing. Each position lies in $[c(j),c(j+\ell))$ for at most
$\ell$ starts, so the spans sum to at most $\ell L$. Squared errors
average over starts, allowing us more error on a long span
(Section~\ref{sec:residual}, Theorem~\ref{thm:upper-resprep}).

\DyckWalk

\smallskip
At a sampled cut we estimate the bridge length, choose a scale, refine
the cuts and run a SWAP test~\cite{BCWW01}. For overlap $z$ this rejects
with probability $(1-|z|^2)/2$. Equal ideal states pass. At a useful cut
the ideal rejection probability is at least $15/32$. Even allowing for
errors, $O(D/\varepsilon)$ trials suffice (Section~\ref{sec:upper-tester}).

A large ratio $b$ shortens the recursion but makes the height estimates
more expensive. Their cost is added to the child cost before
invariant-state preparation multiplies the sum. Thus we pay the factor
$b^2$ only once. At fixed proximity, taking $b\asymp n^{1/(H+1)}$ gives
$b^2(\log n)^{O(H+1)}$ queries. Balancing $\log n/(H+1)$ against
$(H+1)\log\log n$ gives $H\asymp\sqrt{\log n/\log\log n}$ and the upper
bound $\exp(O(\sqrt{\log n\,\log\log n}))$.

\subsubsection{The lower bound}\label{sec:overview-lower}

How much easier would testing be if we knew one list exactly?
Return to the inserted pairs \texttt{()}. We will give away the
entire suffix of closings. In fact, we will tell the algorithm the only
two possible lists of surviving opening types. All it has to decide is
which one we hid.

Think of a locally matched pair as a blank. Deleting the blanks from a
\emph{masked word} gives its \emph{erasure}. For instance,
$0\,\square\,1\,\square$ and $\square\,0\,\square\,1$ both erase to $01$.
Comparing an erasure with a public reference is a special case of
Truestring Equivalence~\cite{FMS17}.

Start a periodic word at a uniformly random offset. One classical
query sees a uniform position. Two can reveal a correlation at a chosen
distance, and a quantum algorithm can examine many such correlations in
superposition. But we have another difficulty even before we get to the
correlations. \emph{ How can we shift the word without changing its erasure?}

This is where the long runs of zeros in Section~\ref{sec:masked-code}
come from. Moving the periodic part $t$ places to the left costs us
$t$ leading zeros and gives us $t$ extra trailing zeros. Expose $t$
extra zeros on the left and hide $t$ on the right, and the erasure is
restored. Figure~\ref{fig:dy-reservoirs} illustrates this for $t=1$.

For a period of length $P$ we keep $RP$ zeros in reserve on each side,
half visible. For $0\le t<P$ choose the changes uniformly among eligible
positions. Each flag changes with probability at most $2/R$. Replacing
the random flags by the original public flags therefore costs
$O(F/\sqrt R)$ in norm over $F$ flag queries, by a hybrid argument.
We take $R=\Theta(F^2)$. 

\DyckReservoirs

\medskip
That leaves the correlations within the period. To hide a label
$a\in\mathbb F_Q$, we give each position $k$ coordinates modulo one,
using its residues modulo $k$ large primes. Here $k$ is a new parameter.
The position also selects a row $A_r=(1,r+2,\ldots,(r+2)^{k-1})$.
Take the inner product modulo one, divide the circle into $Q$ equal bins,
apply the row's invertible affine map $x\mapsto\alpha_rx+\beta_r$ to the
bin number and add $a$.

Adding $a$ has the same effect as moving along the circle by $d_r(a)/Q$,
where $d_r(a)$ represents $\alpha_r^{-1}a$. For any sign function of
the letter, the Fourier coefficient at mode $m$ therefore acquires a
phase $e^{2\pi i m d_r(a)/Q}$.

What survives averaging over the offset? In the output density matrix
two terms of different frequencies modulo $P$ have a relative phase that
averages to zero. Could equal frequencies carry different label phases?
For short expansions with bounded frequencies, reducing the equality
modulo the primes gives the integer relation
\[
 \ell\mathbf 1+\sum_r m_r A_r=0 .
\]
The row $\mathbf 1=(1,\ldots,1)$ accounts for the moving ends of the
periodic part, and $m_r$ is the signed sum of the modes using row $r$.
Here is why we chose Vandermonde rows. If fewer than $k$ distinct rows
$A_r$ occur, they and $\mathbf 1$ are linearly independent. Every $m_r$
vanishes, so the label phases cancel.

How short is short enough? Give the algorithm separate access to flags and filled letters, or
\emph{types}. A weak call to a type-sign reflection $J$ is
$e^{i\theta J}=\cos\theta\,I+i\sin\theta\,J$. Only the second term
reads the letter, so we charge \emph{exposure} $|\sin\theta|$. Each reflection in the expansion brings a sine factor. With total
exposure at most $k/100$ we can discard terms with more than
$\lfloor k/4\rfloor$ reflections at small cost. Even two retained terms together use fewer
than $k$ rows.

The resulting distributions $\mu_a$ have fixed erasures $C_a$ of length
$L_0$. With $F$ flag queries and this exposure, the averaged outputs for two labels differ
by at most $1/10$ in trace norm (Theorem~\ref{thm:masked}). This holds even
for coherent queries to arbitrarily many independent samples sharing the
label. The offsets average independently, and we can bound the Fourier
errors without paying for the number of samples
(Sections~\ref{sec:masked-fourier} and~\ref{sec:masked-average}).

\medskip
Increasing $k$ is expensive, since our period has
$\log P=O_\rho(k^2\log(kH))$ for depth $H$ and a small constant $\rho$.
Instead start with one letter $a$. At each of $H$ levels replace every
filled letter $b$ by an independent sample from $\mu_b$. A leaf is visible
if all its flags are active. The visible positions are random, yet the erasure is exactly $C^{\circ H}(a)$, where $C$ replaces $b$ by $C_b$
(see Figure~\ref{fig:dy-substitution} for $H=2$).

\DyckSubstitution
An alignment can cross block boundaries. Write each parent letter above
its $L_0$ positions (Section~\ref{sec:encoding}). Among matches whose
parents agree, take the first and every $L_0$th thereafter. They give an
alignment of the parents, so equal parents contribute at most the old
relative LCS.

For unequal parents we choose maps giving LCS at most $\rho L_0/H$
per block pair (Section~\ref{sec:masked-distance}). An alignment of two
encoded length-$M$ words visits at most $2M-1$ block pairs, since each
change advances at least one index. Hence the relative LCS grows by at
most $2\rho/H$ per level and reaches at most $2\rho$ from distinct roots
(Lemma~\ref{lem:substitution}). More than half the positions remain
visible. A binary code with markers preserves a constant deficit
(Lemma~\ref{lem:binary}).

Now double each visible bit into two openings, replace each blank by
\texttt{()}, and read the reference backwards, writing two closings per
bit~\cite[Lemma~2.5]{FMS17}. For erasure $u$ and reference $v$ of length
$M$, the bracket word $z$ satisfies $\Ham(z,\Dyck_m)=2(M-\LCS(u,v))$.
Keep the blocks of a longest common subsequence and turn each other doubled block
into a local pair with one change. Conversely, a repair of cost $t$ leaves
a common subsequence of the doubled words of length at least $2M-t$
(Lemma~\ref{lem:repair-lower}). Using the binary erasure of root $0$ as
reference makes root $0$ valid and root $1$ far.

\medskip
We have kept the words far apart through all \(H\) substitutions.
It remains to show how the query costs accumulate, even though a
quantum algorithm can query all the inner instances in superposition
without deciding the value of any intermediate letter.

Since every valid word differs from every far word in more than
\(\varepsilon n\) positions, the positive-weight adversary method gives
at most a constant lower bound for fixed \(\varepsilon\)~\cite{HLS07,MW16}.
We use the negative-weight adversary method~\cite{HLS07,HLS05,LMRSS11}
to bound how much one query can change a weighted overlap
(Section~\ref{sec:composition}). A norm-one matrix may concentrate
on rare inputs. We need it to attain its norm on the square-root
probability vectors \(u_a\) of our distributions,
since they tensor together under substitution.

Here we use hardness for many copies. Give flags full strength and types
exposure $k/F$, where $F\ge k$. Even $\lfloor F/100\rfloor$ calls fit both budgets, so
$\Omega(F)$ calls are necessary. Adapting the argument of Ben-David and Ebtehaj~\cite{bd-e}
gives contractions $M_a$ with $M_a u_a=u_0$ and $M_a^\dagger u_0=u_a$
(Proposition~\ref{prop:weighted-vector}, Appendix~\ref{app:weighted-vector}).
Keeping only entries where a flag differs leaves norm $O(1/F)$.
For a type sign the bound is $O(1/k)$.

Embedding the label spaces isometrically into one common space gives
blocks $K_{ab}$ with $K_{ab}u_b=u_a$ and $K_{aa}=I$. The first identity
preserves the initial overlap. The second makes an inner query contribute
only where the parent letters differ. Each substitution multiplies the
bound for a type query by $\lambda=C_1/k$ for an absolute $C_1$.

A blank can come from an inactive flag anywhere on the path. A flag at
depth $h$ inherits the savings on its $h-1$ ancestors and contributes
$O(\lambda^{h-1}/F)$. For $k\ge2C_1$ these contributions sum to
$O(1/F)$. The leaf type contributes $O(\lambda^H)$. A constant drop in
overlap therefore requires $\Omega(\min\{F,(k/C_1)^H\})$ masked queries
(Lemma~\ref{lem:recursive}).

\smallskip
A large flag budget costs us reservoirs of length $\Theta(F^2P)$ at
every level. Taking $k=\lfloor H^{1/3}\rfloor$ and $F=k^{4H}$ gives
$\exp(\Omega(H\log H))$ queries. Since $\log P=o(\log F)$, the bracket
length satisfies $\log n_H=O(H^2\log H)$.

The same depth $H\asymp\sqrt{\log n/\log\log n}$ that balanced the
tester's costs fits the hard instance into length $n$ for a small enough
constant (Section~\ref{sec:lower-length}). Uniform repetition before
encoding and padding with neutral pairs preserve a constant gap at
every larger even length (Corollary~\ref{cor:even-length}). Thus even with the entire closing suffix in plain sight, telling which list
of openings reaches it takes $\exp(\Omega(\sqrt{\log n\,\log\log n}))$ queries.

\section{Preliminaries}\label{sec:prelim}

We index words starting from zero. For a word $x$ of length $n$, a cut is
an integer in $\{0,\ldots,n\}$, and $x[i:j]$ denotes the substring from
position $i$ through position $j-1$. For two words $u,v$, we write
$\LCS(u,v)$ for the length of a longest common subsequence and call
$\max\{|u|,|v|\}-\LCS(u,v)$ their subsequence deficit. For words of equal
length, $\Ham(u,v)$ denotes the number of positions at which they differ.
For a language $L$, we write
$\Ham(x,L)=\min_{y\in L,\,|y|=|x|}\Ham(x,y)$, with the minimum taken to
be $+\infty$ if no such $y$ exists. We say that $x$ is $\varepsilon$-far
from $L$ if $\Ham(x,L)>\varepsilon|x|$. All logarithms are natural unless
a base is specified, and $\widetilde O$ suppresses logarithmic factors.

Let $o_a$ and $c_a$ denote the opening and closing brackets of type $a$,
respectively. A word belongs to $\Dyck_m$ if and only if its positions
admit a perfect noncrossing matching in which each pair consists of an
opening followed by a closing of the same type.

When we ignore bracket types and match each closing to the most recent
available opening, we call the resulting matching the
\emph{orientation matching}. Closings with no available opening remain
unmatched. Unless otherwise specified, the orientation matching of an
interval is computed independently within that interval, starting with
an empty stack. All unmatched closings then precede all unmatched
openings.

The height profile $h(t)$ of a bracket word is the number of openings
minus the number of closings before cut $t$, with $h(0)=0$.
For an interval considered as a word, cuts are indexed relative to
its left endpoint, and its height profile starts at zero.

We fix an injective fixed-length binary encoding $\mathrm{enc}$ of the alphabet. A
quantum character query to $x$ is the unitary
 $O_x\ket{i,z}=\ket{i,z\oplus\mathrm{enc}(x_i)}$.
We count only calls to the input oracle, including those used for
uncomputation; input-independent operations are unrestricted. A query
that is controlled by another register, or that may use a dummy address,
can be implemented with at most two calls to $O_x$: we compute the answer
into an auxiliary register, use it conditionally, and uncompute it.
Since $O_x$ is real and is its own inverse, reversing or complex
conjugating a circuit does not increase its query cost. Measurements
may be deferred.

All Hilbert spaces are finite-dimensional and complex.
We take the inner product $\langle u,v\rangle$ to be conjugate-linear
in its first argument and linear in its second.
We write $\norm{\cdot}$ for the Euclidean norm of vectors and the
operator norm of matrices, and $\norm{\cdot}_1$ for the trace norm.
Complex conjugation is taken in the computational basis.
We write $\overline{v}$ for the entrywise complex conjugate of $v$,
$A^\dagger$ (or $A^*$) for the adjoint of $A$, and $A\circ B$ for
the entrywise product of matrices.

When differentiating maps involving complex conjugation, we regard
the underlying complex vector spaces as real vector spaces equipped
with the inner product $\operatorname{Re}\langle u,v\rangle$.

The trace distance between density operators $\rho,\sigma$ is
$\norm{\rho-\sigma}_1/2$. It bounds the difference in probability
of any measurement outcome. For a finite distribution $\nu$, its
\emph{square-root vector} is $\sum_x\sqrt{\nu(x)}\ket{x}$.

\emph{ Clean state preparation:}
We say that a unitary circuit $A_x$ prepares a unit vector
$\ket{\psi_x}$ cleanly to error $\delta$ if
\[
  \norm{
    A_x\ket{0}
    -\ket{\psi_x}\ket{0}_{\mathrm{work}}
  }\le\delta.
\]
The error includes the workspace and is measured without minimizing
over a global phase. This distinction matters when the preparation
is performed coherently on a superposition of control values, since
a phase depending on the control value becomes a relative phase.

In particular, for an orthonormal family of control states
$\{\ket{j}\}_j$, amplitudes $\alpha_j$ satisfying
$\sum_j|\alpha_j|^2=1$, and vectors $u_j,v_j$, we have
\[
  \norm{
    \sum_j \alpha_j\ket{j}\otimes(u_j-v_j)
  }^2
  =
  \sum_j |\alpha_j|^2\norm{u_j-v_j}^2.
\]
Thus the squared preparation errors on the individual branches
average according to their squared amplitudes.

\section{The upper bound}\label{sec:tester}

A cut in an interval specifies two lists of brackets, one on either side. The first
part of the proof is combinatorial. We show that if every cut admits
a good alignment of its lists, the alignments can be used together
to repair the word. This tells us how to sample a cut.

Sampling uses no queries. Reading even one entry of a list can be
expensive. Section~\ref{sec:states} gives a quantum comparison that
tolerates imprecise ranks, Section~\ref{sec:residual} implements it
from the input word, and Section~\ref{sec:upper-tester} gives the tester.

\subsection{What a cut can reveal}\label{sec:bridge-sampling}

Let $x$ have even length $n\ge2$. Split it into halves and apply
the orientation matching independently to each half. Suppose $a$
openings remain unmatched on the left and $b$ closings on the right.
When we join the halves, the first closing available on the right
takes the last opening available on the left, and so on until one
side runs out. Thus exactly $k=\min\{a,b\}$ pairs cross the cut.
We read the last $k$ available openings in input order and the
first $k$ available closings in reverse order. In these two lists,
partners occupy the same rank.

Consider the cut in \texttt{(([[\textbar{}))]]}. Every pair formed
across it disagrees in type. Yet we can pair both round openings
with the two round closings, changing the second square opening to a closing
and the first square closing to an opening. The result is
\texttt{(([]))[]}. In the two lists this amounts to matching the first
two entries of one list with the last two of the other. A common
subsequence gives us precisely this freedom to change partners.

There is one restriction. A matched pair in a Dyck word encloses
an even number of positions, so its endpoints must have opposite
parities. As in classical Dyck testing~\cite{FMS17}, we include parity in
the comparison. We label an opening of type $a$ at position
$i$ by $(a,i\bmod 2)$ and a closing of type $a$ at position $j$
by $(a,1-(j\bmod 2))$. Positions here and throughout the recursion
refer to the original word.

Apply the same construction recursively, splitting every interval
of length $L\ge2$ into intervals of lengths $\lfloor L/2\rfloor$
and $\lceil L/2\rceil$. The resulting binary tree has depth
$D=\lceil\log_2 n\rceil$, with the root at depth zero. At an
internal node $v$ with interval $I_v$, the two lists of labels
are its \emph{bridge words} $u_v,w_v$. Write $k_v$ for their
common length and $d_v=k_v-\LCS(u_v,w_v)$ for their deficit.
Let $E$ count the positions left unmatched by the orientation
matching of $x$. All sums below range over internal nodes.

We can choose a longest common subsequence at each cut independently.
Although this may change partners at many cuts, no two of the
chosen pairs cross.

\begin{lemma}[Repair from bridge discrepancies]\label{lem:upper-repair}
For every such word $x$,
\begin{equation}\label{eq:upper-repair}
  \Ham(x,\Dyck_m)\le E+2\sum_v d_v.
\end{equation}
Moreover, $\sum_v k_v=(n-E)/2$ and $\sum_v |I_v|\le nD$.
If $x\in\Dyck_m$, then $E=0$ and $u_v=w_v$ at every internal node.
\end{lemma}

\begin{proof}
Each pair in the orientation matching is formed at the lowest
common ancestor of its endpoints. This counts every pair exactly
once in $\sum_v k_v$. Intervals at a given depth are disjoint,
giving the bound on $\sum_v |I_v|$. For a Dyck word the matching
is perfect and each pair agrees in type and has opposite endpoint
parities. Thus the two lists of labels agree at every cut.

At each node draw an arc for each match in a longest common
subsequence of the bridge words. Arcs drawn at the same cut are
nested because the two lists are read in opposite directions.
To see why arcs from different cuts are compatible, call a position
\emph{residual} in an interval if the orientation matching within
that interval leaves it unmatched. We claim that the arcs drawn
in any subtree form a noncrossing matching and that every residual
position of its interval is free and lies outside all these arcs.

The claim holds at a leaf. When we join two children, each endpoint
of a new arc is residual in its child. By induction it is free and
no old arc encloses it. Hence no old arc can cross a new one.
In each child the residual closings precede the residual openings. The
orientation matching consumes a suffix of the left child's residual
openings and a prefix of the right child's residual closings.
Thus every position still residual on the left precedes all new
left endpoints, and every one on the right follows all new right
endpoints. This proves the claim.

It remains to complete the matching. Consider the interior of
each chosen arc and, as the outermost region, the whole word.
In each region set aside the spans of the maximal chosen arcs
contained in it, including their endpoints. The region has even
size, and each span set aside has even size by parity. Pair the
remaining positions consecutively in their induced order.
A new pair can enclose an entire span but cannot cross it.
Doing this in every region pairs each free position exactly once.

Give each new pair an opening and a closing of any one type.
The chosen pairs already have matching labels, so only the free
positions may need to change. Their number is
$n-2\sum_v(k_v-d_v)=E+2\sum_v d_v$, proving~\eqref{eq:upper-repair}.
\end{proof}

Suppose $x$ is $\varepsilon$-far and $E<\varepsilon n/3$.
By~\eqref{eq:upper-repair}, $\sum_v d_v>\varepsilon n/3$.
We want a bridge with a substantial relative deficit, but we also
need it to be long enough to locate by estimating heights in $I_v$.
Set $\gamma=\varepsilon/8$ and $\tau=\varepsilon/(128D)$.
Call $v$ \emph{useful} if both $d_v\ge\gamma k_v$ and
$k_v\ge4\tau |I_v|$.

Nodes failing the first test contribute at most
$\gamma\sum_v k_v\le\varepsilon n/16$ to the deficit.
Since $d_v\le k_v$, those failing the second contribute at most
$4\tau\sum_v |I_v|\le\varepsilon n/32$. The useful nodes therefore
account for more than $(1/3-1/16-1/32)\varepsilon n>\varepsilon n/5$
of the deficit.

Choose a depth uniformly from $\{0,\ldots,D-1\}$ and independently
choose a uniform position of $x$. Take the internal node at that
depth whose interval contains the position, skipping the trial if
there is none. Each internal node $v$ is chosen with probability
$|I_v|/(nD)$. Since $|I_v|\ge d_v$, the probability of sampling a
useful node is at least $\varepsilon/(5D)$.

We need not decide whether the sampled cut is useful. It suffices to
accept equal lists with high probability and detect a large deficit
at a useful cut with constant probability. The comparison must
tolerate a small error in the rank at which either list begins.

\subsection{Comparing words whose starts are uncertain}\label{sec:states}

The alternating stack in the overview illustrates how badly a
comparison by rank can fail. We would like to ignore a shift of
the origin. Projecting a superposition of position--letter pairs
onto the uniform position vector goes too far. The remaining vector
records just the letter counts. For two copies shifted together,
the distance between the two positions survives. We use several
copies and apply the same operation recursively to windows.

Let $G=\mathbb Z/D_G\mathbb Z$ act by a known unitary representation
$g\mapsto U_g$. For a unit vector $F$ and a positive integer $r$, put
$T(F)=F^{\otimes r}\otimes\overline F^{\otimes r}$ and
$W_g=U_g^{\otimes r}\otimes\overline{U_g}^{\otimes r}$.
The average $P=D_G^{-1}\sum_{g\in G}W_g$ is the orthogonal
projection onto the invariant subspace. Indeed, $W_gP=P$ for
every $g$, $P$ fixes every invariant vector, and $P^\dagger=P$
by the substitution $g\mapsto-g$.

Write $Z(F)=PT(F)$, $c(F)=\norm{Z(F)}^2$ and
$\Phi(F)=Z(F)/\sqrt{c(F)}$. The conjugate copies prevent cancellation.
In $\langle T(F),W_gT(F')\rangle$ the two groups of copies
contribute conjugate factors. Since $P^\dagger P=P$, we obtain
\begin{align}
 c(F)&=D_G^{-1}\sum_g|\langle F,U_gF\rangle|^{2r}
       \ge D_G^{-1},\label{eq:upper-c}\\
 \langle\Phi(F),\Phi(F')\rangle
 &=\frac{D_G^{-1}\sum_g|\langle F,U_gF'\rangle|^{2r}}
         {\sqrt{c(F)c(F')}}.\label{eq:upper-overlap}
\end{align}
The identity shift gives the lower bound in~\eqref{eq:upper-c}.
In particular, $\Phi(F)$ is always defined. Translating $F$ or
multiplying it by a global phase leaves $\Phi(F)$ unchanged.

Fix integers $b\ge2$ and $M_0\ge1$. At level $i$ the scale is
$M_i=M_0b^i$, the word $w$ has length at most $2M_i$, and the
start register has size $D_i=16M_i$. We call a possible start $j$
an \emph{anchor}. Its data vector $d_{i,j}(w)$ records one letter
at level zero and a window of length $M_{i-1}$ at higher levels.
More precisely, for $0\le j<D_i$, let
\begin{linenomath}
$$
 d_{i,j}(w)=
 \begin{cases}
   \ket{\mathrm{IN},w_j},
     & i=0,\ j<|w|,\\
   \ket{\mathrm{IN}}\otimes\Phi_{i-1}(w[j:j+M_{i-1}]),
     & i>0,\ j+M_{i-1}\le |w|,\\
   \ket{\mathrm{OUT}}, &\text{otherwise}.
 \end{cases}
$$
\end{linenomath}
The tags are orthogonal and we pad unused registers with zeros.
The \emph{field} and the comparison state are, respectively,
\begin{linenomath}
$$
 F_i(w)=D_i^{-1/2}\sum_{j=0}^{D_i-1}\ket{j}\otimes d_{i,j}(w),
 \qquad \Phi_i(w)=\Phi(F_i(w)).
$$
\end{linenomath}
Here $D_G=D_i$ and $U_g$ adds $g$ modulo $D_i$ to the anchor alone.
The windows themselves never wrap around the word. All ideal
states have nonnegative amplitudes by induction, since translations
permute basis vectors.

For a fixed shift, the field overlap is the average inner product
of the paired data vectors. A valid start opposite an invalid one
contributes zero. Two valid starts may also contribute little if
their windows have a large subsequence deficit. We show that a pair
of words with large deficit must suffer many losses of one kind or
the other, whatever shift we try.

\begin{lemma}[Aligning windows]\label{lem:upper-align}
Let $|u|,|v|\le2M$, $1\le\ell\le M$, and $0\le\rho\le1$, with
$M,\ell$ integers. Let $A$ be the valid starts of length-$\ell$
windows in $u$ and $B$ those in $v$ after an arbitrary cyclic
shift modulo $16M$. Let $J$ consist of the starts in $A\cap B$
whose paired windows have LCS at most $(1-\rho)\ell$.
For $k=\max\{|u|,|v|\}$,
\begin{linenomath}
$$
 k-\LCS(u,v)\le |A\mathbin{\triangle}B|+|J|+\rho k+2\ell.
$$
\end{linenomath}
\end{lemma}
\begin{proof}
If $A\cap B$ is empty, the longer word alone contributes
$\max\{0,k-\ell+1\}$ to the symmetric difference, which suffices.
Otherwise we can lay the two words out on a line. Indeed, for
every common anchor the difference of the original starts is
congruent to the shift modulo $16M$. These differences lie in
an interval of diameter less than $4M$, so they are all the same
integer. Use this integer to translate $v$.

Let $s$ be the length of the overlap on the line. We have
$s\ge\ell$ and exactly $s-\ell+1$ common starts. Subtracting
twice this count from $|A|+|B|$ gives
$|A\mathbin{\triangle}B|=|u|+|v|-2s\ge k-s$.

The windows overlap, so we cannot simply concatenate all their
matches. Partition the common starts by their residue modulo
$\ell$ and take a class containing at most $|J|/\ell$ starts
from $J$. Its windows are disjoint and leave fewer than $\ell$
positions uncovered at either end of the overlap. Discarding
the windows from $J$ costs at most $|J|$ more positions.
The remaining windows occur in the same order in both words,
so concatenating their common subsequences gives
$\LCS(u,v)\ge(1-\rho)(s-2\ell-|J|)$.
The claim follows from $k-s\le|A\mathbin{\triangle}B|$ and $s\le k$.
\end{proof}

The uncovered ends cost $2\ell$. We allow a small change of deficit
threshold from one level to the next, enough to pay for these ends
and still force a loss in field overlap.

\begin{theorem}[Separation by subsequence deficit]\label{thm:upper-separation}
Let $n\ge2$, $H\ge1$, $0\le h\le H$ and $0<\gamma\le1/4$.
Suppose $b\ge48H/\gamma$, $D_i\le32n$ for $0\le i\le h$, and
$r\ge\lceil(2048H/\gamma)\log(64n)\rceil$.
Set $\gamma_i=\gamma/2+i\gamma/(2H)$.
For $0\le i\le h$, let $k=\max\{|u|,|v|\}$ satisfy
$M_i/3\le k\le2M_i$. Then
\[
 k-\LCS(u,v)\ge\gamma_i k
 \quad\Longrightarrow\quad
 0\le\langle\Phi_i(u),\Phi_i(v)\rangle\le1/4.
\]
Equal words give identical states.
\end{theorem}
\begin{proof}
Put $\beta=\gamma/(1024H)$. We prove the theorem by induction
on $i$. At each level it suffices to bound every translated field
overlap by $1-\beta$. Indeed, the overlaps are nonnegative, and
\eqref{eq:upper-c} and~\eqref{eq:upper-overlap} then bound the
comparison-state overlap by
$D_i(1-\beta)^{2r}\le32n e^{-2r\beta}\le32n/(64n)^4<1/4$.

At level zero at least $k$ anchors are occupied on one side or
both. Among them, only equal letters at common anchors contribute.
These letters form a common subsequence by the integer translation
argument in Lemma~\ref{lem:upper-align}. The loss from one in
field overlap is therefore at least
$(k-\LCS(u,v))/D_0\ge(\gamma/2)(M_0/3)/(16M_0)=\gamma/96$.

For $i>0$, put $M=M_i$ and $\ell=M_{i-1}=M/b$. Apply
Lemma~\ref{lem:upper-align} with $\rho=\gamma_{i-1}$.
For every shift,
\begin{linenomath}
$$
 |A\mathbin{\triangle}B|+|J|
 \ge(\gamma_i-\gamma_{i-1})k-2M/b
 \ge\frac{\gamma M}{6H}-\frac{\gamma M}{24H}
 =\frac{\gamma M}{8H}.
$$
\end{linenomath}
An anchor in the symmetric difference loses one from its
contribution to the sum. At a start in $J$ both windows have
length $M_{i-1}$, so the induction hypothesis bounds their
overlap by $1/4$. Averaging over the $16M$ anchors gives a loss
of at least $(3/4)(\gamma M/(8H))/(16M)=3\gamma/(512H)\ge\beta$.
This completes the induction. The assertion for equal words
follows from the definition.
\end{proof}

A translation aligns the common interior, so only a few anchors
of the two fields differ. But we still have to normalize after
projection. Dividing a bound on the field error by the lower
bound $1/\sqrt{D_G}$ on the projected norm would cost us a factor
of $\sqrt{D_G}$. The saving comes from projecting the derivative
as well. In each term of that derivative, $2r-1$ of the original
$2r$ tensor factors are still present.

\begin{lemma}[Continuity]\label{lem:upper-continuity}
For unit vectors $F,F'$ and $r\ge\max\{1,\lceil\log D_G\rceil\}$,
$\norm{\Phi(F)-\Phi(F')}\le10r\norm{F-F'}$.
The bound also holds when the group acts trivially on additional
registers.
\end{lemma}
\begin{proof}
Because $T$ involves $\overline F$, we differentiate on the unit
sphere of the complex state space viewed as a real manifold.
A tangent vector $v$ at $F$ satisfies
$\operatorname{Re}\langle F,v\rangle=0$.
Each of the $2r$ terms $\xi$ in $dT(F)[v]$ replaces one copy of
$F$ by $v$ or one copy of $\overline F$ by $\overline v$.

Write $a_g=\langle F,U_gF\rangle$. The replaced factor contributes
at most $\norm v^2$ in absolute value to $\langle\xi,W_g\xi\rangle$,
and each untouched factor contributes $|a_g|$. Hence
\begin{linenomath}
$$
 \norm{P\xi}^2=\langle\xi,P\xi\rangle
 \le \norm v^2 D_G^{-1}\sum_g |a_g|^{2r-1}
 \le \norm v^2 c(F)^{1-1/(2r)}.
$$
\end{linenomath}
The last inequality is the power-mean inequality for the uniform
measure on $G$. Taking square roots and summing over the terms
gives $\norm{dZ(F)[v]}\le2r c(F)^{1/2-1/(4r)}\norm v$.

At a nonzero vector $Z$, the derivative of $Z\mapsto Z/\norm Z$
is real orthogonal projection onto the tangent space at $Z/\norm Z$,
followed by division by $\norm Z$. Thus almost the entire power of
$c(F)$ cancels.
\begin{linenomath}
$$
 \norm{d\Phi(F)[v]}
 \le 2r c(F)^{-1/(4r)}\norm v
 \le 2r D_G^{1/(4r)}\norm v
 \le 2r e^{1/4}\norm v.
$$
\end{linenomath}
Here $r\ge\log D_G$ and the logarithm is natural. A shortest
great-circle arc from $F$ to $F'$ has length at most $\pi/2$
times the chord length. Integrating along it gives the claim
since $\pi e^{1/4}<10$. The proof uses only unitarity and the
group law, both preserved on adjoining idle registers.
\end{proof}

\begin{lemma}[Changing the endpoints]\label{lem:upper-endpoints}
Let $u=pwq$ and $v=p'wq'$ have lengths at most $2M_i$, and put
$d=|p|+|q|+|p'|+|q'|$. If $r\ge\max\{1,\lceil\log D_i\rceil\}$,
then $\norm{\Phi_i(u)-\Phi_i(v)}^2\le16r^2d/M_i$.
\end{lemma}
\begin{proof}
Translate the second field by $|p|-|p'|$. Every window lying
entirely in $w$ now has identical data on both sides. For window
width $\ell$ (one at level zero), the number of other valid windows
of $u$ is
$\max\{0,|u|-\ell+1\}-\max\{0,|w|-\ell+1\}\le |u|-|w|$.
The same count for $v$ leaves at most $d$ anchors where the data
can differ. At each, the squared distance is at most two because
the ideal data have nonnegative amplitudes. The squared distance
between the aligned fields is at most $2d/D_i$.
Translation invariance and Lemma~\ref{lem:upper-continuity} give
$(10r)^2(2d/D_i)\le16r^2d/M_i$.
\end{proof}

The projection defining $\Phi$ can have very small success probability.
The hidden subgroup algorithm of Ettinger, H{\o}yer, and Knill~\cite{EHK04}
suggests a useful distinction here. We can afford an expensive joint
operation on a few copies if we count only queries. In an eigenbasis of $U_1$, label each eigenvalue by its exponent modulo
$D_G$. The projection succeeds when the two groups of $r$ copies
have equal label sums. Appendix~\ref{app:coherent-preparation} prepares
extra copies, considers all pairs of $r$-subsets at once and corrects
for the number of successful choices. The correction must preserve
phase because we have to erase the estimate of this number.

\begin{theorem}[Coherent preparation]\label{thm:upper-prep}
Let $A$ be a unitary with $A\ket{0}=F$. For
$r\ge\max\{1,\lceil\log D_G\rceil\}$ and $0<\delta<1/10$,
one can prepare $\Phi(F)$ cleanly to Euclidean error $\delta$
using $O(r^2\log^2(1/\delta))$ calls to $A$, $\overline A$,
and their inverses. For fixed representation, $r$ and $\delta$,
the construction works coherently under control of the choice
of $A$.
\end{theorem}

At the next level the field circuit itself will be approximate.
Charging its error once for every call in
Theorem~\ref{thm:upper-prep} would be wasteful. We can instead
ask which state the circuit prepares \emph{exactly}, including
all its work registers.

\begin{proposition}[Approximate fields]\label{prop:upper-apxfield}
Under the hypotheses of Theorem~\ref{thm:upper-prep}, suppose
the actual unitary prepares $F_{\rm act}$ with
$\norm{F_{\rm act}-F_{\rm ideal}\otimes\ket{0}_{\rm work}}\le e_1$.
Extend the group action by the identity on the workspace.
Applying the theorem to this unitary prepares
$\Phi(F_{\rm ideal})$ cleanly to error at most $\delta+10re_1$.
\end{proposition}
\begin{proof}
The theorem gives error at most $\delta$ relative to
$\Phi(F_{\rm act})$ with clean auxiliary registers.
Lemma~\ref{lem:upper-continuity} bounds the remaining distance
to $\Phi(F_{\rm ideal}\otimes\ket{0}_{\rm work})$ by $10re_1$.
The zero registers factor out of every tensor copy and survive
the projection unchanged. Reordering registers and applying the
triangle inequality proves the claim. Since the character oracle
is a real involution, conjugating or reversing the field circuit
does not increase its query cost.
\end{proof}

We have reduced the comparison to preparing a field. For an
explicit word we could read a window at any specified anchor.
For a bridge word the anchor tells us a rank on a stack. We
must now find the corresponding interval in the input.

\subsection{Locating windows in a residual stack}\label{sec:residual}

The anchor $j$ specifies a rank on a stack. We need an interval
of the input whose unmatched openings are just the $\ell$ entries
starting at rank $j$. We begin with exact heights. This will tell
us which cuts to use when only estimates are available.

For a raw interval $I$ of length $L$, write $U(I)$ for its unmatched
openings in input order, with their original type and parity labels.
Reading backwards and interchanging orientations gives the unmatched
closings in reverse order. We retain their original labels in this
case as well. Either way, reading or uncomputing a labeled letter
costs a constant number of character queries.

Let $h(t)$ be the height at cut $t$ of $I$, starting at $h(0)=0$,
and put $m_I=\min_t h(t)$ and $s(t)=\min_{t\le u\le L}h(u)$.
An up-step from level $q$ is matched when the walk next returns to
$q$. Hence the surviving openings are the last up-steps from levels
$m_I,\ldots,h(L)-1$, in that order. The one from level $q$ lies
before cut $t$ precisely when $q<s(t)$. Thus
$e=|U(I)|=h(L)-m_I$, and $R(t)=s(t)-m_I$ counts the surviving
openings before $t$.

Stopping early can leave extra openings on the stack. For instance,
in \texttt{([[]]} only the round opening survives, but stopping
after the first three letters leaves all three openings. The useful
fact is that the extra openings always come last.

\begin{lemma}[Restricting to a raw interval]\label{lem:upper-restrict}
For $0\le a\le b'\le L$ there is a word $W$ such that
\begin{linenomath}
$$
 U(I[a:b'])=U(I)[R(a):R(b')]\,W,
 \qquad |W|\le h(b')-s(b').
$$
\end{linenomath}
In particular, $U(I[a:L])=U(I)[R(a):e]$.
\end{lemma}
\begin{proof}
Start with an empty stack at $a$ and stop at $b'$. Whether an
opening in $[a,b')$ is popped before $b'$ depends only on the
steps following it, so the same openings from this interval
remain on the stack in the walk started at zero. Continue to $L$.
Of the openings present at $b'$, the walk can pop only a suffix,
and it pops at most $h(b')-s(b')$ of them. Those that survive
from $[a,b')$ are precisely the ranks $R(a),\ldots,R(b')-1$ of
$U(I)$. At $b'=L$ there is no suffix to remove.
\end{proof}

With the exact walk we could cut just before the surviving up-step
from level $m_I+j$. This is the last visit to that level. An
estimated walk may skip the level altogether, so for a profile
$\widehat h$ with $\widehat m=\min_t\widehat h(t)$ we use
\begin{linenomath}
$$
 c(j)=\max\{t:\widehat h(t)\le\widehat m+j\},\qquad j\ge0.
$$
\end{linenomath}
This also makes sense for nonintegral requests and for ranks past
the end of the stack. Taking the last such cut limits how far the
walk can subsequently fall, hence how long the temporary suffix
in Lemma~\ref{lem:upper-restrict} can be.

\begin{lemma}[Last sublevel cuts]\label{lem:upper-cuts}
If $|\widehat h(t)-h(t)|\le\Delta$ at every cut, then for every
real $j\ge0$,
\begin{linenomath}
$$
 h(c(j))-s(c(j))\le2\Delta,\qquad
 |R(c(j))-\min\{j,e\}|\le2\Delta+1.
$$
\end{linenomath}
For an exact profile and an integer $0\le j\le e$, $R(c(j))=j$.
For every profile, accurate or otherwise, and positive integers
$d,\ell$,
\begin{equation}\label{eq:upper-span}
 \sum_{j=0}^{d-1}\bigl(c(j+\ell)-c(j)\bigr)\le\ell L.
\end{equation}
\end{lemma}
\begin{proof}
Write $c=c(j)$ and $z=\widehat m+j$. We have $h(c)\le z+\Delta$,
whereas $h(t)>z-\Delta$ for every $t>c$. Thus the drop from
$h(c)$ to its suffix minimum is at most $2\Delta$.

If $c<L$, the next step has magnitude one, so $h(c)>z-\Delta-1$.
The same lower bound holds for $s(c)$. Since
$|\widehat m-m_I|\le\Delta$, we get
$j-2\Delta-1<R(c)\le j+2\Delta$. Clipping $j$ to $[0,e]$
can only bring it closer to $R(c)$. If $c=L$, then
$R(c)=e\le j+2\Delta$, which also suffices.
For an exact profile and integer $j<e$ the last visit to
$m_I+j$ has suffix minimum $m_I+j$. For $j=e$ the cut is $L$.

Finally, $c(j)$ is nondecreasing because the sets defining it
are nested. Expand each span into increments $c(t+1)-c(t)$.
Each increment occurs at most $\ell$ times and their sum over
all distinct indices is at most $L$. This proves~\eqref{eq:upper-span}.
\end{proof}

In particular, with exact cuts the residual of $I[c(j):c(j+\ell)]$
is exactly $U(I)[j:j+\ell]$ whenever $j$ is an integer and
$0\le j\le e-\ell$. With approximate cuts we can estimate all
the heights we need from the same sample.

\begin{lemma}[Simultaneous height estimates]\label{lem:upper-profile}
For $\Delta>0$ and $0<p<1$, one can estimate every height of an
interval of length $L\le n$ to additive error $\Delta$ with
probability at least $1-p$, using
$O(\min\{L,(L/\Delta)^2\log(2(n+1)/p)\})$ queries.
For $\Delta<1$ the profile can be taken exact. The reversible
version and its inverse have the same query cost, and inaccurate
records have total squared amplitude at most $p$.
\end{lemma}
\begin{proof}
For $\Delta<1$ read all signs. Otherwise, if $\Delta\ge L$,
return the zero profile. In the remaining case take
$T_1=\lceil2(L/\Delta)^2\log(2(n+1)/p)\rceil$ independent uniform
positions $q_a$, reading the whole interval instead if cheaper.
For orientation sign $\sigma$, use
$\widehat h(t)=(L/T_1)\sum_{a=1}^{T_1}\sigma(q_a)\mathbf 1_{q_a<t}$.
At a fixed cut the summands lie in $[-1,1]$ and have mean $h(t)/L$.
Hoeffding's inequality bounds the failure probability there by
$2\exp(-T_1\Delta^2/(2L^2))$. Take a union bound over at most
$n+1$ cuts. For the reversible version prepare the sample indices
in uniform superposition and retain them and their signs while
computing the profile. The orthogonal records have exactly the
classical sampling probabilities as their squared amplitudes.
\end{proof}

A long interval might contribute very few survivors. Preparing
every window to the same accuracy would be expensive. We allow
the squared error to grow linearly with the raw length $L$.
When we average over anchors, \eqref{eq:upper-span} turns the
children's length terms back into the parent's $L/M_i$.

\begin{theorem}[Preparing a residual word]\label{thm:upper-resprep}
Use the parameters of Theorem~\ref{thm:upper-separation} with
$1\le M_0\le b$. For $0<E_*\le1/100$ put $K_1=10^4r^2$ and
$E_i=E_*K_1^{i-H}$. For $0\le i\le h$ there is a unitary circuit
$A_i(I)$ defined for every raw interval of length $L\le n$ and
preserving the interval register. Whenever $|U(I)|\le2M_i$,
\begin{equation}\label{eq:upper-res-error}
 \norm{A_i(I)\ket{0}-\Phi_i(U(I))\otimes\ket{0}_{\rm work}}^2
 \le E_i(1+L/M_i).
\end{equation}
If $r,H,E_*^{-1}$ are bounded by fixed polynomials in $\log(n+2)$
and $\varepsilon^{-1}$, each circuit and its inverse use at most
$b^2(\log(n+2)/\varepsilon)^{O(H+1)}$ character queries.
\end{theorem}
\begin{proof}
Use common register sizes and zero padding. Whenever we read an
interval in full, we can prepare its ideal state by a known unitary
controlled by the letters and then uncompute the letters. If the
residual is too long for the scale, use a fixed state instead.
This convention defines the circuit even on erroneous branches
where no accuracy guarantee is required.

At level zero read the interval if $L\le\lceil8M_0/E_0\rceil$.
Otherwise the right side of~\eqref{eq:upper-res-error} exceeds
four, the largest squared distance between unit vectors, so a
fixed state suffices. This costs $O(b/E_0)$ queries.

\emph{One recursive step.}
For $i>0$ write $M=M_i$ and $\ell=M_{i-1}=M/b$. How accurately
must we estimate the heights to locate $\ell$ surviving openings?
A short interval can be read in full. At the other extreme, once
$E_i(1+L/M)\ge4$, any unit vector meets~\eqref{eq:upper-res-error}.

In between, suppose a height error of $\Delta$ costs us
$O(\Delta)$ letters at the two ends of a window. By
Lemma~\ref{lem:upper-endpoints} the resulting squared error is
$O(r^2\Delta/\ell)$. Passing from the
field to the comparison state can cost another factor of order
$r^2$ in squared error (Proposition~\ref{prop:upper-apxfield}).
To keep this contribution within $E_iL/M$, we choose $C_i$ so
that $\Delta=L/C_i$ is of order $E_iL/(r^4b)$. We use $p_i$ to
bound the weight of inaccurate profiles and $\delta_i$ for the
error in preparing the comparison state from the field. We take

\begin{linenomath}
$$
 C_i=\lceil10^6r^4b/E_i\rceil,\quad p_i=E_i/(10^4r^2),
 \quad\delta_i=\sqrt{E_i}/10,\quad\Delta=L/C_i.
$$
\end{linenomath}
If $\Delta<1$, read the interval at cost $O(C_i)$.
Otherwise, if $\Delta>\ell/100$, a fixed state suffices since
$E_iL/M>10^4r^4$. We are left with $1\le\Delta\le\ell/100$.

Prepare the profile of Lemma~\ref{lem:upper-profile} coherently
with accuracy $\Delta$ and failure weight $p_i$, together with a
uniform anchor $0\le j<16M$. Put $\widehat e=\widehat h(L)-\widehat m$.
If $j+\ell>\widehat e$, write $\mathrm{OUT}$. Otherwise write
$\mathrm{IN}$, compute $a=c(j)$ and $b'=c(j+\ell)$, and run
$A_{i-1}(I[a:b'])$. Uncompute the cuts and reverse the profile
preparation. Write $F_{\rm act}$ for the entire output, including
the workspace.

\emph{Comparing the fields.}
We compare just before reversing the profile preparation. At this
point the ideal comparison vector is the prepared profile tensored
with $F_i(U(I))$ and clean workspace. Applying the same inverse
to both vectors clears the profile in the ideal vector and leaves
their distance unchanged.

Fix an accurate record. Since $|\widehat e-e|\le2\Delta$, at most
$2\Delta+1\le3\Delta$ anchors have different tags. Each contributes
squared distance two. When both tags are $\mathrm{OUT}$ there is
no error. Let $J$ be the anchors where both tags are $\mathrm{IN}$.

For $j\in J$, the desired window occupies ranks $[j,j+\ell)$.
The actual child residual occupies ranks $[R(a),R(b'))$ followed
by the temporary suffix $W$ of Lemma~\ref{lem:upper-restrict}.
Each endpoint is off by at most $2\Delta+1$, and $|W|\le2\Delta$.
The rank intervals overlap since $2(2\Delta+1)<\ell$. Outside
their common interior the two words have at most
$|R(a)-j|+|R(b')-(j+\ell)|+|W|\le9\Delta$ letters in total.
Thus the child residual has length at most $\ell+9\Delta<2\ell$,
as required for induction. Lemma~\ref{lem:upper-endpoints} bounds
the squared distance between the two ideal child states by
$144r^2\Delta/\ell$.

We must also pay for preparing the child state. Write
$L_j=c(j+\ell)-c(j)$. The contribution of the inductive error
bounds to the field average is
\begin{linenomath}
$$
 \frac1{16M}\sum_{j\in J} E_{i-1}(1+L_j/\ell)
 \le E_{i-1}\left(1+\frac{L}{16M}\right)
 \le E_{i-1}(1+L/M),
$$
\end{linenomath}
by~\eqref{eq:upper-span}. The denominator is the number of
\emph{all} anchors, even when very few windows are valid.

Combine the two child errors using $(x+y)^2\le2x^2+2y^2$.
The tag errors contribute at most $6\Delta/(16M)$, and inaccurate
records have total weight at most $p_i$ and squared error at most
four. Averaging over the orthogonal records and anchors, and using
$\Delta/\ell=bL/(C_iM)$, gives
\begin{linenomath}
$$
 \norm{F_{\rm act}-F_i(U(I))\otimes\ket{0}}^2
 \le 2E_{i-1}(1+L/M)+300r^2bL/(C_iM)+4p_i.
$$
\end{linenomath}

\emph{From the field to the comparison state.}
Apply Proposition~\ref{prop:upper-apxfield} to the actual field
unitary with accuracy $\delta_i$. Squaring its error bound gives
at most
\begin{linenomath}
$$
 400r^2E_{i-1}(1+L/M)+60000r^4bL/(C_iM)+800r^2p_i+2\delta_i^2.
$$
\end{linenomath}
Since $E_{i-1}=E_i/(10^4r^2)$, the four terms in units of $E_i$
are bounded by $0.04(1+L/M)$, $0.06L/M$, $0.08$ and $0.02$,
respectively. The sum is at most $0.14+0.10L/M\le 1+L/M$,
which proves~\eqref{eq:upper-res-error}.

\emph{Query cost.}
Let $Q_i$ bound the worst-case cost at level $i$, including inverse
calls. We pad shorter branches to a common query count so that the
interval can be chosen in superposition. One field call needs one
controlled child preparation and a profile computation and its
inverse. The profile costs $O(C_i^2\log(2(n+1)/p_i))$ since
$L/\Delta=C_i$. By Theorem~\ref{thm:upper-prep}, with
$B=r^2\log^2(10/\sqrt{E_0})$ we have
\begin{linenomath}
$$
 Q_0=O(b/E_0),\qquad
 Q_i=O\!\left(B\left(Q_{i-1}+C_i^2\log(2(n+1)/p_i)\right)\right).
$$
\end{linenomath}
This also covers the exact-read branches. Put
$X=\log(n+2)/\varepsilon$. Since $E_i^{-1}=E_*^{-1}K_1^{H-i}$,
we have $E_i^{-1}\le X^{O(H+1)}$ but
$\log(1/E_0)=\log(1/E_*)+H\log K_1\le X^{O(1)}$.
Thus $B\le X^{O(1)}$ and each additive profile cost is at most
$b^2X^{O(H+1)}$. Unrolling at most $H$ steps multiplies each
such cost by at most $X^{O(H)}$. Summing the resulting terms
gives $Q_i\le b^2X^{O(H+1)}$.
\end{proof}

A bridge uses only a suffix of the stack. This last restriction
is simpler than a window. We keep the raw interval through its
right endpoint, so Lemma~\ref{lem:upper-restrict} leaves no
temporary suffix.

\subsection{Putting the comparisons into a tester}\label{sec:upper-tester}

At a sampled cut we know the length of the input interval, but
we do not know how many pairs cross the cut. This number determines
both the scale of the comparison and how far back to go in each
stack. A rough estimate suffices to choose the scale. Once we have
it, we can afford a more accurate estimate to locate the two suffixes.

\begin{theorem}[Testing upper bound]\label{thm:upper}
For every fixed $m\ge1$ and $0<\varepsilon<1$, a quantum tester for
$\Dyck_m$ on even lengths $n\ge4$ has error at most $1/3$ on each
side of the promise and uses
\[
    \exp\!\bigl(O_{\varepsilon,m}(\sqrt{\log n\,\log\log n})\bigr)
\]
coherent character queries.
\end{theorem}
\begin{proof}
\emph{Checking the orientations.}
The height walk leaves $-\min_t h(t)$ unmatched closings and
$h(n)-\min_t h(t)$ unmatched openings. Thus
$E=h(n)-2\min_t h(t)$. Use Lemma~\ref{lem:upper-profile} to
estimate the whole profile to accuracy $\varepsilon n/1000$
with failure probability at most $10^{-4}$. Reject if the resulting
estimate of $E$ exceeds $\varepsilon n/4$. On an accurate profile
the error in $E$ is at most $3\varepsilon n/1000$. A Dyck word
therefore passes, and any word that passes has $E<\varepsilon n/3$.

For the rest of the proof put $D=\lceil\log_2 n\rceil$,
$\gamma=\varepsilon/8$ and $\tau=\varepsilon/(128D)$ as in
Section~\ref{sec:bridge-sampling}. If a far word passes an accurate
orientation check, a single trial of that section samples a useful
node with probability at least $\varepsilon/(5D)$. We run
$T=\lceil50D/\varepsilon\rceil$ fresh trials, rejecting as soon
as a comparison fails and accepting if all trials pass or are skipped.

\emph{Choosing a scale.}
We use at most $H$ levels in the comparison state, with
\begin{align*}
 H&=\left\lceil\sqrt{\log n/\log\log(n+2)}\right\rceil,\\
 b&=\max\{2,\lceil n^{1/(H+1)}\rceil,\lceil48H/\gamma\rceil\},
 \qquad r=\lceil(2048H/\gamma)\log(64n)\rceil .
\end{align*}
We explain the choice of $H$ at the end. All profiles used to
choose scales and cuts are measured. Only the profiles inside the
state preparations of Section~\ref{sec:residual} remain coherent.

Skip the trial if the sampled depth and position give no internal
node. Otherwise let $L$ be the length of the sampled interval.
Reverse its right child and interchange opening and closing
orientations, retaining the original type and parity labels.
If the two residual stacks have lengths $e_1,e_2$, the bridge words
are their suffixes of length $k=\min\{e_1,e_2\}$.

Estimate both height profiles to accuracy $\Delta_0=\tau L/1000$,
allowing failure probability $\alpha=1/(10^6T)$ per profile.
On each side estimate the stack length by the final height minus
the minimum height, clipped to the interval from zero to the
child's length. Let $\widehat k$ be the smaller estimate.
Skip the trial if $\widehat k<2\tau L$.

On accurate profiles $|\widehat k-k|\le2\Delta_0$, since clipping
cannot increase the error. Every useful node has $k\ge4\tau L$
and therefore proceeds to comparison. Conversely, on any trial
that proceeds with accurate profiles, $2\Delta_0\le\widehat k/1000$,
so $0.999\widehat k\le k\le1.001\widehat k$.

We need a legal scale even when the estimates fail. If $\Delta_0<1$
we read the signs exactly, so a positive $\widehat k$ is at least
one. Otherwise the threshold $2\tau L$ is at least $2000$.
Clipping also gives $\widehat k\le\lfloor L/2\rfloor<n\le b^{H+1}$.
Set $h=\lfloor\log_b\widehat k\rfloor$,
$M_0=\lceil\widehat k/b^h\rceil$ and $M_i=M_0b^i$.
Then $0\le h\le H$, $1\le M_0\le b$, and
$\widehat k\le M_h\le\widehat k+b^h\le2\widehat k$.
In particular $D_i=16M_i\le32n$ for $i\le h$.
With accurate estimates we have $M_h/3\le k\le1.001M_h$.

\emph{Cutting out the suffixes.}
Keep the scale fixed. Take fresh profiles on both sides to accuracy
$\Delta_1=\widehat k/(10^{12}r^2T)$, again with failure probability
at most $\alpha$ each, conditional on the coarse estimates.
Write $\widehat e'_a$ for the new clipped stack lengths and
$\widehat k'=\min\{\widehat e'_1,\widehat e'_2\}$.
On side $a$ keep the raw suffix beginning at
$c_a(\widehat e'_a-\widehat k')$, using the last sublevel cut of
Lemma~\ref{lem:upper-cuts} for the new profile.

Suppose all four profiles are accurate. The requested rank differs
from $e_a-k$ by at most $4\Delta_1$. Clipping it to $[0,e_a]$
can only improve this bound. Lemma~\ref{lem:upper-cuts} adds at
most $2\Delta_1+1$ to the rank error. Since we keep the entire
raw suffix, Lemma~\ref{lem:upper-restrict} leaves no temporary
openings at the other end. If $\Delta_1<1$, the refined profiles
and cuts are exact. In either case the retained residual and the
true bridge word differ by at most $7\Delta_1$ leading letters.
In particular $k+7\Delta_1<2M_h$, and the raw suffix length is at
most $L\le\widehat k/(2\tau)\le M_h/(2\tau)$.

\emph{Comparing the states.}
Prepare the two states in identical register spaces by
Theorem~\ref{thm:upper-resprep} with $E_*=\tau/(10^{12}T)$.
Perform a SWAP test~\cite{BCWW01} on the entire outputs, including
the work registers, and reject on the antisymmetric outcome.

We compare each actual output with the ideal state of the
\emph{true} bridge word, padded with clean workspace. There are
two errors. By~\eqref{eq:upper-res-error} the squared preparation
error for the retained residual is at most
$E_h(1+L/M_h)\le(\tau+1/2)/(10^{12}T)\le1/(10^{12}T)$.
By Lemma~\ref{lem:upper-endpoints} the squared error from the
cut is at most $16r^2(7\Delta_1)/M_h\le112/(10^{12}T)$.
Adding the errors in Euclidean norm gives a bound of
$(1+\sqrt{112})/(10^6\sqrt T)\le\eta$, where $\eta=10^{-4}/\sqrt T$.
Thus the two product states differ in norm by at most $2\eta$.
Projecting onto the antisymmetric subspace cannot increase this
distance.

\emph{Completeness.}
The ideal bridge words agree at every cut by
Lemma~\ref{lem:upper-repair}. The ideal product is symmetric,
so the rejection probability on accurate profiles is at most
$(2\eta)^2$ per comparison. A skipped trial never rejects.
Including the initial check and at most four measured profiles
per trial, the total rejection probability is at most
$10^{-4}+4T\alpha+4T\eta^2<1/3$.

\emph{Soundness.}
Condition on an accurate initial check that passes. At a useful
node with accurate profiles, the true bridge words have length
$k\ge M_h/3$ and deficit at least $\gamma k\ge\gamma_h k$
since $h\le H$. Theorem~\ref{thm:upper-separation} bounds their
ideal state overlap by $1/4$. The ideal antisymmetric probability
is therefore at least $(1-(1/4)^2)/2=15/32$. The actual rejection
probability is at least $(\sqrt{15/32}-2\eta)^2>2/5$.

At any useful node the two coarse estimates are both accurate
with probability at least $1-2\alpha$. This guarantees that the
trial proceeds. Conditional on any such
coarse data, the refined estimates fail with probability at most
$2\alpha$. Thus each fresh trial rejects with probability at least
$(\varepsilon/(5D))(1-4\alpha)(2/5)$. Including failure of the
initial check, the probability of accepting a far word is at most
\begin{linenomath}
$$
 10^{-4}+\exp\!\left(-T\frac{\varepsilon}{5D}
                   (1-4\alpha)\frac25\right)<1/3.
$$
\end{linenomath}

\emph{Query cost.}
Put $X=\log(n+2)/\varepsilon$. The parameters $D,T,H,r,E_*^{-1}$
are polynomially bounded in $X$. The initial and coarse profiles
cost $X^{O(1)}$ queries by Lemma~\ref{lem:upper-profile}.
Even on an inaccurate branch that proceeds to refinement,
$L/\Delta_1\le10^{12}r^2T/(2\tau)$ by the skip rule, so the
refined profiles have the same polynomial bound. Theorem~\ref{thm:upper-resprep}
bounds the cost of each state preparation on every interval,
even when its residual is too long for the accuracy guarantee.
Including all $T$ trials gives at most $b^2X^{O(H+1)}$ queries.

Increasing $H$ makes the windows shrink more slowly, reducing
the cost of estimating heights at each level but adding rounds
of state preparation. Since $b\le n^{1/(H+1)}X^{O(1)}$, the
logarithm of the query bound is
$O(\log n/(H+1)+(H+1)\log X)$. For fixed $\varepsilon$ our
choice of $H$ balances these terms, giving
$O_\varepsilon(\sqrt{\log n\,\log\log n})$ as claimed. For variable
$\varepsilon$, use $\log X\ge\log\log(n+2)$ in the same estimate
to obtain the uniform bound following Theorem~\ref{thm:main}.
\end{proof}

\section{The lower bound}\label{sec:lower}

The tester could afford to be a little wrong about the rank of
an opening. For the lower bound we give it the entire closing
suffix and ask how well we can hide the list of openings that
reach it. Every \texttt{()} inserted among the openings takes
up space without adding a letter to this list.

It is convenient to put the brackets aside for a while. A
\emph{masked word} has a flag $f_i\in\{0,1\}$ and a filled type $y_i$
at each position. A \emph{flat query} returns $y_i$ if $f_i=1$ and
$\square$ otherwise. The \emph{erasure} of the word is the sequence of visible
letters in order.

Section~\ref{sec:masked-code} constructs a distribution of masks for
each of several fixed words. We then replace every letter by a masked
word of its own. The erasures must stay far apart
(Section~\ref{sec:encoding}) while the cost of distinguishing them
grows (Section~\ref{sec:composition}). Section~\ref{sec:lower-length}
chooses the number of substitutions that fit in length $n$.

\subsection{A code with one hidden label}\label{sec:masked-code}

Imagine being handed several independently masked copies of the
same word. A blank in one copy might be filled in another. Can we
keep the word hidden even if a query can range over all the copies
in superposition?

We give the algorithm separate access to flags and filled types.
The distinction matters when we replace a letter by a whole word.
Its flag remains available in one query, while learning its type
now requires looking inside the new word.

A flag query XORs the selected flag into a response bit. For types,
let $g$ range over sign functions on the alphabet and write
$J\ket{c,i,g}=g(y_i^{(c)})\ket{c,i,g}$, where $c$ selects the copy.
A type call applies $e^{i\theta J}=\cos\theta\,I+i\sin\theta\,J$.
We charge it \emph{exposure} $|\sin\theta|$, taking the maximum
over branches if public controls select the angle. Exposures add
over calls. At $\theta=\pi/2$ we obtain $iJ$. Choosing $g$ to be
a Fourier character of the binary encoding of the type gives a
full XOR query in the Fourier basis, up to the known phase $i$.
Conversely, two XOR queries implement any such sign by computing
and uncomputing the type.

\begin{theorem}[Masked phase code]\label{thm:masked}
Fix $0<\rho<1/100$. For integers $H\ge2$ and $k\ge32$, there are
a prime $Q=\Theta_\rho(H^2)$ and a period $P$ with
$\log P=O_\rho(k^2\log(kH))$ such that the following holds for
every real flag budget $F\ge1$. Set
\[
 s=\lceil 16H/\rho\rceil,\qquad
 R=6\left\lceil 2^{24}F^2/6\right\rceil,\qquad B=RP.
\]
For each $a\in\mathbb F_Q$ there is a distribution $\mu_a$ on
masked words over $\mathbb F_Q$ with the following properties.

\emph{Fixed erasure and separation.}
Every sample from $\mu_a$ has length $N_0=(s+2)B$, has filled
type zero at every inactive position, and erases to the same word
$C_a$ of length $L_0=(s+1)B$. For $a\ne b$,
$\LCS(C_a,C_b)\le(\rho/H)L_0$.

\emph{Indistinguishability.}
Draw any fixed finite number of samples independently from $\mu_a$.
An algorithm may query the sample index in superposition.
Let $\varrho_a$ be its output state averaged over the samples.
For every algorithm using at most $F$ flag queries and total type
exposure at most $k/100$, and every pair of labels $a,b$,
\[
 \norm{\varrho_a-\varrho_b}_1\le 1/10.
\]
\end{theorem}

For $32\le k<100$ the exposure budget allows less than one full type query.
In Section~\ref{sec:composition}, when $F\ge k$,
each call can access a flag at full strength or a type at exposure
$k/F$, even in superposition. Thus $\lfloor F/100\rfloor$ such
calls fit both budgets.

The word $C_a$ consists of $(s-1)R$ copies of a period $\pi_a$ of
length $P$, with $B$ zeros at either end. Choose $t$ uniformly from
$\{0,\ldots,P-1\}$ and put $w=B/2+t$. The middle $sB$ positions
of the sample are all visible. They contain the slice
$C_a[w:w+sB]$, starting at index $w$ with indices counted from zero.
This leaves $w$ zeros to supply on the left and $B-w$ on the right.
We supply them from two reservoirs of length $B$ each, starting
from public masks that show half the zeros in each reservoir.
We expose $t$ uniformly chosen hidden zeros on the left and hide
$t$ uniformly chosen visible zeros on the right, independently
given $t$. The erasure is $C_a$ for every $t$.

Appendix~\ref{app:masked} proves Theorem~\ref{thm:masked}.
It first bounds the cost of replacing the random flags by the
public masks. Averaging over the shifts then cancels the label
dependence of the short Fourier expansions used to approximate
the algorithm's output. The final step chooses the periods so that
distinct erasures have small common subsequences.

The separation itself gives a way to read the label from one sample.
There are at most $QP$ possible middle strings, one for each pair
$(a,t)$. Wherever two such strings with different labels agree,
the matching letters, read from left to right, form a common
subsequence of $C_a$ and $C_b$. Hence the fraction of agreements
is at most $p=(1+1/s)\rho/H<1/2$, whatever the two shifts.

Choose $q$ middle positions independently and uniformly.
The probability that some pair with different labels agrees at
all of them is at most $(QP)^2p^q$. For
$q=\lceil\log(2(QP)^2)/\log(1/p)\rceil$ this is at most $1/2$.
We can therefore fix the positions in advance using only the public
code. Reading them determines the label exactly with
$O_\rho(k^2\log(kH))$ full type queries and no flag queries.
We never have to locate the start of the payload.

\subsection{From unequal erasures to far bracket words}\label{sec:encoding}

Substitution creates many new ways to align two words. A block
on one side can match pieces of several blocks on the other. We
bound the gain from these matches before reducing the alphabet
to bits and then encoding the bits as brackets.

Write $C(a)=C_a$ and extend $C$ to words by concatenation.
Starting from $a$, replace each filled type $b$ by an independent
sample from $\mu_b$, including at inactive positions. A leaf is
visible precisely when every flag on its path is active.

\begin{lemma}[Erasure under substitution]\label{lem:erasure-depth}
After $h$ levels, the raw length is $N_0^h$ and the erasure is
$C^{\circ h}(a)$ of length $L_0^h$. For $0\le h\le H$, the visible
fraction is at least $1-\rho/16$.
\end{lemma}
\begin{proof}
At depth zero we have the single letter $a$. Each step multiplies
the raw length by $N_0$. A hidden position contributes no visible
descendants, while a visible $b$ contributes exactly $C(b)$ in
the next step. This proves the erasure claim by induction.
By Bernoulli's inequality and $s\ge16H/\rho$, the visible fraction is
$(L_0/N_0)^h=(1-1/(s+2))^h\ge1-h/(s+2)\ge1-\rho/16$.
\end{proof}

Imagine writing each parent letter above all the positions in its
block. The matches whose parents agree can be counted without
looking inside the blocks.

\begin{lemma}[Uniform repetition]\label{cor:repeat}
Write $\operatorname{rep}_d(u)$ for the word obtained by repeating each letter of $u$ in place $d$ times, for an integer $d\ge 1$. Then
\begin{linenomath}
$$
  \LCS(\operatorname{rep}_d(u),\operatorname{rep}_d(v))=d\LCS(u,v).
$$
\end{linenomath}
\end{lemma}
\begin{proof}
Repeating any common subsequence gives the lower bound. In an alignment of the
repeated words, take the first matched pair and every $d$th matched pair after it.
The matches involving any one block of $d$ copies occupy a consecutive run of at
most $d$ pairs in the alignment. Thus the selected pairs occupy distinct original
positions on each side, and give a common subsequence with length at least the
alignment length divided by $d$.
\end{proof}

\begin{lemma}[Subsequence length under substitution]\label{lem:substitution}
Let $L\ge 1$ be an integer and let $C\colon A\to B^L$ be a fixed-length code with
$\LCS(C(a),C(b))\le\delta L$ for distinct letters $a,b$. For $u,v\in A^M$, write
$C(u),C(v)$ for the concatenations of the respective letter encodings. Then
\begin{linenomath}
$$
 \LCS(C(u),C(v))\le L\LCS(u,v)+2\delta LM.
$$
\end{linenomath}
If $A=B$, then $\LCS(C^{\circ h}(a),C^{\circ h}(b))\le 2h\delta L^h$ for distinct letters and every $h\ge1$.
\end{lemma}
\begin{proof}
Assume $M>0$, since the empty case is immediate. Fix an alignment
of $C(u)$ and $C(v)$. The matches with equal parent letters give
a common subsequence of $\operatorname{rep}_L(u)$ and
$\operatorname{rep}_L(v)$, even if one block matches several others.
By Lemma~\ref{cor:repeat}, there are at most $L\LCS(u,v)$ such matches.

For the remaining matches, follow the two block indices along the
alignment. Neither decreases, and their sum increases whenever the
block pair changes. Thus we visit at most $2M-1$ block pairs.
Each pair with unequal parents contributes at most $\delta L$
matches, giving at most $(2M-1)\delta L$ in all.
Dividing by $LM$, we see that one substitution increases the
relative LCS by at most $2\delta$. Distinct single letters start
with LCS zero, which proves the iterated bound.
\end{proof}

Taking $\delta=\rho/H$ in Lemma~\ref{lem:substitution}, we obtain
for $a\ne b$
\begin{linenomath}
$$
 \LCS(C^{\circ H}(a),C^{\circ H}(b))\le 2\rho L_0^H<L_0^H/10.
$$
\end{linenomath}
Thus almost all positions remain visible, yet very few can be
matched across the two erasures.

A binary representation introduces new ways to align the words.
A match can now begin halfway through the representation of a
letter. We first reduce the alphabet to a constant size. We can
then afford to spend a constant fraction of each binary block
on a marker that identifies its beginning.

\begin{lemma}[Binary encoding]\label{lem:binary}
Let $\gamma=11/975$. There is an absolute constant $c>0$ such that every alphabet
$A$ of size $q\ge2$ has a code $E\colon A\to\{0,1\}^e$ with
$e=39\cdot300\lceil\log_2 q\rceil\le c\log(q+1)$ and
\begin{linenomath}
$$
  \LCS(E(u),E(v))\le(1-\gamma)eM
  \quad\text{whenever }u,v\in A^M\text{ and }\LCS(u,v)\le M/10.
$$
\end{linenomath}
Each queried bit of $E(u)$ is a public function of one letter of $u$ at an address determined by the bit position.
\end{lemma}
\begin{proof}
Set $\delta_1=1/100$, $a_0=2^{18}$ and
$L_1=300\lceil\log_2 q\rceil$. Give each letter an independent
uniform codeword of length $L_1$ over an alphabet of size $a_0$.
For two distinct letters, fix $t=L_1/100$ positions on each side.
The selected strings agree with probability $a_0^{-t}$. Hence
the probability of a common subsequence of length at least $t$ is at most
\begin{linenomath}
$$
 \binom{L_1}{t}^{\!2}a_0^{-t}
 \le \bigl((100\exp(1))^2/2^{18}\bigr)^t
 \le 2^{-t}\le q^{-3}.
$$
\end{linenomath}
Since $\binom q2 q^{-3}<1$, we can fix a public code $E_1$ with
pairwise LCS at most $\delta_1 L_1$. Write $x=E_1(u)$, $y=E_1(v)$
and $M'=L_1M$. Lemma~\ref{lem:substitution} gives
$\LCS(x,y)\le(1/10+2/100)M'=3M'/25$.

Identify the new alphabet with the $18$-bit strings and set
$E_2(a)=0^{19}1\,a\,1$. Each block has length $\ell=39$.
The run $0^{19}$ occurs only at a block start, since the data
field has length $18$ and is flanked by ones.

Suppose an alignment of $E_2(x)$ and $E_2(y)$ skips $d$ bits
on each side. At most $d$ source blocks lose a bit. For every
intact source block, consider the interval from its first to its
last match in the target. These intervals are disjoint, so at most
$d$ contain a skipped target bit. Each remaining block matches a
contiguous target substring of length $\ell$. The marker forces
this substring to be a whole block, and the data field identifies
its letter. These blocks occur in order on both sides. Hence
$M'-2d\le\LCS(x,y)\le3M'/25$, giving $d\ge11M'/25$.
Taking $E=E_2\circ E_1$, $e=39L_1$ and $\gamma=11/975$ proves
the claim. A bit address specifies the source letter and its
offset in the public encoding.
\end{proof}

For a masked word, replace each blank by $e$ blanks. Erasure
then commutes with the encoding, and the visible fraction is unchanged.

Let a masked binary word erase to $u$, and let $v$ be a public
reference of the same length as $u$. We use the doubled encoding of
Fischer, Magniez, and Starikovskaya~\cite[Lemma~2.5]{FMS17}, with a
fixed, blank-free reference. Each visible bit gives two openings of
its type, each blank gives \texttt{()}, and each reference bit,
read in reverse order, gives two closings of its type.

For example, take $0\,\square\,1$ and use round brackets for $0$
and square brackets for $1$.

\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Reference & Brackets from the masked word & Closings from the reference \\
\midrule
$01$ & \texttt{((}\enspace\texttt{()}\enspace\texttt{[[} & \texttt{]]}\enspace\texttt{))} \\
$10$ & \texttt{((}\enspace\texttt{()}\enspace\texttt{[[} & \texttt{))}\enspace\texttt{]]} \\
\bottomrule
\end{tabular}
\end{center}
In the second row the first round closing encounters a square
opening. Two substitutions suffice to repair this word, by turning
each of the two square blocks into \texttt{[]}. The next lemma
shows that two are necessary. We count pairs in the \emph{repaired}
matching, since even unchanged brackets may have acquired new partners.

\begin{lemma}[Hamming distance of the bracket encoding]\label{lem:repair-lower}
Let a masked binary word of raw length $N$ erase to $u\in\{0,1\}^M$, and let
$v\in\{0,1\}^M$ be a public reference. Form $z$ by the encoding above, with any
additional neutral pairs $o_0c_0$ inserted at block boundaries. If $u=v$, then
$z\in\Dyck_2$. For every $m\ge 2$,
\begin{linenomath}
$$
  \Ham(z,\Dyck_m)\ge 2\bigl(M-\LCS(u,v)\bigr).
$$
\end{linenomath}
If the padding positions are public, a coherent character query to $z$ uses at most two coherent queries to the masked input.
\end{lemma}
\begin{proof}
When $u=v$, each neutral pair matches internally and the reference closings pop
the surviving openings in stack order. For the distance bound, start from any
repaired word $z'\in\Dyck_m$ that differs from $z$ at $t$ positions. Mark those
positions and their mates in the repaired matching. This marks at most $2t$
positions and always marks an entire pair at once.

Call a position a data position if it represents one of the doubled input or
reference bits. Suppose $a$ marked positions are data positions and $b$ lie in
neutral blocks, so $a+b\le 2t$. If both positions of a neutral block are unmarked,
they still form an adjacent opening and closing and must be matched to each other.
Drop all such blocks. There are at most $b$ neutral blocks with just one unmarked
position, since each of them has a marked partner in its original block. Drop the
repaired matching edge incident to each of these remaining neutral positions. This
removes at most $b$ additional data positions.

We have removed only complete edges of the repaired matching. The remaining
original characters consist of data openings followed by data closings, with equal
types on each surviving pair. Noncrossing forces the surviving closings to match
the openings in reverse order. Both sides started with $2M$ data positions and now
have equal length. As at most $a+b\le 2t$ of these positions were removed in
total, at least $2M-t$ remain on each side. Reading the matching in opening order
gives a common subsequence of $\operatorname{rep}_2(u)$ and
$\operatorname{rep}_2(v)$. Lemma~\ref{cor:repeat} implies $2M-t\le 2\LCS(u,v)$.
The original types of the surviving characters are all that this argument uses, so
the estimate holds for repairs over the full alphabet of $m$ types.

An address is either public or specifies a raw input slot and an offset in its
two-character block. Read that slot into a register, XOR the appropriate encoded
answer, and uncompute the slot. A public address can use a fixed dummy slot and
ignore its value. This implements the map coherently with two queries whenever a
raw input slot exists.
\end{proof}

Adding neutral pairs fills an even gap in length but can dilute the relative
Hamming distance. Repeating each slot of the masked word first scales the distance
lower bound with the encoded length.

\begin{corollary}[Reduction to any larger even length]\label{cor:even-length}
Let the masked binary input have raw length $N>0$ and erasure length $M$. Suppose
$M/N\ge\rho_0>0$, the YES erasure is a public word $v$ of length $M$, and each NO
erasure $u$ has length $M$ with $\LCS(u,v)\le(1-\gamma)M$. For each even $n\ge
n_0=2(N+M)$, there is a reduction with YES images in $\Dyck_2$ and NO images at
relative Hamming distance at least $\gamma\rho_0/(2(1+\rho_0))$ from $\Dyck_m$ for
every $m\ge2$. Each output character costs at most two coherent masked-symbol
queries, uniformly in $n$.
\end{corollary}
\begin{proof}
Set $d=\lfloor n/n_0\rfloor$. Repeat every raw slot $d$ times, including blanks,
and every reference bit $d$ times. Encode these words as brackets and prepend
$(n-dn_0)/2$ neutral pairs. This leaves the closing suffix entirely public. By
Lemma~\ref{cor:repeat}, the erasure deficit is at least $\gamma dM$.
Lemma~\ref{lem:repair-lower} gives relative Hamming distance at least $2\gamma
dM/n$. Since $n<(d+1)n_0\le2dn_0$, this is at least $\gamma
M/(2(N+M))\ge\gamma\rho_0/(2(1+\rho_0))$. The address determines either a public
character or the corresponding slot in the original masked word, so replication
incurs no extra queries.
\end{proof}

For our two root labels take $v=E(C^{\circ H}(0))$ and
$u=E(C^{\circ H}(1))$. With $\rho_0=1/2$ the corollary gives
relative distance at least $\gamma/6$ at every even length
$n\ge2e(N_0^H+L_0^H)$. A bracket query needs at most two flat
queries to the original masked word. We read the source slot once,
compute the requested bracket directly from it and the public
address, and uncompute the slot.

\subsection{Why the hardness survives substitution}
\label{sec:composition}

A single flat query now reaches through $H$ levels. It can learn
that a leaf is blank simply because its first flag is off. No
amount of recursion makes that flag harder to read. We therefore
keep track of the depth at which each flag was created.

We use the negative-weight adversary method and its composition
theory~\cite{HLS07,HLS05,LMRSS11}. Our measure of progress is a
weighted overlap of algorithm states. Substitution preserves the
bound on the change due to an old flag. A new flag inherits the
bound for its parent type, and each new type incurs a further
factor of order $1/k$.

Let $\nu_a$ be a distribution on masked words with finite support
$X_a$, and write $u_a=(\sqrt{\nu_a(x)})_{x\in X_a}$.
An adversary matrix of norm one might put almost all its weight
on inputs that we rarely sample. We need it to attain its norm on
the vectors $u_a$ themselves. These are precisely the vectors
that tensor together when we draw the replacements independently.

A Boolean port $p$ returns a sign $s_p(x)$. Its disagreement
matrix is $\Delta_p(x,y)=\mathbf{1}_{s_p(x)\ne s_p(y)}$.
Thus $M\circ\Delta_p$ retains just the entries on which this
query can distinguish the two inputs. We use the operator norm
and write $\Delta_{ab,p}$ for the restriction to $X_a\times X_b$.

\begin{proposition}[A matrix for the sampled distributions]\label{prop:weighted-vector}
Fix $c_{\rm q}>0$ and $1\le k\le F$. Suppose the distributions $\nu_a$
have pairwise disjoint finite supports $X_a$. A query applies the phase
$e^{i\theta_p s_p(x)}$ at port $p$, with $0<\theta_p\le\pi/2$.
A flag has $\sin\theta_p=1$ and a Boolean sign of a filled type has
$\sin\theta_p=k/F$. A dummy port acts as the identity. The algorithm
may select both the port and the copy in superposition.

Suppose that for each $a\ne0$, even with any finite number of
independent copies sharing the label, distinguishing $0$ from $a$
with equal priors and average error at most $1/3$ takes more than
$c_{\rm q}F$ calls. Then for each $a\ne0$ there is a contraction
$M_a\colon\mathbb C^{X_a}\to\mathbb C^{X_0}$ such that
\begin{linenomath}
$$
 M_au_a=u_0,\qquad M_a^\dagger u_0=u_a,\qquad
 \norm{M_a\circ\Delta_{0a,p}}\le
 \begin{cases}
 C_*/F & \text{for a flag},\\
 C_*/k & \text{for a type sign},
 \end{cases}
 \qquad C_*=\frac{7}{c_{\rm q}}.
$$
\end{linenomath}
\end{proposition}

Appendix~\ref{app:weighted-vector} proves the proposition by adapting
the many-copy argument of Ben-David and Ebtehaj~\cite{bd-e}.
Allowing many copies lets us relax the target on each copy
while keeping the joint error small. In the limit, the optimization
selects the prescribed singular vectors.

The proposition compares every label to $0$. At an inner position
we may have to compare two nonzero labels. We can use $0$ as
the intermediate label, provided that when the two labels agree
we couple their samples identically.

Put $\mathcal H_a=\mathbb C^{X_a}$ and $M_0=I$. Give all labels
one common copy of $\mathcal H_0$ and give each label a private,
mutually orthogonal summand $\mathcal H_a$. Define
\begin{linenomath}
$$
 V_av=M_av\oplus (I-M_a^\dagger M_a)^{1/2}v,
$$
\end{linenomath}
where the second component lies in the summand for $a$.
Then $V_a^\dagger V_a=I$, and $M_a^\dagger M_au_a=u_a$ makes
the private component of $V_au_a$ vanish. All these vectors
therefore coincide with $u_0$ in the common summand. Setting
$K_{ab}=V_a^\dagger V_b$ gives
\begin{equation}
 K_{aa}=I,\qquad K_{ab}=M_a^\dagger M_b\quad(a\ne b),\qquad K_{ab}u_b=u_a.
 \label{eq:kernel-identities}
\end{equation}
The identity on the diagonal will ensure that a new physical query contributes
only when the old labels differed. The off-diagonal formula will transfer the two
bounds from the proposition.

Let an outer input $y\in Y$ have types $z_1(y),\ldots,z_r(y)$. The indices of its
replacements form the tensor space $\mathcal H_y=\bigotimes_j\mathcal H_{z_j(y)}$.
To lift a matrix $A$ on the outer inputs, multiply its $y,y'$ entry by one kernel
factor for each replaced type. This gives a block matrix and an isometry
\begin{linenomath}
$$
 \mathcal L(A)_{yy'}=A_{yy'}\bigotimes_j K_{z_j(y),z_j(y')},
 \qquad T\ket y=\ket y\bigotimes_j u_{z_j(y)}.
$$
\end{linenomath}
The lifted matrix acts on $\bigoplus_y\mathcal H_y$. The isometry $T$ attaches
exactly the distribution of independent samples conditioned on the outer word.

\begin{lemma}[One substitution]\label{lem:query-lift}
The lift $\mathcal L$ is unital and completely positive, $\mathcal L(A)T=TA$, and
$\norm{\mathcal L(A)}=\norm{A}$. A filter $\Delta$ that depends only on the outer
inputs satisfies $\mathcal L(A)\circ\Delta=\mathcal L(A\circ\Delta)$. For a
Boolean port $p$ of gadget $j$, write $\Delta_{j,p}$ for the disagreement filter
after substitution. If $\norm{M_a\circ\Delta_{0a,p}}\le\eta_p$ for all $a\ne0$,
then
\begin{equation}
 \norm{\mathcal L(A)\circ\Delta_{j,p}}
 \le 2\eta_p\norm{A\circ\Delta_{z_j}},
 \qquad \Delta_{z_j}(y,y')=\mathbf{1}_{z_j(y)\ne z_j(y')}.
 \label{eq:query-lift}
\end{equation}
For a full-symbol port, the factor is $4\eta_p$ if the same bound holds for every
Boolean sign of its response. These statements also hold with auxiliary matrix
coefficients.
\end{lemma}
\begin{proof}
On fiber $y$, apply $\bigotimes_jV_{z_j(y)}$ and retain $y$. The resulting
isometry $U$ gives $\mathcal L(A)=U^\dagger(A\otimes I)U$, proving complete
positivity, unitality, and the norm upper bound. The relation $\mathcal L(A)T=TA$
follows from $K_{ab}u_b=u_a$ and gives the reverse norm bound. An outer filter
just scales each block.

By $K_{aa}=I$, a block with equal labels at coordinate $j$ pairs identical gadget
inputs at that coordinate. The filter $\Delta_{j,p}$ therefore annihilates the
block. We can replace $A$ by $A'=A\circ\Delta_{z_j}$ before applying the physical
filter. On the remaining blocks the $j$-th factor is $M_a^\dagger M_b$. Thus
$\mathcal L(A')=W^\dagger(A'\otimes I)W$, where $W$ is the contraction obtained
from $U$ by using $M_{z_j(y)}$ at coordinate $j$.

Let $O_a$ be the diagonal sign at this port on $\mathcal H_a$. The identity
$O_0M_a-M_aO_a=2O_0(M_a\circ\Delta_{0a,p})$ bounds the norm of this difference by
$2\eta_p$. On the domain of $W$, let $O$ apply the sign of each gadget in
coordinate $j$. On the range, let $\widehat O$ apply $O_0$ to the common
coordinate. Then $P=\widehat OW$ and $Q=WO$ are contractions with $\norm{P-Q}\le
2\eta_p$ because the other factors are isometries and each $y$ has its own
orthogonal tag. Since $\widehat O$ commutes with $A'\otimes I$, the filtered
matrix is
\begin{linenomath}
$$
 \tfrac12\bigl(P^\dagger(A'\otimes I)P-Q^\dagger(A'\otimes I)Q\bigr).
$$
\end{linenomath}
Writing $D=A'\otimes I$, we have
\begin{linenomath}
$$
 \tfrac12\norm{P^\dagger DP-Q^\dagger DQ}
 \le \tfrac12(\norm P+\norm Q)\norm D\norm{P-Q}
 \le 2\eta_p\norm{A'}.
$$
\end{linenomath}
This proves~\eqref{eq:query-lift}. The same proof tensors each isometry and
diagonal sign with the identity on the auxiliary space. To filter by a full
symbol, assign independent uniform signs to the possible responses. Two different
symbols have different signs with probability $1/2$, so the full-symbol filter is
twice the expected Boolean filter. This gives the factor four.
\end{proof}

The important quantity on the right of~\eqref{eq:query-lift}
is the filtered norm of the parent type. Replacing it by a bound
in terms of $\norm A$ would lose all the savings made above this level.

\paragraph{Queries at depth $H$.}
Start with a root of label $0$ or $1$. At every step independently
replace each terminal type $a$ by a sample from $\nu_a$, including
at inactive positions, as in Lemma~\ref{lem:erasure-depth}.
We keep the entire sampling history as the input index, even when
two histories give the same flat word.

An \emph{augmented query} reads a flag at any depth or a filled
type at a leaf by XOR. A flat query reads the leaf type if all
flags along its path are active and returns a blank otherwise.
To simulate it coherently, read the $H$ flags and the leaf type,
compute the answer into the response register, and undo the reads.
This costs $2H+2$ augmented queries. We will also account for
these reads individually.

\begin{lemma}[Recursive query lower bound]\label{lem:recursive}
Under the hypotheses of Proposition~\ref{prop:weighted-vector},
put $C_1=4C_*$ and suppose $H\ge1$ and $k\ge C_1$.
Distinguishing roots $0$ and $1$ with equal priors and average
error at most $1/3$ requires $\Omega(\min\{F,(k/C_1)^H\})$
augmented queries. For $k\ge 2C_1$ the same bound holds for flat
queries. For $C_1\le k<2C_1$ it holds for flat queries with an
additional factor $1/(H+1)$. The implicit constants may depend on $c_{\rm q}$.

\end{lemma}
\begin{proof}
Start with $\Gamma_0=\ket{0}\!\bra{1}+\ket{1}\!\bra{0}$ on the two root
labels and set $\Gamma_h=\mathcal L(\Gamma_{h-1})$ at level $h$,
using the current terminal types. At each level we attach independent
replacement samples, so the isometry $T$ of that lift sends each root's square-root probability vector to the
next one. By Lemma~\ref{lem:query-lift}, $\Gamma_h$ has norm one,
is Hermitian, vanishes within each root class and interchanges
the two square-root probability vectors.

Put $\lambda_f=2C_*/F$ and $\lambda_t=4C_*/k\le1$.
The initial type filter has norm one. By~\eqref{eq:query-lift},
a full type at depth $h$ has filtered norm at most $\lambda_t^h$.
A flag first exposed at depth $h$ has filtered norm at most
$\lambda_f\lambda_t^{h-1}$, since its parent is a type at depth
$h-1$. All later lifts preserve this norm by the outer-filter
identity. Thus every augmented port has filtered norm at most
$\lambda=\max\{\lambda_f,\lambda_t^H\}$.

\emph{Progress.}
Let $\nu_b^{(H)}$ denote the law of the full history given root
$b$. Purify the algorithm and keep the history in an untouched
reference register. After $t$ queries the joint state is
\begin{linenomath}
$$
 \xi_t=\frac1{\sqrt2}\sum_{b=0}^1\sum_{x\in\operatorname{supp}(\nu_b^{(H)})}
 \sqrt{\nu_b^{(H)}(x)}\ket{x}\ket{\psi_t(x)}.
$$
\end{linenomath}
The progress $W_t=\langle\xi_t,(\Gamma_H\otimes I)\xi_t\rangle$
starts at one and is unchanged by input-independent operations.
Fix an address and a Fourier character of the response register.
The XOR query then acts by a diagonal sign $S$ on histories.
For the corresponding symbol disagreement matrix $\Delta$, put
$D=\Gamma_H\circ\Delta$. Equal responses give equal signs, so
\begin{linenomath}
$$
 \Gamma_H-S\Gamma_H S=D-SDS,\qquad
 \norm{D-SDS}\le2\norm D.
$$
\end{linenomath}
The address and character sectors are orthogonal. The largest
of these bounds therefore controls the change in progress even
for a superposition of queries.

\emph{Final overlap.}
Let $e_b$ be the error conditional on root $b$ and
$e=(e_0+e_1)/2$. Split each conditional state according to its
decision bit. Only equal decisions contribute to the cross term,
and the cross block of $\Gamma_H$ has norm one. Thus after $T$
queries,
\begin{linenomath}
$$
 |W_T|\le\sqrt{(1-e_0)e_1}+\sqrt{e_0(1-e_1)}
 \le 2\sqrt{e(1-e)}\le 2\sqrt2/3.
$$
\end{linenomath}
The middle inequality is Cauchy--Schwarz applied to
$(\sqrt{1-e_0},\sqrt{1-e_1})$ and $(\sqrt{e_1},\sqrt{e_0})$.
Each augmented query changes progress by at most $2\lambda$,
so $T\ge(1-2\sqrt2/3)/(2\lambda)$. Simulating a flat query
with $2H+2$ augmented queries already gives the bound for $k<2C_1$.

\emph{The cost of a path.}

At each step of the simulation all addresses are at the same
depth, even when the leaf address is in superposition.
Each flag is read twice and so is the leaf type. A flat query
therefore changes progress by at most
\begin{linenomath}
$$
 4\left(\lambda_f\sum_{h=0}^{H-1}\lambda_t^h+\lambda_t^H\right).
$$
\end{linenomath}
For $k\ge2C_1$ the sum is at most two, so this is at most
$12\lambda$. The same constant drop in progress proves the
stronger flat bound.
\end{proof}

The two terms in the minimum have different origins. More levels
make the leaf harder to read, but the root flag is always one query
away. We must therefore choose $F$ as a function of the depth.

\subsection{Choosing the depth and the input length}
\label{sec:lower-length}

The zero reservoirs occupy only a small fraction of each word.
Yet they determine how often we must repeat the period, and hence
supply the leading term in the logarithm of the length.

\begin{theorem}[Lower bound at every sufficiently large even length]
\label{thm:lower}
There is an absolute $n_0$ such that for every $m\ge2$,
$0<\varepsilon\le11/11700$ and even $n\ge n_0$,
\[
 Q_{\varepsilon,m}(n)\ge
 \exp\!\left(\frac19\sqrt{\log n\,\log\log n}\right).
\]
\end{theorem}

\begin{proof}
\emph{The cost at depth $H$.}
Fix $\rho=10^{-3}$ and take $k=\lfloor H^{1/3}\rfloor$ and
$F=k^{4H}$ in Theorem~\ref{thm:masked}. We first check that its
distributions $\mu_a$ meet the hypotheses of
Proposition~\ref{prop:weighted-vector}. Their supports are disjoint
because distinct labels have distinct erasures.

One phase call in the proposition can select a flag or a type
in superposition. On the flag branches we implement the sign by
phase kickback with one flag query and supply the factor $i$
by a public controlled phase. The flag response qubit is $\ket{-}$
on these branches and $\ket{+}$ elsewhere, so the latter branches
are unchanged. For the weak type call use exposure $k/F$ on type
branches and angle zero elsewhere. Thus $\lfloor F/100\rfloor$ calls use at
most $F$ flag queries and total exposure at most $k/100$.
For any finite number of copies, Theorem~\ref{thm:masked} bounds
the trace norm of the difference of the averaged output states
by $1/10$. The probability of any fixed decision can therefore
differ by at most $1/20$ between labels $0$ and $a\ne0$.
With equal priors the success probability is at most
$(1+1/20)/2=21/40<2/3$. This verifies the hypothesis with $c_{\rm q}=1/100$.

Proposition~\ref{prop:weighted-vector}
gives $C_*=700$ and $C_1=2800$. Take $H$ large enough that
$k\ge2C_1$, or equivalently $H\ge5600^3$. Even this condition
alone illustrates the asymptotic nature of the bound.
Since $F\ge(k/C_1)^H$, the stronger flat bound in
Lemma~\ref{lem:recursive} shows that the number $T_H$ of
flat queries needed to distinguish the roots satisfies
$T_H=\Omega((k/2800)^H)$. Since $\log k=\tfrac13\log H+o(1)$,
\begin{equation}
 \log T_H\ge H\log(k/2800)-O(1)
          =\bigl(\tfrac13+o(1)\bigr)H\log H.
 \label{eq:depth-cost}
\end{equation}

\emph{From a root label to a testing instance.}
Write $N=N_0^H$ and $M=L_0^H$. By Lemmas~\ref{lem:erasure-depth}
and~\ref{lem:substitution}, the visible fraction is at least
$1-\rho/16>1/2$ and the erasures for roots $0$ and $1$ have
LCS at most $2\rho M<M/10$. The binary code of
Lemma~\ref{lem:binary} uses $e=39\cdot300\lceil\log_2 Q\rceil$
bits per letter and gives relative LCS deficit at least
$\gamma=11/975$. Replacing each blank by $e$ blanks preserves
the visible fraction.

Use the binary erasure of root $0$ as the public reference.
Corollary~\ref{cor:even-length} with $\rho_0=1/2$ applies at
every even length $n\ge n_H=2e(N+M)$. Root $0$ gives a word in
$\Dyck_2$, while root $1$ gives relative Hamming distance at least
$\gamma/6=11/5850$ from $\Dyck_m$ for every $m\ge2$. This strictly
exceeds every $\varepsilon\le\gamma/12=11/11700$.
A tester correct on the promise distinguishes the two roots
with average error at most $1/3$. Each bracket query takes at
most two flat queries by Section~\ref{sec:encoding}, so the
tester needs at least $T_H/2$ queries.

\emph{Fitting the word into length $n$.}
Recall that $N_0=(s+2)RP$, where $s=\Theta(H)$ and
$R=\Theta(F^2)$. The period contributes
$\log P=O(H^{2/3}\log H)=o(H\log H)$, whereas the reservoirs give
\begin{linenomath}
$$
 \log R=2\log F+O(1)=8H\log k+O(1)
       =\bigl(\tfrac83+o(1)\bigr)H\log H.
$$
\end{linenomath}
Since $Q=\Theta(H^2)$, we have $e=O(\log H)$. Using $M\le N$,
we obtain
\begin{linenomath}
$$
 \log n_H=H\log N_0+\log(2e(1+M/N))
         =\bigl(\tfrac83+o(1)\bigr)H^2\log H.
$$
\end{linenomath}

Now fix an even $n$ and choose
\begin{linenomath}
$$
 H=\left\lfloor\frac34\sqrt{\frac{\log n}{\log\log n}}\right\rfloor.
$$
\end{linenomath}
Then $\log H=(\tfrac12+o(1))\log\log n$, so
$\log n_H=(\tfrac34+o(1))\log n$. Thus the construction fits
for all sufficiently large $n$, and the repetition and padding
in Corollary~\ref{cor:even-length} fill the remaining space.
Substituting this depth in~\eqref{eq:depth-cost} gives
\[
 \log Q_{\varepsilon,m}(n)
 \ge \bigl(\tfrac18+o(1)\bigr)\sqrt{\log n\,\log\log n}.
\]
Since $1/8>1/9$, the claimed bound follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:lower} gives $c=1/9$ and $\varepsilon_0=11/11700$.
Theorem~\ref{thm:upper} gives the upper bound in the same query model.
Take the larger of the two length thresholds.

\end{proof}

\section*{Use of generative AI}

 The recent classical lower bounds of
Strauss~\cite{Strauss26} and, independently, Jackman, Palit and Raskhodnikova~\cite{JPR26}
gave us a concrete target of $o(n^{2/5})$ queries.

Initially, we began by using quantum counting to estimate stack heights in the classical tester. As
we changed the way we compared the unmatched brackets, the upper-bound exponent in our
notes went from $1/3$ to $2/7$ and then to $1/4$, each up to an arbitrarily small loss.
The lower bound in those same notes was $\Omega(1/\varepsilon)$. For fixed $\varepsilon$,
we could not even rule out a constant number of queries.

We then made use of OpenAI's ChatGPT (5.6, 6 and 6.1, via ChatGPT Pro/ Extra High) over 2 months in
developing both bounds in this paper. We also used Claude in between to check some arguments.

First, we had a logarithmic lower bound and were trying to prove a polynomial one which failed.  One question mattered on both sides. How much can we learn about a list of unmatched
brackets without knowing exactly where it begins? The two arguments eventually met at
$\exp(\Theta(\sqrt{\log n\,\log\log n}))$ queries.

 The write up is not in its final form yet and we will keep on developing it. Although, we have a broad idea of the whole proof we need to work towards understanding all the details. We hope to do this in the coming months.

\section*{Acknowledgements}
This work was supported by
JSPS Grant-in-Aid for Scientific Research (S) Nos.~24H00071,~25K24674, (A) Nos.~23H00468, 26H02489, (C) Nos.~25K15115, 25K14992, JSPS Grant-in-Aid for Challenging Research (Pioneering) No.~23K17455, and MEXT Quantum Leap Flagship Program (MEXT Q-LEAP) Grant Number JPMXS0120319794, JST CRONOS Japan Grant Number JPMJCS24K2.

\begingroup
\raggedright
\setlength{\bibsep}{2pt plus 0.5pt}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi: {\urlstyle{rm}\nolinkurl{#1}}}}
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup

\clearpage
\appendix
\renewcommand{\thesection}{\Roman{section}}

\section{Coherent preparation of the invariant state}\label{app:coherent-preparation}

A direct projection in Section~\ref{sec:states} succeeds with
probability as small as $1/D_G$. We prepare more copies than we
need and select a successful subset from each of two groups. By
the end we must have erased the choice of subsets and our estimate
of how many choices there were. The latter is delicate. Even a
phase depending on the estimate would prevent its uncomputation.

\begin{lemma}[Phase-preserving amplification]\label{lem:phase-prep}
Let $V$ be a unitary, $\Pi$ a known orthogonal projector and
$\Pi V\ket{0}=\lambda\ket{\psi}$, where $\norm{\ket{\psi}}=1$
and $\lambda\ge\lambda_0>0$ is real. For $0<\xi<1/2$, one can
prepare $\ket{\psi}$ cleanly to Euclidean error $\xi$ using
$O(\lambda_0^{-1}\log(1/\xi))$ calls to $V$ and $V^\dagger$.
The sequence of phases depends only on $\lambda_0$ and $\xi$.
The same construction works under coherent control of $V$,
with the guarantee on every branch meeting the threshold.
\end{lemma}
\begin{proof}
We give the rank-one specialization of singular vector transformation
used in fixed-point amplification~\cite[Lemma~25 and Theorems~26--27
of arXiv:1806.01838v1]{GSLW19}. With $\Pi_0=\ket{0}\bra{0}$,
the projected operator is
$\Pi V\Pi_0=\lambda\ket{\psi}\bra{0}$. Its polar factor takes
$\ket{0}$ to $\ket{\psi}$ with the phase fixed by the positive
coefficient $\lambda$.

Use Theorem~26 of that reference with threshold $\lambda_0/2$
and projected error $\kappa=\xi^2/4$. Its proof chooses a polynomial
approximating the sign function uniformly away from zero, then
chooses the phases from that polynomial. Neither choice uses
$\lambda$ or its singular vectors. The input and output projectors
used by the circuit are $\Pi_0$ and $\Pi$.
Writing $y$ for the full unit output and
$z=\ket{\psi}\ket{0}_{\rm aux}$ for the target, the projected
guarantee gives $|\langle z,y\rangle-1|\le\kappa$. Hence
$\norm{y-z}^2=2-2\operatorname{Re}\langle z,y\rangle\le2\kappa<\xi^2$.
This includes any amplitude outside the designated ancilla state.
The cost has the stated order since $\log(1/\kappa)=O(\log(1/\xi))$.
Controlling the calls to $V$ and $V^\dagger$ applies this same
sequence in every control block. Below threshold it still defines
a unitary, though we make no accuracy claim there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper-prep}]
\emph{Equal charge sums.}
Use $P,Z(F),c(F)$ from Section~\ref{sec:states} and a known
eigenbasis of $U_1$. Call $z\in\mathbb Z/D_G\mathbb Z$ the charge
of a basis vector with eigenvalue $e^{2\pi iz/D_G}$. In the
conjugate basis we keep the same label, so the corresponding
eigenvalue of $\overline{U_1}$ has the opposite exponent.
The projection $P$ therefore keeps exactly the terms with equal
charge sums in the two groups of $r$ copies.

Let $p$ be the charge distribution of $F$. It is also the label
distribution of $\overline F$ in the conjugate basis. In the
following probability calculations we use the distribution that
measuring the labels would give. The circuit keeps them coherent.
For $\widehat p(g)=\sum_z p(z)e^{2\pi igz/D_G}$ the probability of
equal sums is $c=c(F)=D_G^{-1}\sum_g|\widehat p(g)|^{2r}$.
By~\eqref{eq:upper-c}, $a=c^{-1/(2r)}\le D_G^{1/(2r)}\le e^{1/2}$,
since $r\ge\log D_G$ and logarithms are natural.

Prepare $m_1\ge r$ copies of $F$ in one bank and $m_1$ copies of
$\overline F$ in the other. A tag specifies one $r$-subset of
each bank. Among the $N_1=\binom{m_1}{r}^2$ tags let $K$ count
those with equal charge sums. Then $\mu=\mathbb E K=N_1c$.
We need both a rough estimate of $\mu$ and a much stronger bound
on the chance that a fresh count greatly exceeds it.

\emph{Overlapping selections.}
For every positive integer $q$ we claim that
\begin{equation}\label{eq:upper-moments}
 \mathbb E (K/\mu)^q\le\exp(\nu q(q-1)),
 \qquad \nu=(a-1)r^2/m_1.
\end{equation}
Fix an ordered list of $q$ tags, allowing repetitions. Reveal
the charges in their slots one tag at a time. Given all previously
revealed values, the next equality requires a signed sum of $t$
fresh charges to take a prescribed value. For $t>0$, Fourier
inversion and the power-mean inequality bound its probability by
\begin{linenomath}
$$
 D_G^{-1}\sum_g|\widehat p(g)|^t
 \le\left(D_G^{-1}\sum_g|\widehat p(g)|^{2r}\right)^{t/(2r)}
 =c^{t/(2r)}.
$$
\end{linenomath}
The signs only conjugate Fourier factors. For $t=0$ use the trivial
bound one. If the list uses $u$ distinct slots across the two banks,
the conditional bounds multiply to $c^{u/(2r)}$. Expanding $K^q$
and dividing by $(N_1c)^q$ thus bounds the normalized moment by
the expectation of $a^{2rq-u}$ over $q$ independent uniform tags.

The exponent counts repeated uses of slots. In a bank with $v$
previously used slots, let $J$ be the overlap of the next subset
with these slots. Expanding $(1+(a-1))^J$ gives
\begin{linenomath}
$$
 \mathbb E a^J
 =\sum_{j=0}^r\binom rj(a-1)^j\frac{(v)_j}{(m_1)_j}
 \le\left(1+(a-1)v/m_1\right)^r
 \le e^{(a-1)rv/m_1}.
$$
\end{linenomath}
Here $(v)_j$ is the falling factorial. Any $j$ specified draws
without replacement all hit old slots with probability
$(v)_j/(m_1)_j\le(v/m_1)^j$. At tag $i$ each bank has
$v\le(i-1)r$. Iterating the conditional bounds for both banks
gives the exponent $2\nu\sum_{i=1}^q(i-1)=\nu q(q-1)$.

\emph{Estimating the number of choices.}
Set $\zeta=\delta/100$, $s=\lceil4\log(1/\zeta)\rceil+2$ and
$m_1=\lceil32r^2s\rceil$. Then $\nu\le1/(32s)$ and
$\operatorname{Var}(K)/\mu^2\le e^{2\nu}-1\le3\nu$ by
\eqref{eq:upper-moments} with $q=2$. Chebyshev's inequality gives
$\Pr[|K-\mu|>\mu/2]\le12\nu\le1/8$.
Use the smallest odd $t_1\ge8\log(1/\zeta)$ and compute the
median $h_1$ of the counts from $t_1$ independent collections,
retaining all records. Call a median good if $\mu/2\le h_1\le2\mu$.
A bad median requires at least half the collections to fail, so
its total squared amplitude is at most
$2^{t_1}(1/8)^{t_1/2}=2^{-t_1/2}\le\zeta^2$.
The circuit never needs to know whether a median is good.

\emph{Removing the choice of tag.}
For a fixed median $h_1$ define a unitary $V_{h_1}$ on fresh
registers. Prepare a new pair of banks and compute its count $K$.
When $h_1K>0$, form a uniform superposition of the $K$ valid tags
and rotate a success flag to give its success component amplitude
$\min\{1,\sqrt{K/(16h_1)}\}$. For $h_1K=0$ use zero success
amplitude and a fixed tag. Uncompute the count and all temporary
label computations while the copies are still in their original
order. Controlled by the tag, move the selected copies to the
front of each bank in increasing order, preserving the order of
the others. Return to the computational basis, undo the preparations
of the unselected copies, and invert the known preparation of a
uniform tag over \emph{all} $N_1$ choices.

Let $\Pi$ test success and zero in all fresh work registers other
than the selected copies and the success flag. It does not test
the median or its records. Denote the desired vector, including
this fixed success flag and clean fresh workspace, by $\Psi$.
We analyze $\Pi V_{h_1}\ket{0}$ without measuring it.

Fix a good median. First omit the clipping in the formula for the
success component, purely as a linear calculation. Each valid tag
then has coefficient
$K^{-1/2}\sqrt{K/(16h_1)}=1/\sqrt{16h_1}$.
For any fixed tag the validity constraint acts only on its selected
copies. After the permutation these give exactly $Z(F)$, and the
unselected copies factor out unchanged. Their inverse preparations
clear them. The inverse uniform-tag preparation contributes
$1/\sqrt{N_1}$ on the zero tag for each of the $N_1$ identical
terms. Since $Z(F)=\sqrt c\,\Phi(F)$, the formal projected vector is
\begin{linenomath}
$$
 a_{h_1}\Psi,\qquad
 a_{h_1}=\frac{N_1\sqrt c}{\sqrt{16h_1}\sqrt{N_1}}
        =\sqrt{\frac{\mu}{16h_1}}
        \in[1/\sqrt{32},1/\sqrt8].
$$
\end{linenomath}
In particular, the scalar is positive for every good median.

\emph{The cost of clipping.}
Before the permutation the basis configurations are orthogonal.
The squared change in the success component is therefore the
expectation of $(\sqrt{K/(16h_1)}-1)_+^2$, where $x_+=\max\{x,0\}$.
Since $16h_1\ge8\mu$, putting $X=K/\mu$ bounds this by
\begin{linenomath}
$$
 \tfrac18\mathbb E[X\mathbf1_{X>8}]
 \le 8^{-s}\mathbb E X^s
 \le \exp(-s\log 8+(s-1)/32)
 \le e^{-2(s-1)}\le\zeta^8.
$$
\end{linenomath}
We used~\eqref{eq:upper-moments} with $q=s$ and
$\log 8-1/32>2$. Cleanup preserves the norm and projection
cannot increase it. Thus $y=\Pi V_{h_1}\ket{0}$ satisfies
$\norm{y-a_{h_1}\Psi}\le\zeta^4\le\zeta$.
In particular $\norm y\ge1/\sqrt{32}-\zeta>1/10$, and
$\norm{y/\norm y-\Psi}\le2\zeta/a_{h_1}\le12\zeta$ by the
reverse triangle inequality.

\emph{Erasing the estimate.}
Apply Lemma~\ref{lem:phase-prep} with threshold $1/10$ and error
$\zeta$ to $V_{h_1}$, controlled by the median. Reset the fixed
success flag in the target by a bit flip. Including the amplification
ancilla, every good branch is now within $13\zeta$ of the same
vector $\Psi_0=\Phi(F)\otimes\ket{0}_{\rm work}$.
A median-dependent phase would spoil the next estimate, even if
the reduced state of the selected copies were exactly right.

Let $B\ket{0}=\sum_h\ket{R_h}$ be the estimate preparation,
where the orthogonal, unnormalized records $\ket{R_h}$ include
median value $h$. If $\psi_h$ denotes the fresh output on branch
$h$, then
\begin{linenomath}
$$
 \left\|\sum_h\ket{R_h}\otimes\psi_h
              -B\ket{0}\otimes\Psi_0\right\|^2
 =\sum_h\norm{\ket{R_h}}^2\norm{\psi_h-\Psi_0}^2
 \le (13\zeta)^2+4\zeta^2.
$$
\end{linenomath}
Indeed the bad branches have total weight at most $\zeta^2$
and distance at most two. Applying $B^\dagger$ clears the records
in the comparison vector and preserves the distance, which is
at most $\sqrt{173}\,\zeta<\delta$.

Preparing and reversing the estimate costs $O(m_1t_1)$ calls.
Each use of $V_{h_1}$ or its inverse costs $O(m_1)$ calls, so
amplification costs $O(m_1\log(1/\zeta))$ calls. Together these
give $O(r^2\log^2(1/\delta))$ calls to $A$, $\overline A$ and
their inverses. The circuit preserves any external control selecting
$A$. The same squared-norm argument over orthogonal control labels
therefore gives the claimed error in superposition.
\end{proof}

\paragraph{Computational cost.}
The counts can be computed by dynamic programming. In each bank
tabulate the number of subsets of each prefix by size and charge
sum modulo $D_G$, branching on whether to include the last slot.
If $n_z,n'_z$ are the two counts for size $r$ and sum $z$, then
$K=\sum_z n_z n'_z$. Choosing $z$ with amplitudes
$\sqrt{n_z n'_z/K}$ for $K>0$ and tracing back each table with
amplitudes proportional to the square roots of the completion
counts prepares a uniform valid tag. The sum label can be erased
from the selected indices and charges. These operations use no
additional input queries, but the tables already have a dimension
of size $D_G$. Our query bound makes no comparable claim about
running time.

\section{Construction and analysis of the masked code}\label{app:masked}

In Theorem~\ref{thm:masked} we hide $a$ by shifting a period $\pi_a$ of length $P$.
Remember what helped the tester in Section~\ref{sec:states}.
For a uniform shift $t$ modulo $P$, the positions $x+t$ and $y+t$
are each uniform, yet $(y+t)-(x+t)=y-x$. The tester can still look
for correlations at any distance it likes.

After we replace the flags by a public mask (Section~\ref{sec:masked-flags}),
what survives averaging over $t$? Write $\zeta=e^{2\pi i/P}$. Two
terms of the final state with factors $\zeta^{ut}$ and $\zeta^{vt}$
give a cross term in the density matrix with factor $\zeta^{(u-v)t}$.
Its average vanishes unless $u\equiv v\pmod P$. When the frequencies
agree, the relative phase could still give away $a$.

To prevent this, we let each position select a row of $k$ integers.
We reduce the
congruence modulo $k$ distinct primes, one per column. Each pair
of terms we retain involves so few rows that we can make them
linearly independent. The label phases then cancel row by row
(Sections~\ref{sec:masked-fourier} and~\ref{sec:masked-average}),
leaving us free to choose the affine maps to separate the erasures
(Section~\ref{sec:masked-distance}).

Put $\eta=\rho/(4H)$. By Bertrand's postulate we may choose a prime
$Q$ between $\lceil2048\eta^{-2}\rceil$ and twice that integer.
In particular $Q=\Theta_\rho(H^2)$. Set
\begin{linenomath}
$$
 X=C_\rho kH,\qquad S=\lceil k^2X/\eta\rceil .
$$
\end{linenomath}
Here $C_\rho$ is a sufficiently large constant depending only on
$\rho$. We take $X\ge e^{100}$, $S+1\le X^5$ and $Q\le X^2$.
These conditions hold uniformly for large enough $C_\rho$, since
$S=\lceil4C_\rho k^3H^2/\rho\rceil$. The reason for the choice of
$S$ is that the exponent $\eta S$ in the distance estimate will
dominate the logarithm of the period.

For $0\le r<S$ let
\begin{linenomath}
$$
 A_r=(1,r+2,\ldots,(r+2)^{k-1}).
$$
\end{linenomath}
Include also the row $\mathbf 1=(1,\ldots,1)$, corresponding to
evaluation at $1$. Any $d\le k$ distinct rows in this collection
are independent over $\mathbb Q$. Their first $d$ columns form
a Vandermonde matrix at distinct evaluation points. The extra row
will account for the boundary of the payload.

Next, let us choose the period. Set $L=\lceil X^{200k}\rceil$ and $Z=\lceil X^{230k}\rceil$.
We truncate Fourier series at degree $L$. The larger scale $Z$
keeps the resulting frequency relations from wrapping around a modulus.

For $1\le d\le k$, Bertrand's postulate gives a prime
$p_d\in(2^{d-1}Z,2^dZ)$. These primes are distinct and exceed
$S+1$. Define
\begin{linenomath}
$$
 P=S\prod_{d=1}^k p_d,\qquad
 c_d=(P/p_d)^{-1}\pmod{p_d},\qquad
 \theta_d(i)=c_di/p_d\pmod 1.
$$
\end{linenomath}
The inverses exist since the moduli $S,p_1,\ldots,p_k$ are
pairwise coprime. For uniform $i$ modulo $P$, the Chinese
remainder theorem makes $i\bmod S$ and the $\theta_d(i)$
independent, each uniform on its own grid. Moving by $j$ adds
$j$ to the selector modulo $S$ and $\theta(j)$ to the point
$\theta(i)=(\theta_1(i),\ldots,\theta_k(i))$ modulo one.

The normalization by $c_d$ makes $c_dP/p_d$ equal to $1$
modulo $p_d$ and $0$ modulo every other prime $p_{d'}$.
This will let us read a frequency relation one coordinate at a
time. Indeed, for any $q\le k/4$ we have
$2qL(1+(S+1)^{k-1})\le 2kX^{205k}<Z$, so a multiple of $p_d$
of at most this magnitude must vanish.
The period is independent of $F$, and
\begin{linenomath}
$$
 \log P\le\log S+k\log Z+\tfrac{k(k+1)}2\log 2
          =O_\rho(k^2\log(kH)).
$$
\end{linenomath}

For each row choose $\alpha_r\in\mathbb F_Q^*$ and
$\beta_r\in\mathbb F_Q$. At position $i$, project the point
$\theta(i)$ along the selected row, divide the circle into $Q$
equal half-open intervals, and apply the row's affine map to the
interval index. Finally add the label. In formulas,
\begin{equation}\label{eq:masked-payload}
 \pi_a(i)=\alpha_r\lfloor Q(A_r\cdot\theta(i))\rfloor+\beta_r+a\pmod Q,
 \qquad r=i\bmod S.
\end{equation}
Changing a representative of a circle coordinate by an integer
changes the floor by a multiple of $Q$, since $A_r$ is integral.
The query bounds hold for every choice of these affine maps.
With $s,R,B$ as in Theorem~\ref{thm:masked}, the desired erasure is
\begin{equation}\label{eq:masked-codeword}
 C_a=0^B \pi_a^{(s-1)R}0^B.
\end{equation}
The exponent denotes concatenation. Since $B=RP$, the payload
has length $(s-1)B$ and $C_a$ has length $(s+1)B$.

\subsection{Hiding a shift with two zero reservoirs}\label{sec:masked-flags}

Choose $t$ uniformly from $\{0,\ldots,P-1\}$ and put $w=B/2+t$.
The middle $sB$ positions are all active. Starting at index zero
in $C_a$, take the slice
\begin{linenomath}
$$
 C_a[w:w+sB]=0^{B-w}\pi_a^{(s-1)R}0^w.
$$
\end{linenomath}
Moving the payload one place to the left costs us one leading
zero and gives us one extra trailing zero. We can undo both
changes in the erasure by exposing one zero on the left and
hiding one on the right.

Place a reservoir of $B$ filled zeros at either end of the middle.
Fix a public mask with $B/2$ active positions in each reservoir.
On the left activate a uniformly chosen $t$-subset of the inactive
positions. On the right deactivate a uniformly chosen $t$-subset
of the active positions, independently given $t$. This is possible
since $R$ is a multiple of six and $t<P\le B/2$.
The reservoirs now contribute $w$ and $B-w$ visible zeros.
Thus the raw length is $(s+2)B$ and the erasure is precisely
$0^w C_a[w:w+sB]0^{B-w}=C_a$ for every choice of the subsets.

Counting the visible zeros in the left reservoir would reveal
$t$ exactly. We show that even a quantum algorithm that queries
many copies in superposition gains little from the changed flags.

Fix the label and any finite number of independent copies.
Compare the actual oracle with one that uses the public masks
and leaves all filled types unchanged. Purify the algorithm and
keep the random choices in untouched, orthogonal basis registers.
Let $\Psi$ and $\Psi_{\rm pub}$ be the two final joint states
with the same purification of the randomness. For $T_f$ flag
queries we claim that
\begin{equation}\label{eq:masked-flags}
 \norm{\Psi-\Psi_{\rm pub}}\le T_f\sqrt{8/R}.
\end{equation}

Replace the flag queries in chronological order. When we replace
a query, all earlier flag queries already use the public masks.
Condition on the entire vector of shifts. The type queries may
have revealed information about these shifts, but the state
before the query is independent of the random subsets conditional
on the shifts. This is why we replace the earlier queries first.

Write this conditional algorithm state as
$\sum_{c,i}\ket{c,i}\ket{\phi_{c,i}}$, where $c$ is the copy,
$i$ the position, and $\sum_{c,i}\norm{\phi_{c,i}}^2=1$.
Let $D_{c,i}$ be the event that the flag differs from its public
value. An eligible position in copy $c$ changes with probability
$t_c/(B/2)=2t_c/B\le2/R$. All other positions have probability
zero. The two XOR oracles agree outside the changed addresses
and differ by at most two in operator norm on each such address.
By orthogonality, the conditional mean squared change is at most
\begin{linenomath}
$$
 4\sum_{c,i}\Pr(D_{c,i}\mid (t_b)_b)\norm{\phi_{c,i}}^2
 \le \frac8R.
$$
\end{linenomath}
No independence between addresses is needed. Averaging over the
shifts gives the same bound on the squared norm of the change
in the joint purification. The subsequent operations preserve
this norm, so the triangle inequality gives~\eqref{eq:masked-flags}.

With the public masks in place, all dependence on the shift is
in the middle. Its position $0\le j<sB$ lies in the payload
precisely when $B\le B/2+t+j<sB$. There the payload index is
$t+j-B/2$, congruent to $t+j$ modulo $P$ since $R$ is even.
Thus the filled type is $\pi_a(t+j)$ inside this interval and
zero outside it.

For $0\le x<1$, let $g_j(x)$ be the indicator of
$B\le B/2+Px+j<sB$, extended periodically. Its support on
$[0,1)$ is a half-open interval, possibly empty or full, with
endpoints on the $P$-point grid. At $x=t/P$ it tells us whether
to read the period or a zero. We next approximate both this
indicator and the rule for reading the period by short Fourier sums.

\subsection{Type queries admit short Fourier histories}\label{sec:masked-fourier}

Two discontinuities remain. A shift can move the end of the payload
past the query address, or move a point across a bin boundary.
Uniform approximation by a short Fourier sum is too much to ask.
A mean-square estimate over the random shift is easy for a fixed
address. The algorithm, however, may have used earlier queries to
concentrate on just those addresses where the estimate is poor.
We deal with this dependence at the end of the subsection.

Let $h$ be a real, right-continuous step function on the unit
circle with $|h|\le1$ and total variation $V$, including the
jump at zero. Write $\widehat h(m)=\int_0^1h(x)e^{-2\pi imx}\,dx$.
Its degree-$L$ Fej\'er polynomial is
\begin{linenomath}
$$
 h^{[L]}(x)=\sum_{|m|\le L}
 \left(1-\frac{|m|}{L+1}\right)\widehat h(m)e^{2\pi imx}.
$$
\end{linenomath}
This is an average of translates of $h$ against the nonnegative
kernel $(L+1)^{-1}|\sum_{j=0}^L e^{2\pi ijx}|^2$ of integral one.
Thus $h^{[L]}$ stays between the extreme values of $h$ and has
variation at most $V$.

For $m\ne0$, integration against the jump measure gives
$|\widehat h(m)|\le V/(2\pi|m|)$. Parseval's identity gives
\begin{linenomath}
$$
 \int_0^1|h-h^{[L]}|^2
 \le \frac{V^2}{2\pi^2}
 \left(\frac{L}{(L+1)^2}+\sum_{m>L}\frac1{m^2}\right)
 \le \frac{CV^2}{L}.
$$
\end{linenomath}
The first term accounts for the attenuation of the retained
modes, the second for the discarded tail. Here and below $C$
denotes an absolute constant that may change from line to line.

Our shifts lie on a grid, which can hit a jump exactly.
The difference $h-h^{[L]}$ has variation at most $2V$ and
absolute value at most two. Squaring is $4$-Lipschitz on
$[-2,2]$, so the squared error has variation at most $8V$.
On each grid interval the discrepancy between its integral and
its left endpoint value times $1/n$ is at most the variation
on that interval divided by $n$. Summing gives
\begin{equation}\label{eq:masked-fejer}
 \frac1n\sum_{j=0}^{n-1}|h(j/n)-h^{[L]}(j/n)|^2
 \le C\left(\frac{V^2}{L}+\frac Vn\right).
\end{equation}

For a sign function $f\colon\mathbb F_Q\to\{-1,1\}$, put
\begin{linenomath}
$$
 h_{r,f,a}(x)=f\bigl(\alpha_r\lfloor Qx\rfloor+\beta_r+a\bmod Q\bigr).
$$
\end{linenomath}
There are $Q$ bin boundaries and each jump has size at most two.
Let $d_r(a)\in\{0,\ldots,Q-1\}$ represent $\alpha_r^{-1}a$.
Since $\lfloor Qx+d_r(a)\rfloor=\lfloor Qx\rfloor+d_r(a)$,
we have $h_{r,f,a}(x)=h_{r,f,0}(x+d_r(a)/Q)$ even at a boundary.
Changing variables in the Fourier integral gives
\begin{equation}\label{eq:masked-label-phase}
 \widehat h_{r,f,a}(m)=e^{2\pi imd_r(a)/Q}\widehat h_{r,f,0}(m).
\end{equation}
The same phase survives Fej\'er averaging, since the multiplier
depends only on $m$ and $L$.

Let $J_a(t)$ be the type-sign reflection on one copy.
In the reservoirs keep the exact entry $f(0)$. At a middle address
$(j,f)$ put $r=(t+j)\bmod S$ and $x=A_r\cdot\theta(t+j)\bmod 1$.
The exact entry is $f(0)+g_j(t/P)(h_{r,f,a}(x)-f(0))$.
Replace it by
\begin{linenomath}
$$
 f(0)+g_j^{[L]}(t/P)\bigl(h_{r,f,a}^{[L]}(x)-f(0)\bigr).
$$
\end{linenomath}
Since $0\le g_j^{[L]}\le1$ and $|h_{r,f,a}^{[L]}|\le1$, the
resulting diagonal matrix $\widetilde J_a(t)$ is a Hermitian
contraction. We use it only in the analysis.

Write $E_a=J_a-\widetilde J_a$ and $N'=P/S$. For uniform $t$
modulo $P$ we claim
\begin{equation}\label{eq:masked-l2}
 \EE_t E_a(t)^*E_a(t)\preceq\delta_0^2 I,\qquad
 \delta_0^2=C\left(\frac{Q^2}{L}+\frac Q{N'}\right).
\end{equation}
Fix $(j,f)$. Conditional on $r$, the residues of $t+j$ modulo
the primes $p_d$ remain independent and uniform. Multiplication
by $A_{r,d}c_d$ permutes each residue set since $r+2<p_d$.
The resulting sum of fractions with denominators $p_d$ is uniform
modulo one on the $N'$-point grid. Indeed, after multiplication by
$N'$, reduction modulo each $p_d$ recovers the corresponding
numerator up to the invertible factor $N'/p_d$.

Apply~\eqref{eq:masked-fejer} with $V\le2Q$ on this conditional
grid and average over $r$. For $g_j$ use the original, unconditional
$P$-point grid with $V\le2$. Abbreviating the two functions by
$h,g$, the entrywise error is
\begin{linenomath}
$$
 g(h-h^{[L]})+(g-g^{[L]})(h^{[L]}-f(0)).
$$
\end{linenomath}
Its squared magnitude is at most
$2|h-h^{[L]}|^2+8|g-g^{[L]}|^2$. No independence between these
errors is needed. Since $P\ge N'$, their combined mean square
has the claimed bound. The matrices are diagonal, so this proves
\eqref{eq:masked-l2}.

Write $\chi_\nu(t)=e^{2\pi i\nu t/P}$. We will use an expansion
\begin{equation}\label{eq:masked-expansion}
 \widetilde J_a(t)=\sum_b\lambda_b(a)D_b\chi_{\nu_b}(t),
 \qquad \sum_b\norm{D_b}\le \Lambda=CSQ(1+\log L)^2,
\end{equation}
where each $D_b$ is diagonal and independent of $a,t$. Keep
terms with the same frequency separate if their label phases
differ.

Expand the selector of row $r$ as
$S^{-1}\sum_{z=0}^{S-1}e^{2\pi iz(t+j-r)/S}$. The interval mode
$\ell$ contributes frequency $\ell$, and the row mode $m$ contributes
$m\omega_r$ since $A_r\cdot\theta(t+j)=\omega_r(t+j)/P\bmod 1$.
By~\eqref{eq:masked-label-phase}, a term $b=(r,z,\ell,m)$ has
\begin{equation}\label{eq:masked-freq}
 \begin{aligned}
 \nu_b&=\ell+zP/S+m\omega_r\pmod P,\qquad
 \omega_r=\sum_{d=1}^k A_{r,d}c_dP/p_d,\\
 \lambda_b(a)&=e^{2\pi imd_r(a)/Q},\qquad
 |\ell|,|m|\le L,\quad 0\le z<S .
 \end{aligned}
\end{equation}
The phases involving $j$ alone go into $D_b$. Subtracting $f(0)$
inside the parentheses changes only the row coefficient at $m=0$,
whose label phase is one. The separate term $f(0)$ has frequency
zero and phase one.

The jump estimate bounds the interval and row coefficients by
$C/(1+|\ell|)$ and $CQ/(1+|m|)$, respectively, including the
constant modes. Taking the maximum over diagonal entries gives
\begin{linenomath}
$$
 \norm{D_{r,z,\ell,m}}
 \le \frac{CQ}{S(1+|\ell|)(1+|m|)}.
$$
\end{linenomath}
Summing over $z$ cancels $1/S$. Summing over $r$ costs $S$,
and each harmonic sum costs $O(1+\log L)$. This proves
\eqref{eq:masked-expansion} without a factor for the number of
addresses or sign functions.

\paragraph{Dependence on earlier queries.}
The estimate in~\eqref{eq:masked-l2} applies directly to a fixed
vector $v$. For a vector depending on the shifts, we can still
apply it to each Fourier coefficient separately. We need to count
frequencies in only one shift variable at a time.

Let $\mathbf t=(t_1,\ldots,t_K)$ be independent uniform shifts,
and let $\Pi_i$ project onto the addresses in copy $i$.
Write $\norm{v}_{L^2}^2=\EE_{\mathbf t}\norm{v(\mathbf t)}^2$.
A single frequency in~\eqref{eq:masked-expansion} now acts by
$U_\nu(\mathbf t)=\sum_i\chi_\nu(t_i)\Pi_i$.

\begin{lemma}[Fourier support under coherent copy selection]
\label{lem:masked-copy-support}
Start with a shift-independent vector and apply
$U_{\nu_1},\ldots,U_{\nu_d}$ for a fixed list of frequencies,
with arbitrary shift-independent linear maps before, between
and after them. In each variable $t_i$ the resulting vector has
Fourier support contained in the subset sums of
$\nu_1,\ldots,\nu_d$ modulo $P$, hence of size at most $2^d$.

More generally, if $v$ has at most $s_0$ frequencies in each
variable separately, then
\begin{linenomath}
$$
 \left\|\sum_i E_a(t_i)\Pi_i v\right\|_{L^2}
 \le \sqrt{s_0}\,\delta_0\norm{v}_{L^2},
$$
\end{linenomath}
where $E_a(t_i)$ acts within the addresses of copy $i$.
\end{lemma}
\begin{proof}
Fix $i$. A known linear map mixes coefficients without introducing
frequencies. Applying $U_\nu$ leaves the frequencies in $t_i$
unchanged on the other copies and adds $\nu$ on copy $i$.
Thus a support set $A$ becomes a subset of $A\cup(A+\nu)$.
Starting from $\{0\}$ proves the first assertion by induction.

For the second, fix all shifts except $t_i$ and write
$\Pi_i v=\sum_\sigma\chi_\sigma(t_i)v_{i,\sigma}$ with at most
$s_0$ terms. The coefficients are independent of $t_i$.
Cauchy--Schwarz, \eqref{eq:masked-l2} and Parseval give
\begin{linenomath}
$$
\begin{aligned}
 \EE_{t_i}\norm{E_a(t_i)\Pi_i v}^2
 &\le s_0\sum_\sigma\EE_{t_i}\norm{E_a(t_i)v_{i,\sigma}}^2\\
 &\le s_0\delta_0^2\sum_\sigma\norm{v_{i,\sigma}}^2
  =s_0\delta_0^2\EE_{t_i}\norm{\Pi_i v}^2.
\end{aligned}
$$
\end{linenomath}
Average over the other shifts and sum over $i$. The error
operators preserve the mutually orthogonal copy subspaces, so
the squared norms add and $\sum_i\norm{\Pi_i v}^2=\norm v^2$.
Taking square roots proves the claim.
\end{proof}

The bound $2^d$ applies to one fixed list of frequencies.
We will apply the lemma to each list separately and use
\eqref{eq:masked-expansion} to pay for summing over the lists.
This is what keeps the error independent of the number of copies.

\subsection{Averaging cancels the label}\label{sec:masked-average}

When we average the density matrix over the shifts, two terms
of equal frequency can still interfere. We will show that for
short products they also have equal label phases. This is why
we first truncate the expansion in the number of reflections
and only then use the Fourier approximation.


Keep the flags public and fix any finite number $K$ of copies.
Let $\psi_a(\mathbf t)$ be the final unit vector of the purified
algorithm for shifts $\mathbf t=(t_1,\ldots,t_K)$. Write its
$j$th type call as
\begin{linenomath}
$$
 \cos\Theta_j+i\sin\Theta_j\,J_a(\mathbf t),
 \qquad J_a(\mathbf t)=\sum_i J_a(t_i)\Pi_i,
$$
\end{linenomath}
where $\Theta_j$ is diagonal on the public controls. Put
$u_j=\norm{\sin\Theta_j}$ and $\tau=\sum_j u_j\le k/100$.
The controls can be in superposition. The two multipliers are
fixed operators, and their norms are at most $1$ and $u_j$,
respectively.

Expand the product of the calls. A history $I$ chooses the
reflection term at precisely the calls in $I$. Its degree is
$|I|$ and its norm is at most $w_I=\prod_{j\in I}u_j$.
Every product with $d$ distinct indices occurs $d!$ times in
the expansion of $\tau^d$, so $\sum_{|I|=d}w_I\le\tau^d/d!$.
Set $q=\lfloor k/4\rfloor$. Discarding degrees above $q$ costs
at most
\begin{linenomath}
$$
 \sum_{d>q}\frac{\tau^d}{d!}
 \le e^\tau\frac{\tau^{q+1}}{(q+1)!}
 \le e^\tau\left(\frac{e\tau}{q+1}\right)^{q+1}
$$
\end{linenomath}
in norm, uniformly in the shifts.

In each remaining history replace the reflections in chronological
order by their approximations from~\eqref{eq:masked-expansion}.
Call the resulting sum $\widetilde\psi_a(\mathbf t)$. It need
not be normalized.

Fix a history of degree $d\le q$ and factor out $w_I$, omitting
zero-weight histories. All remaining public factors are contractions.
At the $h$th replacement, expand only the preceding $h-1$
approximate reflections. For each fixed list $b_1,\ldots,b_{h-1}$
of Fourier terms, the incoming vector has $L^2$ norm at most
$\prod_{j<h}\norm{D_{b_j}}$ and at most $2^{h-1}$ frequencies
in each shift variable. Indeed, a term acts by the character
operator $U_{\nu_b}$ of Section~\ref{sec:masked-fourier}, followed
by the same diagonal coefficient $D_b$ on each copy and a phase
of modulus one.

Lemma~\ref{lem:masked-copy-support} bounds the error on this
vector by $2^{(h-1)/2}\delta_0$ times its $L^2$ norm. The later
reflections are still exact and cannot increase the error.
Summing over the lists costs at most $\Lambda^{h-1}$, so the total
error for this history, restoring its weight, is at most
\begin{linenomath}
$$
 w_I\delta_0\sum_{h=1}^d(\sqrt2 \Lambda)^{h-1}
 \le w_I\delta_0 q(\sqrt2 \Lambda)^q,
$$
\end{linenomath}
where we take $\Lambda\ge1$. Since $\sum_I w_I\le e^\tau$, we obtain
\begin{equation}\label{eq:masked-total}
 \norm{\psi_a-\widetilde\psi_a}_{L^2}
 \le e^\tau\left(\frac{e\tau}{q+1}\right)^{q+1}
    +e^\tau q(\sqrt2 \Lambda)^q\delta_0 .
\end{equation}

\paragraph{Cancellation in each copy.}
We claim that the positive operator
\begin{linenomath}
$$
 \Omega_a=\EE_{\mathbf t}\,
 \widetilde\psi_a(\mathbf t)\widetilde\psi_a(\mathbf t)^*
$$
\end{linenomath}
is exactly the same for every label. We can now expand each
$U_\nu$ as $\sum_i\chi_\nu(t_i)\Pi_i$. We use this expansion
only to identify the surviving phases, so we pay no factor
depending on $K$ in~\eqref{eq:masked-total}.

Pair a term of the vector with a term of its adjoint. Count
frequencies and phase exponents positively in the first term
and negatively in the second. Independence of the shifts and
orthogonality of the characters force the net frequency to
vanish modulo $P$ \emph{in every copy separately} for the pair
to survive.

Fix one such copy. Among the at most $2q$ Fourier factors in the
pair, collect those assigned to this copy. Let $\ell,z$ be the
signed sums of their interval and selector indices, and let
$m_r$ be the signed sum of the row modes using selector $r$.
By~\eqref{eq:masked-freq}, for the set $\mathcal R$ of rows used,
\begin{linenomath}
$$
 \ell+zP/S+\sum_{r\in\mathcal R}m_r\omega_r\equiv0\pmod P,
 \qquad |\ell|\le2qL,\quad \sum_r|m_r|\le2qL.
$$
\end{linenomath}
Reduce modulo $p_d$. The selector term disappears since $p_d$
divides $P/S$, and the choice of $c_d$ gives
$\omega_r\equiv A_{r,d}\pmod{p_d}$. Thus
\begin{linenomath}
$$
 \ell+\sum_{r\in\mathcal R}m_r A_{r,d}\equiv0\pmod{p_d}.
$$
\end{linenomath}
The absolute value of the left side is at most
$2qL(1+(S+1)^{k-1})<Z<p_d$. Hence this is an integer equality
for each $d$, giving
\begin{linenomath}
$$
 \ell\mathbf 1+\sum_{r\in\mathcal R}m_r A_r=0.
$$
\end{linenomath}
Here the extra Vandermonde row accounts for the moving boundary.
There are at most $1+2q\le k$ distinct rows, so $\ell=0$ and
every $m_r=0$. In particular, the label phase contributed by
this copy is
\begin{linenomath}
$$
 \exp\!\left(\frac{2\pi i}{Q}\sum_{r\in\mathcal R}m_r d_r(a)\right)=1.
$$
\end{linenomath}
This holds in every copy. All remaining coefficients are
independent of $a$, so we may write $\Omega_a=\Omega$.

Since $q+1>k/4$ and $\tau\le k/100$, the first term
of~\eqref{eq:masked-total} is at most
$e^{k/100}(e/25)^{k/4}\le e^{-k/2}$.
For the second, recall that $S\le X^5$, $Q\le X^2$,
$L\ge X^{200k}$ and $N'\ge X^{230k}$. Since
$1+\log L\le 1+201k\log X\le X^2$, we have
$\Lambda\le CX^{11}\le X^{12}$ and
$\delta_0^2\le C(X^{4-200k}+X^{2-230k})$, increasing
$C_\rho$ if necessary. In particular $\delta_0\le X^{3-100k}$.
Using $e^\tau q\le X^k$ and $\sqrt2 \Lambda\le X^{13}$ gives
\begin{linenomath}
$$
 e^\tau q(\sqrt2 \Lambda)^q\delta_0
 \le X^{k+13k/4+3-100k}\le X^{-80k}.
$$
\end{linenomath}

Put $\delta=e^{-k/2}+X^{-80k}$. Then
$\norm{\widetilde\psi_a}_{L^2}\le1+\delta$. For any vectors $u,v$,
writing $uu^*-vv^*=(u-v)u^*+v(u-v)^*$ gives
$\norm{uu^*-vv^*}_1\le\norm{u-v}(\norm u+\norm v)$.
Averaging and applying Cauchy--Schwarz therefore yields
\begin{linenomath}
$$
 \left\|\EE_{\mathbf t}\psi_a(\mathbf t)\psi_a(\mathbf t)^*
             -\Omega\right\|_1
 \le \delta(2+\delta).
$$
\end{linenomath}
Tracing out the algorithm's workspace cannot increase the trace
norm of this Hermitian difference. Restoring the actual flags
costs at most $2F\sqrt{8/R}$ per label by~\eqref{eq:masked-flags}
and the same rank-one estimate on the joint purifications.
Comparing both labels to the common operator gives
\begin{linenomath}
$$
 \norm{\varrho_a-\varrho_b}_1
 \le 4F\sqrt{8/R}+2\delta(2+\delta)<1/10,
$$
\end{linenomath}
since $R\ge2^{24}F^2$, $k\ge32$ and $X\ge e^{100}$.

This proves the query guarantee of Theorem~\ref{thm:masked}
for every choice of the affine maps. We can now choose them
solely to keep the erasures far apart.

\subsection{Choosing the maps to separate the erasures}
\label{sec:masked-distance}

A selector occurs many times in a period, always with the same
affine map. Cut the period at multiples of $S$, however, and each
block uses every map exactly once and in the same order. This
simple observation lets us expose the maps one match at a time.

\begin{lemma}[Separation of cyclic windows]\label{lem:masked-windows}
There is a choice of the affine maps such that for every $a\ne b$,
any length-$S$ cyclic window of $\pi_a$ and any length-$S$ cyclic
window of $\pi_b$ have LCS less than $\eta S$.
\end{lemma}
\begin{proof}
Call a length-$S$ block starting at a multiple of $S$ aligned.
Each aligned block sees the selectors $0,\ldots,S-1$ in order.
We first prove the stronger bound $\eta S/3$ for two aligned blocks.

Draw all slopes and offsets independently, each $\alpha_r$ uniformly
from $\mathbb F_Q^*$ and each $\beta_r$ uniformly from $\mathbb F_Q$.
Fix labels $a\ne b$ and an aligned block in each period. Let
$g_i,h_j$ be the bin indices at offsets $i,j$ in the two blocks.
They are fixed before the maps are chosen. A match at $(i,j)$ requires
\begin{linenomath}
$$
 \alpha_i g_i+\beta_i+a=\alpha_j h_j+\beta_j+b
 \quad\text{in }\mathbb F_Q.
$$
\end{linenomath}
Consider a prescribed alignment of $t=\lceil\eta S/3\rceil$ pairs.
Read its pairs in order, revealing the maps up to and including
selector $\max\{i,j\}$ at each step. Both indices increase strictly,
so their maximum does too. In particular the map at this maximum
is still fresh, conditional on everything revealed so far.

If $i\ne j$, expose the smaller selector first if necessary. The
offset of the larger selector makes the conditional match probability
$1/Q$. If $i=j$, the offsets cancel and we need
$\alpha_i(g_i-h_i)=b-a$. Since $a\ne b$, at most one nonzero slope
works. Thus the probability of the entire alignment is at most
$(Q-1)^{-t}$.

There are at most $P$ block starts per period and $\binom St^2$
ways to specify the matched positions. The probability of any
forbidden alignment is at most
\begin{linenomath}
$$
 Q^2P^2\binom St^2(Q-1)^{-t}
 \le (QP)^2\left(\frac{9e^2}{\eta^2(Q-1)}\right)^t
 \le (QP)^2 e^{-2t},
$$
\end{linenomath}
since $Q-1\ge1024\eta^{-2}$. By the choice of the primes,
\begin{linenomath}
$$
 \log(QP)\le 7\log X+k\log Z+\tfrac{k(k+1)}2\log 2
 \le 235 k^2\log X < k^2X/3\le t.
$$
\end{linenomath}
Here $Z\le2X^{230k}$ and $X\ge e^{100}$. The failure probability
is less than one. Fix maps for which every such block pair has
LCS at most $t-1<\eta S/3$.

Finally, $S$ divides $P$, so an arbitrary cyclic window meets at
most two consecutive aligned blocks, even across the end of the
period. An alignment of two windows can cross one block boundary
on each side. It therefore visits at most three block pairs, each
contributing fewer than $\eta S/3$ matches.
\end{proof}


Write $W_a=\pi_a^{(s-1)R}$ for the payload of length $U=(s-1)B$.
Since $S$ divides $P$, each payload splits into $U/S$ blocks
of length $S$. Follow any alignment of $W_a$ and $W_b$ for
$a\ne b$. As in Lemma~\ref{lem:substitution}, each change of
block pair increases the sum of the two block indices. At most
$2U/S-1$ pairs are visited, and Lemma~\ref{lem:masked-windows}
bounds the contribution of each by $\eta S$. Hence
$\LCS(W_a,W_b)<2\eta U$.

The two runs of zeros add exactly $2B$ to the LCS, even though
zero can occur inside the payload. Indeed, if two words start
with the same letter, an optimal alignment can pair their first
positions. If neither is used, we can prepend a match. If just
one is used, we can move its partner to the first position.
The same argument applies at the end. Removing the common prefix
and suffix one letter at a time gives
$\LCS(C_a,C_b)=2B+\LCS(W_a,W_b)$. Consequently,
\begin{linenomath}
$$
 \frac{\LCS(C_a,C_b)}{L_0}
 <\frac{2B+2\eta U}{(s+1)B}
 \le \frac{2}{s+1}+2\eta
 <\frac{5\rho}{8H}<\frac{\rho}{H}.
$$
\end{linenomath}
Together with the fixed erasure in Section~\ref{sec:masked-flags}
and the query bound in Section~\ref{sec:masked-average}, this proves
Theorem~\ref{thm:masked}. \qed

\section{Extracting matrices from weighted many-copy hardness}
\label{app:weighted-vector}

We prove Proposition~\ref{prop:weighted-vector} by contraposition.
If no matrix with the prescribed singular vectors has sufficiently
small filtered norms, we construct a cheap algorithm on finitely
many independent samples with a common label. We adapt the argument
of Ben-David and Ebtehaj~\cite[Lemma~6.12 and Theorem~7.12]{bd-e}
to unequal query angles, tracking the two weights throughout.

\subsection{The cost of changing a Gram matrix}\label{sec:weighted-duality}

Fix an alternative label $a\ne0$ and call it $1$ for the duration
of the argument. Write $X=X_0\sqcup X_1$ for the disjoint union
of the two finite supports and put $g(x)=b$ for $x\in X_b$.
With equal priors the input law is $\mu=(\nu_0+\nu_1)/2$.
Thus $D=\operatorname{diag}(\sqrt{\mu(x)}:x\in X)$ is invertible.

On input $x$, the oracle $W_x$ multiplies the basis state of
port $p$ by $e^{i\theta_p s_p(x)}$, where $s_p(x)\in\{-1,1\}$
and $0<\theta_p\le\pi/2$. There is also a dummy port of phase one.
All sums and constraints below range over the finite set of
active ports. These separate distinct inputs, since we can read
each flag and choose any sign of each filled type. Put
\begin{linenomath}
$$
 w_p=\sin\theta_p,\qquad
 \Delta_p(x,y)=\mathbf{1}_{s_p(x)\ne s_p(y)}.
$$
\end{linenomath}
When the signs differ, the two phases are distance $2w_p$ apart.
In particular, a type port of weight $k/F$ can have much less
effect on an overlap than a flag port of weight one.

Suppose the vectors indexed by the inputs start with Gram matrix
$J$, the all-ones matrix. Perfect decisions would give the Gram
matrix $G_{xy}=\mathbf{1}_{g(x)=g(y)}$ if the final vectors were
$\ket{g(x)}$. To account for the change $J-G$, we assign each
port a positive semidefinite matrix $X_p$. Only the entries at
which its signs differ contribute. We allow any Hermitian
zero-diagonal change $A$, since later we will relax the target.
Define
\begin{equation}\label{eq:weak-primal}
 \mathcal C_\mu(A)=
 \min_{\substack{X_p\succeq0\\ A=\sum_p w_p\Delta_p\circ X_p}}
 \sum_p\Tr(D^2X_p).
\end{equation}
If $X_p$ is the Gram matrix of vectors $\kappa_{p,x}$, the
objective is $\EE_{x\sim\mu}\sum_p\norm{\kappa_{p,x}}^2$.
These vectors supply the catalyst in Section~\ref{sec:weak-conversion}.

\begin{lemma}[Weighted adversary duality]\label{lem:weighted-duality}
For every Hermitian $A$ indexed by $X$ with zero diagonal,
\begin{equation}\label{eq:weak-dual}
 \mathcal C_\mu(A)=
 \max_{\substack{\Gamma=\Gamma^\dagger,\ \operatorname{diag}\Gamma=0\\
                  w_p\norm{\Gamma\circ\Delta_p}\le1\ \text{for all }p}}
 \Tr(\Gamma DAD).
\end{equation}
Both optima are attained.
\end{lemma}

\begin{proof}
First absorb the distribution into the variables. Set $Y_p=DX_pD$.
This change is reversible and preserves positive semidefiniteness
in both directions. Since $D$ is diagonal,
$D(\Delta_p\circ X_p)D=\Delta_p\circ Y_p$.
Thus we minimize $\sum_p\Tr Y_p$ subject to $Y_p\succeq0$ and
\begin{linenomath}
$$
 DAD=\sum_p w_p\Delta_p\circ Y_p.
$$
\end{linenomath}

Work on the real vector space of Hermitian matrices with pairing
$\langle U,V\rangle=\Tr(UV)$. The equality has zero diagonal
on both sides, so its multiplier $\Gamma$ may be taken Hermitian
with zero diagonal. Entrywise multiplication by the real symmetric
matrix $\Delta_p$ is self-adjoint for this pairing. The Lagrangian
is therefore
\begin{linenomath}
$$
 \Tr(\Gamma DAD)+
 \sum_p\Tr\bigl((I-w_p(\Gamma\circ\Delta_p))Y_p\bigr).
$$
\end{linenomath}
Its infimum over $Y_p\succeq0$ equals $\Tr(\Gamma DAD)$ if
$I-w_p(\Gamma\circ\Delta_p)\succeq0$ for every $p$.
Otherwise a positive multiple of a rank-one projector onto a
negative eigendirection makes the infimum $-\infty$.

The Boolean signs supply the other half of the norm constraint.
Let $S_p=\operatorname{diag}(s_p(x):x\in X)$ and
$B_p=\Gamma\circ\Delta_p$. Every surviving entry joins opposite
signs, so $S_pB_pS_p=-B_p$. Conjugating $I-w_pB_p\succeq0$
by $S_p$ gives $I+w_pB_p\succeq0$ as well. Together these
inequalities are equivalent to $w_p\norm{B_p}\le1$.

It remains to justify strong duality. Assign each unordered
pair $\{x,y\}$ of distinct inputs to a port $p$ separating it.
Set $(Y_p)_{xy}=(DAD)_{xy}/w_p$ at that port, use the conjugate
entry at $(y,x)$, and set all other off-diagonal entries for
this pair to zero. Adding a sufficiently large multiple of the
identity to each $Y_p$ makes it positive definite without changing
the equality. The dual is strictly feasible at $\Gamma=0$.
Slater's theorem now gives equality and attainment of both
optima.
\end{proof}

For flags the dual allows filtered norm one, for type signs $F/k$.
Dividing by a norm of order at least $F$ gives the scales $O(1/F)$
and $O(1/k)$ needed in Section~\ref{sec:composition}.

\subsection{Implementing a relaxed target}\label{sec:weak-conversion}

The witnesses in~\eqref{eq:weak-primal} supply a vector $c_x$ that
allows the conversion in one query. There is no reason to expect
that we can prepare $c_x$ cheaply. But the conversion returns it
unchanged. By sharing one copy of $c_x/\sqrt T$ among $T$ steps,
we make its omission inexpensive. We spell out this argument,
following Belovs and Yolcu~\cite[Theorem~7.5]{BY23} and the
distributional application by Ben-David and Ebtehaj~\cite{bd-e}.

\begin{lemma}[Implementing a relaxed target]\label{lem:weak-conversion}
Let $\Psi$ be Hermitian with all entries in its same-output blocks
equal to one. If $\norm{D(\Psi-G)D}_1\le\delta$, then for every
integer $T\ge1$ there is a $T$-query algorithm with $\mu$-average
error at most
\begin{linenomath}
$$
 2\delta+\frac{2\mathcal C_\mu(J-\Psi)}{T}.
$$
\end{linenomath}
\end{lemma}

\begin{proof}
\emph{Realizing the Gram difference.}
Although $\Psi$ need not be a Gram matrix, we can realize
$J-\Psi$ as the difference of two Gram matrices. Write
$D(\Psi-G)D=E_+-E_-$ for its positive and negative parts.
The diagonal vanishes, so
$\Tr E_+=\Tr E_-\le\delta/2$.
Choose vectors $h_x^\pm$ with Gram matrices $D^{-1}E_\pm D^{-1}$.
In a common space $\mathcal H$ with a two-dimensional decision
summand and an orthogonal auxiliary summand, put
\begin{linenomath}
$$
 a_x=\ket{0}\oplus h_x^-,\qquad
 b_x=\ket{g(x)}\oplus h_x^+.
$$
\end{linenomath}
Their Gram difference is
$J-G+D^{-1}(E_--E_+)D^{-1}=J-\Psi$, and
$\EE_{x\sim\mu}\norm{h_x^\pm}^2=\Tr E_\pm$.

\emph{One query with a catalyst.}
Take optimal witnesses $X_p$ for $J-\Psi$ in~\eqref{eq:weak-primal}
and write $X_p(x,y)=\langle\kappa_{p,x},\kappa_{p,y}\rangle$,
with the inner product conjugate linear in its first argument.
In the direct sum $\mathcal K$ of the port spaces, set
\begin{linenomath}
$$
 d_p(x)=e^{i(\pi/4-\theta_p/2)s_p(x)},\qquad
 c_x=\frac1{\sqrt2}\bigoplus_p d_p(x)\kappa_{p,x}.
$$
\end{linenomath}
The oracle $W_x$ acts on the port index and leaves the witness
register untouched. For every $p$,
\begin{linenomath}
$$
 1-e^{-i\theta_p s_p(x)}e^{i\theta_p s_p(y)}
 =2w_p d_p(x)\overline{d_p(y)}\,\Delta_p(x,y).
$$
\end{linenomath}
Both sides vanish for equal signs. For opposite signs, writing
$s=s_p(x)$, both equal $2is\sin\theta_p\,e^{-i\theta_p s}$.
The inner product of the catalyst components supplies the
conjugate phase and a factor $1/2$. Hence
\begin{linenomath}
$$
\begin{aligned}
 \langle c_x,c_y\rangle-\langle W_xc_x,W_yc_y\rangle
 &=\sum_p w_p\Delta_p(x,y)X_p(x,y)\\
 &=\langle a_x,a_y\rangle-\langle b_x,b_y\rangle.
\end{aligned}
$$
\end{linenomath}
Thus the families $a_x\oplus W_xc_x$ and $b_x\oplus c_x$ have
equal Gram matrices. Sending each vector of the first family
to its counterpart preserves the norm of every linear combination.
This gives a well-defined isometry of their spans, which we extend
to a single input-independent unitary $V$ on $\mathcal H\oplus
\mathcal K$ by completing orthonormal bases. We have
\begin{equation}\label{eq:catalyst-one}
 V(a_x\oplus W_xc_x)=b_x\oplus c_x,\qquad
 \EE_{x\sim\mu}\norm{c_x}^2=\tfrac12\mathcal C_\mu(J-\Psi).
\end{equation}

\emph{Reusing the same vector.}
Work in $(\mathbb C^T\otimes\mathcal H)\oplus\mathcal K$.
There are $T$ clock sectors and just one catalyst sector.
A fixed unitary on the clock sends $\ket{1}$ to
$T^{-1/2}\sum_{j=1}^T\ket j$ and acts trivially on $\mathcal K$.
For the moment start with
$(\ket{1}\otimes a_x)\oplus c_x/\sqrt T$ and apply this unitary.
These vectors need not be normalized. We are establishing a
linear identity for the circuit.

At step $j$, apply $W_x$ on $\mathcal K$ and the identity on
all clock sectors. This takes one query by routing the clock
sectors through the dummy port. Apply $V$ on the direct sum of
sector $j$ and $\mathcal K$, leaving the other sectors alone.
By~\eqref{eq:catalyst-one}, after step $j$ the vector is
\begin{linenomath}
$$
 \frac1{\sqrt T}\left(
 \sum_{r=1}^j\ket r\otimes b_x+
 \sum_{r=j+1}^T\ket r\otimes a_x\right)
 \oplus\frac{c_x}{\sqrt T}.
$$
\end{linenomath}
The catalyst is thus ready for the next step. After
step $T$, undo the clock preparation. The resulting $T$-query
unitary $U_x$ satisfies
\begin{linenomath}
$$
 U_x\left((\ket{1}\otimes a_x)\oplus c_x/\sqrt T\right)
 =(\ket{1}\otimes b_x)\oplus c_x/\sqrt T.
$$
\end{linenomath}

\emph{Omitting the catalyst.}
Embed the decision basis vectors in clock sector $1$ with zero
auxiliary and catalyst components, and denote them by $e_0,e_1$.
Let $r_x^\pm$ consist of $h_x^\pm$ in the auxiliary part of that
sector and $c_x/\sqrt T$ in the catalyst sector. The identity
just proved reads $U_x(e_0+r_x^-)=e_{g(x)}+r_x^+$.
The algorithm starts in the known unit vector $e_0$ and applies
$U_x$. It never prepares either $r_x^-$ or $r_x^+$.

Measure the decision bit, assigning the orthogonal complement
of the decision space to outcome zero. The wrong-outcome
projector annihilates $e_{g(x)}$, so
\begin{linenomath}
$$
\begin{aligned}
 \Pr[\mathrm{error}\mid x]
 &\le \norm{U_xe_0-e_{g(x)}}^2
 =\norm{r_x^+-U_xr_x^-}^2\\
 &\le 2\norm{r_x^+}^2+2\norm{r_x^-}^2.
\end{aligned}
$$
\end{linenomath}
The auxiliary and catalyst components are orthogonal at each
endpoint, giving $\norm{r_x^\pm}^2=\norm{h_x^\pm}^2+\norm{c_x}^2/T$.
Averaging and using~\eqref{eq:catalyst-one} bounds the error by
\begin{linenomath}
$$
 2(\Tr E_++\Tr E_-)+\frac4T\EE_{x\sim\mu}\norm{c_x}^2
 \le 2\delta+\frac{2\mathcal C_\mu(J-\Psi)}{T}.
$$
\end{linenomath}
\end{proof}

\subsection{How independent copies force the singular vectors}
\label{sec:weighted-copies}

We let the tolerance on one copy tend to one. A cross block of
trace norm $\delta<1$ shrinks to trace norm at most $\delta^\ell$
on $\ell$ copies. The costs of successive corrections form a geometric
sum, so the quantity to watch is the one-copy cost divided by
$1-\delta$.

Write $u_b=(\sqrt{\nu_b(x)})_{x\in X_b}$ and $B=u_0u_1^\dagger$.
Restrict each $\Delta_p$ to $X_0\times X_1$ and let
\begin{linenomath}
$$
 \mathcal M=\{M\colon\mathbb C^{X_1}\to\mathbb C^{X_0}:
       w_p\norm{M\circ\Delta_p}\le1\text{ for every }p\}.
$$
\end{linenomath}
This set is convex and compact. Indeed, for each entry $(x,y)$
a separating port $p$ gives $|M_{xy}|\le1/w_p$, and all
constraints are closed. Define
\begin{linenomath}
$$
 S_*=\max\{\norm M:M\in\mathcal M,\
       \operatorname{Re}\langle u_0,Mu_1\rangle=\norm M\}.
$$
\end{linenomath}
The matrix $B$ itself shows that $S_*\ge1$. It has norm one
and maps $u_1$ to $u_0$. For the diagonal sign matrices $S_{p,b}$
on $X_b$, we have
$B\circ\Delta_p=(B-S_{p,0}BS_{p,1})/2$, of norm at most one.

\begin{lemma}[Using many copies]\label{lem:weighted-copy}
For some finite $\ell$, an algorithm given coherent query access
to $\ell$ independent samples with a common, uniformly chosen
label distinguishes the two labels with average error below
$1/3$ in at most $7S_*$ weak phase calls.
\end{lemma}
\begin{proof}
\emph{The cost of relaxing one copy.}
For $0<\delta<1$, let $R_\delta$ be the minimum of
$\mathcal C_\mu(J-\Psi)$ over the targets allowed by
Lemma~\ref{lem:weak-conversion} at tolerance $\delta$.
Put $D_b=\operatorname{diag}(u_b)$ and $Z=D_0\Psi_{01}D_1$.
Since $D=(D_0\oplus D_1)/\sqrt2$, we have
\begin{linenomath}
$$
 D(\Psi-G)D=\frac12\begin{pmatrix}0&Z\\Z^\dagger&0\end{pmatrix},
 \qquad
 D(J-\Psi)D=\frac12
 \begin{pmatrix}0&B-Z\\(B-Z)^\dagger&0\end{pmatrix}.
$$
\end{linenomath}
Each nonzero singular value of $Z$ gives two eigenvalues of
the first matrix, of opposite signs and half that magnitude.
Thus its trace norm is $\norm Z_1$. Conversely every $Z$ with
$\norm Z_1\le\delta$ is allowed, since $D_0,D_1$ are invertible
and $\Psi$ need not be positive semidefinite.

In~\eqref{eq:weak-dual}, put $S=I_{X_0}\oplus(-I_{X_1})$
and replace $\Gamma$ by $(\Gamma-S\Gamma S)/2$. This keeps just
the two off-diagonal blocks and leaves the objective unchanged.
It preserves feasibility because filtering commutes with sign
conjugation and the triangle inequality applies to each filter.
The resulting matrix has blocks $M,M^\dagger$, and its filtered
norm is $\norm{M\circ\Delta_p}$. Hence $M$ ranges over precisely
$\mathcal M$. The two blocks contribute conjugate terms to the
trace, cancelling the factor $1/2$ after taking the real part.
We obtain
\begin{align}
 R_\delta
 &=\min_{\norm Z_1\le\delta}\max_{M\in\mathcal M}
      \operatorname{Re}\Tr\bigl(M^\dagger(B-Z)\bigr)\notag\\
 &=\max_{M\in\mathcal M}
   \bigl(\operatorname{Re}\langle u_0,Mu_1\rangle
                -\delta\norm M\bigr).
 \label{eq:copy-relaxation}
\end{align}
Both sets are compact and convex, and the objective is affine in
each variable over the reals. Finite-dimensional minimax therefore applies.
For fixed $M$, the maximum of $\operatorname{Re}\Tr(M^\dagger Z)$
over the ball is $\delta\norm M$ by trace-norm duality.

\emph{The limit as $\delta\uparrow1$.}
The penalty in~\eqref{eq:copy-relaxation} nearly cancels the
largest possible overlap. We claim that
\begin{equation}\label{eq:weighted-limit}
 \lim_{\delta\uparrow1}\frac{R_\delta}{1-\delta}=S_*.
\end{equation}
Evaluating at a matrix attaining $S_*$ gives the lower bound.
For a maximizer $M_\delta$ in the second line
of~\eqref{eq:copy-relaxation}, put
$b_\delta=\norm{M_\delta}-
\operatorname{Re}\langle u_0,M_\delta u_1\rangle\ge0$.
Then
\begin{linenomath}
$$
 S_*\le\frac{R_\delta}{1-\delta}
 =\norm{M_\delta}-\frac{b_\delta}{1-\delta}
 \le\norm{M_\delta}.
$$
\end{linenomath}
In particular $b_\delta\le(1-\delta)(\norm{M_\delta}-S_*)\to0$
by compactness. Along any sequence $\delta\uparrow1$, take a
subsequence realizing the upper limit of the ratio and then a
further subsequence on which $M_\delta$ converges to $M_\infty$.
By continuity $M_\infty\in\mathcal M$ has overlap equal to its
norm, so $\norm{M_\infty}\le S_*$. The displayed bounds prove
\eqref{eq:weighted-limit} without requiring a unique maximizer.

\emph{The cost of an additional copy.}
Fix $\delta$ and choose a minimizing $Z$ in the first line
of~\eqref{eq:copy-relaxation}. Conditional on label $b$, the
$\ell$ samples have law $\nu_b^{\otimes\ell}$, so the two
square-root vectors are $u_b^{\otimes\ell}$. The prior on the
common label is still uniform. Thus in the rectangular formulation
$B$ becomes $B^{\otimes\ell}$, and we may take $Z^{\otimes\ell}$
as the weighted target block. Its trace norm is at most $\delta^\ell$.

Let $N$ be any feasible rectangular dual matrix for these copies.
A port $(j,p)$ tests port $p$ on copy $j$, so
$w_p\norm{N\circ\Delta_{j,p}}\le1$. Expand
\begin{linenomath}
$$
 B^{\otimes\ell}-Z^{\otimes\ell}
 =\sum_{j=1}^\ell
 Z^{\otimes(j-1)}\otimes(B-Z)\otimes B^{\otimes(\ell-j)}.
$$
\end{linenomath}
For term $j$, move copy $j$ to the first tensor position on
both sides, using the same ordering for $N$. The remaining
factor $A_j=Z^{\otimes(j-1)}\otimes B^{\otimes(\ell-j)}$
has trace norm at most $\delta^{j-1}$ since $\norm B_1=1$.
Write $A_j=\sum_r\sigma_r v_rw_r^\dagger$ in singular-value
form. For each pair of unit vectors define
\begin{linenomath}
$$
 M_r=(I\otimes v_r^\dagger)N(I\otimes w_r).
$$
\end{linenomath}
The filter on copy $j$ depends only on the two exposed indices.
Consequently,
\begin{linenomath}
$$
 M_r\circ\Delta_p
 =(I\otimes v_r^\dagger)(N\circ\Delta_{j,p})(I\otimes w_r).
$$
\end{linenomath}
Both outer factors have norm one, so $M_r\in\mathcal M$.
The contribution of term $j$ is therefore
\begin{linenomath}
$$
 \operatorname{Re}\Tr\!\left(N^\dagger((B-Z)\otimes A_j)\right)
 =\sum_r\sigma_r\operatorname{Re}\Tr(M_r^\dagger(B-Z))
 \le\delta^{j-1}R_\delta.
$$
\end{linenomath}
Here we used the optimality of our fixed $Z$. Summing over $j$
and maximizing over $N$ bounds the witness cost of this target by
$R_\delta(1-\delta^\ell)/(1-\delta)$.

\emph{Choosing a finite number of copies.}
Take $T=\lfloor6S_*\rfloor+1$, so $6S_*<T\le7S_*$ since
$S_*\ge1$. Lemma~\ref{lem:weak-conversion} bounds the average
error by
\begin{linenomath}
$$
 2\delta^\ell+\frac{2R_\delta}{T(1-\delta)}.
$$
\end{linenomath}
By~\eqref{eq:weighted-limit}, as $\delta\uparrow1$ the second term tends to
$2S_*/T<1/3$. First fix $\delta<1$ close enough to one that
this term is strictly below $1/3$. Then choose a finite $\ell$
large enough that $2\delta^\ell$ fits in the remaining gap.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:weighted-vector}]
Relabel $a\ne0$ as $1$ and set $w_p=1$ for flags and $w_p=k/F$
for type signs. Hardness for the finite number of copies supplied by
Lemma~\ref{lem:weighted-copy} gives $7S_*>c_{\rm q}F$.

Choose $M$ attaining $S_*$ for this pair and set $M_a=M/S_*$.
Then $\norm{M_a}=1$ and
$\operatorname{Re}\langle u_0,M_au_a\rangle=1$.
Since $\norm{M_au_a}\le1$, this forces $M_au_a=u_0$.
Applying the same argument to the adjoint gives
$M_a^\dagger u_0=u_a$. Finally,
\begin{linenomath}
$$
 \norm{M_a\circ\Delta_{0a,p}}
 \le\frac{1}{w_pS_*}<\frac{7}{c_{\rm q}Fw_p}.
$$
\end{linenomath}
This gives $7/(c_{\rm q}F)$ for flags and $7/(c_{\rm q}k)$ for type signs.
Repeating the argument for each alternative proves the proposition.
\end{proof}

\end{document}